\documentclass[11pt]{amsart}

\usepackage{amsmath}
\usepackage{amsxtra}
\usepackage{amscd}
\usepackage{amsthm}
\usepackage{amsfonts}
\usepackage{amssymb}
\usepackage{mathtools}
\usepackage{eucal}
\usepackage[all]{xy}
\usepackage{graphicx}
\usepackage{tikz-cd}
\usepackage{mathrsfs}
\usepackage{euler}
\usepackage{color}
\usepackage{longtable}
\usepackage{caption}
\usepackage{enumerate}
\usepackage{faktor}
\usepackage{bbm}
\usepackage{stmaryrd}
\usepackage{rotating}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[nomath]{lmodern}
\usepackage{microtype}
\usepackage{tikz}
\usetikzlibrary{matrix, arrows, decorations.pathmorphing,
	arrows.meta, calc}
\usepackage{hyperref}
\usepackage{float}
\usepackage{placeins}

\makeatletter
\@ifpackagelater{hyperref}{2023/11/09}{}{%
	\@ifpackagelater{hyperref}{2023/10/21}{%
		\AtBeginDocument{%
			\renewcommand\Hy@theorem@refstepcounter[1]{%
				\H@refstepcounter{#1}%
				\hyper@makecurrent{#1}%
				\global\let\Hy@dth@currentHref\@currentHref
				\AddToHookNext{cmd/deferred@thm@head/before}{%
					\AddToHookNext{para/begin}{%
						\let\Hy@tempa\@currentHref
						\MakeLinkTarget*{\Hy@dth@currentHref}%
						\global\let\@currentHref\Hy@tempa
					}%
				}%
			}%
		}%
	}{}%
}
\makeatother

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newtheorem{conjecture}[theorem]{Conjecture}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newtheorem*{remark*}{Remark}

\numberwithin{equation}{section}

\DeclareMathAlphabet{\mathcal}{OMS}{cmsy}{m}{n}

\newcommand{\one}{\mathbbm{1}}
\newcommand{\A}{\mathbb{A}}

\newcommand{\C}{\mathbb{C}}

\newcommand{\F}{\mathbb{F}}

\newcommand{\N}{\mathbb{N}}

\renewcommand{\P}{\mathbb{P}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Znn}{\Z_{\geq 0}}

\newcommand{\sca}{\mathscr{A}}

\newcommand{\scm}{\mathscr{M}}

\newcommand{\cala}{\mathcal{A}}
\newcommand{\calb}{\mathcal{B}}

\newcommand{\cale}{\mathcal{E}}
\newcommand{\calg}{\mathcal{G}}
\newcommand{\calh}{\mathcal{H}}
\newcommand{\calk}{\mathcal{K}}
\newcommand{\calL}{\mathcal{L}}
\newcommand{\calm}{\mathcal{M}}
\newcommand{\calo}{\mathcal{O}}
\newcommand{\calp}{\mathcal{P}}

\newcommand{\cals}{\mathcal{S}}

\newcommand{\calu}{\mathcal{U}}
\newcommand{\calv}{\mathcal{V}}
\newcommand{\calx}{\mathcal{X}}

\newcommand{\mfa}{\mathfrak{a}}

\newcommand{\mfc}{\mathfrak{c}}

\newcommand{\mfp}{\mathfrak{p}}

\newcommand{\rmn}{\mathrm{N}}

\newcommand{\ad}{{\mathrm{ad}}}

\renewcommand{\Re}{\mathrm{Re}}

\newcommand{\Gal}{{\mathrm{Gal}}}

\newcommand{\Hom}{{\mathrm{Hom}}}

\newcommand{\lie}{\mathrm{Lie}}

\newcommand{\Res}{{\mathrm{Res}}}

\newcommand{\rec}{\mathrm{rec}}

\newcommand{\GL}{{\mathrm{GL}}}

\newcommand{\GSp}{{\mathrm{GSp}}}

\renewcommand{\div}{{\mathrm{div}}}

\newcommand{\End}{{\mathrm{End}}}
\newcommand{\Frob}{{\mathrm{Frob}}}

\newcommand{\Id}{{\mathrm{Id}}}

\newcommand{\ord}{{\mathrm{ord}}}

\newcommand{\Tr}{{\mathrm{Tr}}}
\newcommand{\vol}{{\mathrm{vol}}}

\newcommand{\pr}{\mathrm{pr}}

\newcommand{\length}{\operatorname{length}}
\newcommand{\codim}{\operatorname{codim}}
\newcommand{\covol}{\operatorname{covol}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\Gr}{\operatorname{Gr}}
\newcommand{\residue}{\operatorname*{res}}
\newcommand{\full}{\mathrm{full}}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\WD}{\mathrm{WD}}
\newcommand{\HT}{\mathrm{HT}}
\newcommand{\Fss}{\mathrm{F\text{-}ss}}
\newcommand{\tot}{\mathrm{tot}}
\newcommand{\err}{\mathrm{err}}
\newcommand{\exc}{\mathrm{exc}}
\newcommand{\loss}{\mathrm{loss}}
\newcommand{\integ}{\mathrm{int}}
\newcommand{\slopeerr}{\mathrm{sl}}
\newcommand{\normerr}{\mathrm{norm}}
\newcommand{\counterr}{\mathrm{count}}

\newcommand{\wt}{\widetilde}
\newcommand{\ol}{\overline}

\newcommand{\lra}{{\, \longrightarrow \,}}

\newcommand{\paren}[1]{\mathopen{}\left(#1\right)\mathclose{}}
\newcommand{\set}[1]{\mathopen{}\left\{#1\right\}\mathclose{}}

\newcommand{\abrac}[1]{%
	\mathopen{}\left\langle#1\right\rangle\mathclose{}}

\newcommand{\verts}[1]{%
	\mathopen{}\left\lvert#1\right\rvert\mathclose{}}

\newcommand{\norm}[1]{%
	\mathopen{}\left\lvert\left\lvert#1%
	\right\rvert\right\rvert\mathclose{}}

\newcommand\restr[2]{{
	\left.\kern-\nulldelimiterspace
	#1 
	\right|_{#2} 
	}}

\renewcommand{\setminus}{-}

\newcommand{\fullurl}[2]{%
	\href{#1#2}{\nolinkurl{#1#2}}}

\tikzset{
	diagram/.style = {
		x = 1cm, y = 1cm,
		every node/.style = {
			draw = black, line width = .35pt,
			align = center, font = \footnotesize,
			inner sep = 4pt, outer sep = 0pt
		},
		flow/.style = {-{Stealth[length = 5pt]}, semithick},
		pair/.style = {text width = 5.55cm},
		ingredient/.style = {text width = 3.65cm}
	}
}

\allowdisplaybreaks[1]
\title[A preliminary note on Alp\"{o}ge's proposed proof of GRH]{%
	A preliminary note on Alp\"{o}ge's proposed proof
	of the generalized Riemann hypothesis}

\author{Robin Zhang}
\address{Institut des Hautes \'Etudes Scientifiques}
\email{rzhang@ihes.fr}

\date{November 22, 2026}

\begin{document}

\maketitle

\setcounter{tocdepth}{1}
\tableofcontents


\setcounter{section}{-1}
\section{Statement from the author}
\label{sec:author}

The main purpose of this preliminary report is to begin looking
for some of the sources, provenance, and mathematical history
behind the proposed proof of the generalized Riemann hypothesis
announced by Levent Alp\"{o}ge using a Claude model~\cite{alpoge}
on November 20, 2026.
The mathematics involved
reflects many lifetimes of work,
so I would like to
recognize as many as possible of the people whose work may have
contributed to it:
the mathematicians working today,
our teachers,
and all of our predecessors.
This is only a beginning, and
I apologize for all the people, papers, and other contributions
I may have missed.

The ideas used in modern mathematical proofs
inevitably come from people,
and I think that sharing them carries obligations to those people;
see Harris~\cite{harris-gift2026} for a great account of this notion
of mathematics as a ``gift economy''.
I also wonder what becomes
of the labor and generosity behind the ideas,
and who is expected to do the further work of understanding
any proof announcement.
While I share Michael Harris's~\cite{harris2026}
objection to mathematicians acting
as unpaid labor for AI companies,
I am attempting to interpret this AI artifact
because I want to recognize some
of the mathematical origins of \cite{alpoge}
and the credit that is due to the people involved
(without claiming to offer a complete history
or to settle any questions of ownership).
I hope we will continue to remember and celebrate
the people whose ideas have allowed the rest of us
to see a little further.

The scale of the material involved in
\cite{alpoge} makes this an unusual exercise in
exposition:
the Lean code has roughly $17$ million lines of code,
while Alp\"{o}ge~\cite[p.~2, footnote~2]{alpoge}
describes an AI-generated exposition of more than
$250{, }000$ pages
that he chose not to release.
Neither offers a practicable prospect of reading the argument
from beginning to end in its present form.
As such,
I have also used AI to begin writing this report:
I prompted GPT 6 Pro to digest the Lean code
on Alp\"{o}ge's website,
infer a human-readable mathematical proof,
to search the literature carefully for earlier sources and
analogues of the ideas in the argument,
and then to produce a written summary.
These prompts were an attempt to obtain something
that people could begin to read,
discuss, and eventually improve.
I then spent November 20, 2026
rewriting the AI output into the current form.
Given the impossibility of any human checking
natural language text against $17$ million lines of Lean code
in a short timeframe,
I cannot claim that this summary
is a faithful translation of
the Lean code in \cite{alpoge},
but an incredible collective effort
by the Mathlib and Lean communities
\cite{lean-mathlib2026grh,sutherland2026grh}
already resulted (after just one day!)
in the verification
of the Lean proof of the generalized Riemann hypothesis
using independent implementations of
the Lean kernel
and in the verification that the Lean definitions
agree with standard mathematical definitions.
I also apologize to the reader for the condensed
and imperfect exposition here,
as most of the text from
Section~\ref{sec:analytic} onwards
was largely written by AI.

Part of the pleasure of mathematics, for me, is that an idea
can pass from one person to another and take on a life that
neither could have anticipated.
There is an art in making that possible,
through the patient work of explanation and
the equally patient work of learning,
rooted in the earliest oral traditions of human culture.
I hope that mathematicians
will come to understand both proposed proofs of
the generalized Riemann hypothesis
that were announced on November 20, 2026,\footnote{%
	Ravi Vakil's Math 216 course website
	announced a proposed proof of GRH
	by Alessandro Masullo \cite{masullo2026}
	on November 20, 2026.
	Vakil's announcement reported that no AI was used
	in Masullo's work,
	and the paper seems to have been the result
	of nearly twelve years of work
	with a premature release prompted by
	the announcement of \cite{alpoge}
	(not unlike the series of events that led to
	the release of \cite{radchenko-wheeler-II}).
	As a (monumental!) human effort
	that acknowledges previous ideas,
	it does not have the same need
	for this kind of AI-assisted historiographical exercise.}
discover what is new in them,
and explain what further questions they make possible.
I would be very glad if this small report helped
someone write such an account.
Such understanding should be available to anyone who wishes to learn,
regardless of access to powerful AI systems.

\subsection*{Acknowledgments}
I thank Michael Harris, Manvir Jaswal, Drew Sutherland,
and Bart\l{}omiej \.Zoga\l{}a
for pointing out additions and updates for this note.


\section{Mathematical overview}
\label{sec:intro}

\subsection{Zeros of \texorpdfstring{$L$}{L}-functions}

The connection between prime numbers and $L$-functions
began with a question about arithmetic progressions
in the early 19th century.
Dirichlet~\cite{dirichlet1837} wanted to show that every
arithmetic progression
\[
	a_1, a_1 + \delta, a_1 + 2\delta, \ldots
\]
with relatively prime first term $a_1$
and common difference $\delta$
contained infinitely many primes.
Certain periodic multiplicative functions
$\chi : \Z \lra \C$,
now called Dirichlet characters,
allowed him to distinguish the arithmetic progressions,
and his $L$-functions for $\Re(s) > 1$,
\[
	L(s, \chi) := \sum_{n = 1}^\infty \frac{\chi(n)}{n^s},
\]
made it possible to study the primes in each progression.
The functions $L(s, \chi)$ have meromorphic continuations
to $\C$, and their zeros below refer to these continuations.
For the zeta function
$\zeta(s) = \sum_{n \geq 1} n^{-s}$ in $\Re(s) > 1$,
Riemann~\cite[p.~674]{riemann1859} connected the
distribution of primes with its zeros. In 1859 he used
the assertion that the zeros in $0 < \Re(s) < 1$ lay
on the critical line $\Re(s) = 1/2$ as a working hypothesis.
The extension of the Riemann hypothesis to Dirichlet $L$-functions
already appeared in the work of Piltz~\cite[pp.~6, 25]{piltz1884}
in 1884,
and is the generalized Riemann hypothesis considered
in \cite{alpoge}.

\begin{conjecture}[Generalized Riemann hypothesis for
	Dirichlet $L$-functions]
\label{conj:grh}
	For every primitive Dirichlet character $\chi$,
	every zero of $L(s, \chi)$
	in the strip $0 < \Re(s) < 1$
	lies on the line $\Re(s) = \frac{1}{2}$.
\end{conjecture}

Throughout the rest of the note, $\N$ denotes the positive
integers and $\Z_{\geq 0}$ the nonnegative integers.
We will use the von Mangoldt function
\[
	\Lambda(n) :=
		\begin{cases}
			\log p & \text{if $n = p^k$ for a prime $p$
				and $k \in \N$}, \\
			0 & \text{otherwise},
		\end{cases}
\]
and Euler's constant $\gamma = 0.577\ldots$.
We will also assume from now on
that $\chi$ is a primitive Dirichlet character, since removing
Euler factors to obtain an imprimitive character introduces
no new zeros of the corresponding $L$-function in the region
$\Re(s) > 0$.

\subsection{The logarithmic derivative and sums over prime powers}
\label{subsec:intro-prime-powers}

To exclude zeros of $L(s, \chi)$ to the right of the critical
line, \cite{alpoge} studies its logarithmic derivative.
For $\Re(s) > 1$, the classical identity
for the logarithmic derivative
\[
	- \frac{L'(s, \chi)}{L(s, \chi)}
		= \sum_{n \geq 1} \Lambda(n)\chi(n)n^{-s}
\]
connects the zeros of $L(s, \chi)$ with prime powers:
zeros give poles after meromorphic continuation of the left
side, while $\Lambda(n)$ vanishes
unless $n$ is a prime power.
To make this relation quantitative,
\cite{alpoge} uses the weighted sums, for $x \geq 1$,
\begin{align*}
	S_\chi(x)
		:= \, &\sum_{n \leq x} \Lambda(n)\chi(n)
			\paren{\frac{x}{n} - 1} \\
		= \, &\sum_p \sum_{\substack{k \geq 1 \\ p^k \leq x}}
			(\log p) \chi(p^k)
			\paren{\frac{x}{p^k} - 1};
\end{align*}
this is the first-order Riesz mean
with coefficients $\Lambda(n)\chi(n)/n$
dating back essentially to
de la Vall\'{e}e-Poussin~\cite{deLaValleePoussin1896}
(as attributed by \cite[\S12.1]{MontgomeryVaughan2007};
see \cite{ihara-murty-shimura} for an example
of its use in studying $-L'(s, \chi)/L(s, \chi)$).
The weight $x/n - 1$ makes the Mellin transform
of $S_\chi$ particularly simple:
\[
	\int_1^\infty S_\chi(x)x^{-s - 1}\,dx
	= -\frac{L'(s, \chi)}{s(s - 1)L(s, \chi)}
	\qquad\text{for }\Re(s) > 1.
\]
The integral converts information about the growth of
$S_\chi(x)$ into information about the poles of the expression
on the right. A zero of $L(s, \chi)$ in the critical strip
produces such a pole, so bounds for $S_\chi(x)$ can constrain
the location of the zeros.

The displayed Mellin transform may also have a pole
at $s = 1$ that does not come from a zero of $L(s, \chi)$.
For a nonprincipal primitive character, \cite{alpoge}
cancels the possible pole from the factor $1/(s - 1)$
by setting
\[
	G_\chi(x) := S_\chi(x) + xL'(1, \chi)/L(1, \chi).
\]
The principal primitive character, denoted by $\one$, has
conductor $1$, and $L(s, \one) = \zeta(s)$.
The pole of $\zeta(s)$ at $1$ requires the different correction
\[
	G_\one(x) := \sum_{n \leq x}\Lambda(n)
		\paren{\frac{x}{n} - 1}
		- x\log x + (1 + \gamma)x.
\]
The Mellin transforms of the corrected functions $G_\chi$
are regular at $s = 1$, while retaining the poles contributed
by zeros in the critical strip.

\cite{alpoge} bounds a positive linear combination of the
corrected sums attached to powers of a character.
For a primitive Dirichlet character $\psi$ of order $r$, let
$\calx_\psi$ be the set of primitive characters inducing
$\one, \psi, \ldots, \psi^{r - 1}$, and put
\begin{equation}
\label{eq:family}
	\calg_\psi(x) := G_\one(x) + \frac{1}{3r + 1}
		\sum_{\substack{\chi \in \calx_\psi\\ \chi \neq \one}}
		\Re(G_\chi(x)).
\end{equation}
All powers of $\psi$ enter because \cite{alpoge} uses
character orthogonality to impose a condition on
Frobenius elements.
Indeed, for $n$ coprime to the conductor of $\psi$,
$r^{-1}\sum_{j = 0}^{r - 1}\psi(n)^j$ equals $1$ if
$\psi(n) = 1$ and $0$ otherwise.
In Section~\ref{sec:fourier}, \cite{alpoge} uses
averages over subgroups of an abelian Galois group
to retain the terms $G_\chi$ with $\chi \in \calx_\psi$.

To see why a bound for $\calg_\psi$ can still detect
zeros of the individual $L$-functions, notice that
$G_{\ol\chi}(x) = \ol{G_\chi(x)}$.
Since $\calx_\psi$ is stable under complex conjugation,
the real parts can be omitted from the sum in
Equation~\ref{eq:family}.
At a zero $\rho$ of one of the $L(s, \chi)$ with
$\chi \in \calx_\psi$ in the critical strip, the residue
of the Mellin transform of $\calg_\psi$ is therefore
$1/(\rho(1 - \rho))$ times the sum of the multiplicities
of $\rho$ in the $L(s, \chi)$ with
$\chi \in \calx_\psi$, weighted by the positive
coefficients in Equation~\ref{eq:family};
see Equation~\ref{eq:positive-multiplicity-residue}.
The sum of these weighted multiplicities is positive,
so $\rho$ remains a pole even when several of the
$L$-functions vanish there.

To exclude poles to the right of the critical line,
\cite{alpoge} proves the following upper bound for
$\calg_\psi$.

\begin{proposition}
\label{prop:prime-power-bound}
	Let $\psi$ be a primitive Dirichlet character.
	For every $\eta > 0$ and every $A \geq 2$, there is
	$Y \geq A$ such that
	\begin{equation}
	\label{eq:window-target}
		\calg_\psi(x) \leq x^{1/2 + \eta}
		\qquad\text{for every }x \in [Y, Y^{3/2}].
	\end{equation}
\end{proposition}

Notice that Proposition~\ref{prop:prime-power-bound} bounds
$\calg_\psi$ only from above; the function itself may take
either sign. Moreover, the intervals $[Y, Y^{3/2}]$ need not
cover every sufficiently large $x$.
Section~\ref{sec:analytic} explains why these upper bounds on
arbitrarily large intervals nevertheless suffice to exclude
nontrivial zeros off the critical line.

As I will now attempt to summarize,
Proposition~\ref{prop:prime-power-bound} is where results
about automorphic forms, Galois representations,
Arakelov geometry, and integral $p$-adic Hodge theory
enter the proposed proof in \cite{alpoge}.

\subsection{How automorphic periods give bounds for
\texorpdfstring{$\calg_\psi$}{G psi}}
\label{subsec:intro-estimates}

Why should automorphic periods
enter a question about the sums
$G_\chi$?
The logarithmic derivatives
$L'(s, \chi)/L(s, \chi)$
in Section~\ref{subsec:intro-prime-powers} already have a
classical connection with periods of abelian varieties
with complex multiplication.
Chowla and Selberg~\cite[\S4]{chowla-selberg1949}
expressed periods of CM elliptic curves through gamma
values.
Anderson~\cite[Theorem~2.1]{anderson1982} extended this
relation to abelian varieties with CM by an abelian
extension of $\Q$, expressing their periods, up to
algebraic factors, through combinations of logarithmic
derivatives of Dirichlet $L$-functions at $0$.
The functional equation for Dirichlet $L$-functions
then relates the logarithmic
derivatives for the odd characters in these formulas
to values of $L'/L$ at $1$.

In \cite{alpoge}, CM abelian varieties enter through
the theta functions used in the constructions below.
Their periods compare algebraic differentials with
the analytic coordinates in which the theta functions
are written.
These factors enter the normalization and archimedean
estimates for automorphic periods, which are integrals
of automorphic forms on unitary groups.
The normalized automorphic periods take values in a
number field, so their valuations at finite places
can also be studied.

The lower bounds for these finite valuations involve
prime powers satisfying conditions on Frobenius elements.
After expanding those conditions in Dirichlet characters,
\cite{alpoge} obtains expressions involving the sums
$S_\chi$ from Section~\ref{subsec:intro-prime-powers}.
For any number field $K$ and any $z \in K^\times$,
the Artin--Whaples product formula states that
\[
	\sum_{\sigma : K \hookrightarrow \C} \log\verts{\sigma(z)}
		= \sum_{\mfp} \ord_\mfp(z)
			\log\#\paren{\calo_K/\mfp},
\]
where $\mfp$ runs over the nonzero prime ideals of
$\calo_K$, and $\ord_\mfp(z)$ is the exponent of
$\mfp$ in the principal fractional ideal $(z)$.
In \cite{alpoge},
the implication that
an upper bound for the left side bounds
the weighted sum of their finite valuations
is applied to the algebraic numbers obtained by normalizing the
automorphic periods.

The formulas for CM periods, together with formulas
for the norms and dimensions of spaces of automorphic
forms, account for the terms removed in passing from
$S_\chi$ to $G_\chi$.
The task is then to bound the remaining terms closely
enough to obtain the estimate for $\calg_\psi$ in
Proposition~\ref{prop:prime-power-bound}.

\subsubsection*{Automorphic periods and theta lifts}

The unitary groups in \cite{alpoge} are defined over the
maximal totally real subfield $E^+$ of an abelian CM field
$E$ containing the field cut out by $\psi$.
For a nondegenerate Hermitian $E$-space $V$, write $U(V)$ for its
unitary group over $E^+$.
Using $\A_F$ and $\A_{F, f}$ for the adeles and finite
adeles of a number field $F$, write
$[G] := G(E^+)\backslash G(\A_{E^+})$ for an
algebraic group $G$ over $E^+$.

On these unitary groups, \cite{alpoge} begins with a pairing of
cusp forms $f$ on $[U(X_0)]$ and $g$ on $[U(Y_0)]$,
for an inclusion of Hermitian spaces
$X_0 \subset Y_0$ with $X_0$ totally definite.
It is a Bessel period of the kind studied by Gan, Gross,
and Prasad~\cite[\S12 and \S23]{gan-gross-prasad2012}:
\cite{alpoge} first integrates $g$ over the adelic
quotient of a unipotent subgroup against the conjugate
of a character to obtain a Fourier coefficient, then
pairs its restriction to $[U(X_0)]$ with $\ol f$.
For the comparison at finite primes, \cite{alpoge}
chooses models of the spaces of automorphic forms over a number
field $K$ and normalizes the periods to obtain
$K$-bilinear pairings, with the choices described in
Section~\ref{subsec:theta-lifts}.

To obtain lower bounds for the valuations of these
normalized periods at finite primes of $K$,
\cite{alpoge} repeatedly applies the theta
correspondence of Weil~\cite{weil1964} and
Howe~\cite{howe1979}.
Integration against a theta kernel carries an automorphic
form from one unitary group to another.
Following both arguments of the pairing gives two
sequences of $m$ theta lifts, on groups $U(X_j)$ and
$U(Y_j)$ for $0 \leq j \leq m$.
Every $X_j$ is totally definite; the signatures of $Y_j$
vary until $Y_m$ is also totally definite.
Kudla's~\cite{kudla1984} seesaw identities relate the
initial Bessel period to the pairings after these theta lifts,
which include Fourier--Jacobi periods before ending in
a restriction pairing for $U(Y_m) \subset U(X_m)$.

The successive theta lifts contribute terms to the lower
bounds for these finite valuations.
The normalizations introduce correction terms, and the
theta lifts also change the Petersson norms of the automorphic
forms and the dimensions of their spaces.
To keep track of the norms, \cite{alpoge} uses the
formulas of Rallis~\cite{rallis1987} and Gan, Qiu, and
Takeda~\cite[\S11]{gan-qiu-takeda2014}, which express
Petersson norms of theta lifts through special values of
$L$-functions and local integrals.
For the dimensions and multiplicities, \cite{alpoge}
uses Weyl's~\cite{weyl1946} dimension formula and
weighted counts of Hermitian lattices of the kind
appearing in Siegel's~\cite{siegel1935} mass formula.

With the CM periods included in the normalization,
\cite{alpoge} combines the formulas for Petersson norms,
dimensions, and weighted counts of Hermitian lattices.
The resulting expression agrees with the main term
subtracted in Proposition~\ref{prop:fourier}.
This agreement is the identity
in Equation~\ref{eq:leading-cancellation}.
After subtracting the main term, \cite{alpoge}
bounds the remaining terms to estimate $\calg_\psi$.

\subsubsection*{Lattices of automorphic forms}

To compare finite valuations with archimedean norms,
\cite{alpoge} works with lattices over the ring of
integers $\calo_K$ of $K$.
Since $U(X_0)$ is compact at every real place, its
irreducible representations at those places are
specified by integral highest weights.
For highest weights $\alpha$, \cite{alpoge} uses an
$\calo_K$-lattice $M_\alpha$ of algebraic automorphic
forms on $U(X_0)$, in the sense of
Gross~\cite{gross1999}.
These algebraic automorphic forms take values in the
algebraic representation of $\Res_{E^+/\Q}U(X_0)$
with highest weights $\alpha$.
The integral structure in this representation and the
additional local conditions on the automorphic forms
are described in Sections~\ref{subsec:theta-lifts}
and~\ref{subsec:theta-slopes}.
On the other side of the pairing, downward theta lifts
from $U(Y_m)$ give a lattice $M_W$ in a finite-dimensional
$K$-space $W$ of test automorphic forms on $[U(Y_0)]$,
with test vectors at the real places and local conditions
at finite places chosen in \cite{alpoge}.

For the normalized $K$-bilinear period pairings $P_\alpha$,
\cite{alpoge} constructs a finite-index sublattice
$M'_\alpha \subseteq M_\alpha$ and a fractional ideal
$\mfa_\alpha$ such that
$P_\alpha(M'_\alpha, M_W) \subseteq \mfa_\alpha$.
This is the precise meaning of divisibility of period
values in the argument.
Writing $\ord_\mfp$ for the valuation that takes the
value $1$ on a local uniformizer at $\mfp$, the inclusion
says that
\[
	\ord_\mfp\paren{P_\alpha(f, g)}
	\geq \ord_\mfp(\mfa_\alpha)
\]
for every finite prime $\mfp$ of $K$,
every $f \in M'_\alpha$, and every $g \in M_W$.
A positive exponent of $\mfp$ in $\mfa_\alpha$ therefore
specifies a power of $\mfp$ dividing every such value
locally; a negative exponent bounds an allowed denominator.
The exponents depend on $\mfp$ and on the parameters
of the construction.
Thus, after rescaling to
$N_\alpha := \mfa_\alpha^{-1}M'_\alpha$, the
functionals $P_\alpha(f, -)$ take integral values on
$M_W$ for $f \in N_\alpha$.
Writing $C := \Hom_{\calo_K}(M_W, \calo_K)$,
\cite{alpoge} obtains integral maps
$b_\alpha : N_\alpha \to C$ defined by
$b_\alpha(f)(g) = P_\alpha(f, g)$.
In particular, $C \otimes_{\calo_K} K = W^\vee$.

With Petersson norms on the automorphic forms and dual
norms on $C$, \cite{alpoge} uses the period maps $b_\alpha$ to bound the
covolume of $C$ from above, or equivalently its mean
slope $\mu(C)$ from below.
But the comparison also needs covolume bounds for the
domains $N_\alpha$.
Those bounds begin with $M_\alpha$, before accounting
for the index $[M_\alpha : M'_\alpha]$ and the
rescaling by $\mfa_\alpha^{-1}$.

This is why the geometry of abelian varieties enters.
To bound the covolumes of $M_\alpha$, \cite{alpoge}
also uses holomorphic automorphic forms as sections of
bundles on a moduli scheme $\scm$ of principally
polarized abelian varieties with a compatible
$\calo_E$-action, given signature, and level.
The bundles are constructed from invariant differentials
of the universal abelian scheme over $\scm$, and their integral
sections are studied on arithmetic compactifications,
as in Faltings and Chai~\cite{faltings-chai1990}.
The arithmetic Hilbert--Samuel formulas of Gillet and
Soul\'e~\cite{gillet-soule1988} and
Zhang~\cite{zhang1995positive} relate the covolumes of
lattices of integral sections to arithmetic
self-intersection numbers.
To compare these numbers with heights of points,
\cite{alpoge} uses Zhang's~\cite{zhang1995positive}
inequalities for successive minima and
Moriwaki's~\cite{moriwaki2009} extension of
Zhang's criterion for small sections, developed using
ideas from Yuan~\cite{yuan2008big}.
The contributions of finite primes to those heights
require control of the integral modules of invariant
differentials. For that control, \cite{alpoge} uses
Fargues's~\cite[\S5.3.2]{fargues2011} estimates for
Hodge--Tate maps and the prismatic Dieudonn\'e theory of
Ansch\"utz and Le Bras~\cite{anschutz-lebras2023}.
Section~\ref{subsec:geometry-lattices} explains how
these results give the required covolume bounds.

Even with covolume bounds for $N_\alpha$, the norms of
the period maps $b_\alpha$ alone cannot bound the covolume of
$C$: if all their images lay in one line, they would say
nothing about the other directions in $W^\vee$.
So \cite{alpoge} proves that the period functionals span
nearly all of $W^\vee$, and still do so after small
losses of dimension in their domains.
The restrictions arise from the Harder--Narasimhan
filtration for Hermitian lattices, developed by
Stuhler~\cite{stuhler1976} and
Grayson~\cite{grayson1984} from the construction for
vector bundles by Harder and
Narasimhan~\cite{harder-narasimhan1975}.
Since its successive quotients have decreasing slopes,
\cite{alpoge} can retain the parts of $N_\alpha$ above
a chosen slope threshold and use
Bost's~\cite[\S4.1.4]{bost} inequality to control the
slopes of their images in $C$.
The bounds for inner products also measure how much of
$W^\vee$ these restricted images can miss: by
Lemma~\ref{lem:frame}, the codimension of their span is
bounded in terms of the dimensions removed from the
domains.
Varying the threshold then gives the lower bound for
$\mu(C)$ in Proposition~\ref{prop:slope}.

\subsubsection*{Choosing complex places avoiding three-term arithmetic progressions}

The lower bounds for valuations of period values involve
powers of rational primes satisfying Frobenius conditions.
By character orthogonality, \cite{alpoge} expresses these
conditions through Dirichlet characters and obtains terms
$G_\chi(a_t/w_{j, \rho})$, as in
Proposition~\ref{prop:fourier}.
The positive parameters $a_t$ are attached to a set $T$
of complex places of $E$ contributing to the valuations.
For $U(X_j)$ at the real place corresponding to a complex
place $\rho$ of $E$, the $j$th theta lift adds a block
of Harish--Chandra parameters centred at $-w_{j, \rho}$.
The positive integers $w_{j, \rho}$ thus determine
these added blocks, as in Section~\ref{subsec:theta-lifts}.
By choosing $w_{j, \rho}$ and averaging over
subgroups of $\Gal(E/\Q)$, \cite{alpoge} retains the
characters inducing powers of $\psi$ with enough of
their arguments close to $x$ to recover $\calg_\psi(x)$.

The complex places at which this choice is made form a
set $T_2$.
It must be large, but the valuation bounds also lose
precision when too many of its places lie in a short
segment of an orbit of Frobenius.
To satisfy both requirements, \cite{alpoge} adapts
Behrend's~\cite{behrend1946} construction of large sets
of integers not containing any nonconstant three-term
arithmetic progressions.
The version used in Section~\ref{subsec:period-bound}
limits each relevant intersection to at most two places.
At the remaining complex places, the arguments
$a_t/w_{j, \rho}$ are larger, and \cite{alpoge} bounds
their contributions using regions without zeros of the
Dirichlet $L$-functions.

\subsubsection*{Hecke eigenvalue congruences and Galois cohomology}

The formulas for Petersson norms are applied to automorphic forms
with given Hecke eigenvalues, so \cite{alpoge}
projects onto sums of simultaneous Hecke eigenspaces.
Since a decomposition over $K$ need not split an
$\calo_K$-lattice, these projections can introduce
denominators and cancel part of the divisibility of
the period values.
To bound the denominators introduced by projection onto
Hecke eigenspaces,
\cite{alpoge} studies congruences
between Hecke eigenvalues using Galois representations.

Base change first transfers the representations of the
definite unitary groups to general linear groups over $\A_E$.
For the regular algebraic polarized cuspidal
constituents, after the twists described in
Section~\ref{subsec:automorphic-galois}, the results of
Clozel, Harris, and Labesse
\cite{clozel-harris-labesse2011},
Shin~\cite{shin2011}, and Chenevier and
Harris~\cite{chenevier-harris2013} attach representations
of $\Gal(\ol E/E)$ whose Frobenius eigenvalues are
determined by the Hecke eigenvalues in the normalization of
Theorem~\ref{thm:automorphic-galois}.
Congruences between the automorphic forms can then be
studied through extension classes retained by integral
lattices in these Galois representations.

The one-dimensional summands produced by theta lifting
contribute groups $\cals_\ell(E, j)$, for rational
primes $\ell$ and integers $j \geq 1$.
These are kernels of restriction from first Galois
cohomology, unramified away from $\ell$, to the
completions of $E$ above $\ell$, with coefficients in
the Tate twist $\Q_\ell/\Z_\ell(-j)$.
The duality theorems of Tate~\cite{tate1963} and
Poitou~\cite{poitou1967} relate their orders to second
Galois cohomology, with corrections from local and global
invariants.
To bound part of this second cohomology, \cite{alpoge}
compares deformations of Galois representations with
congruences between automorphic forms, following
Wiles~\cite{wiles1995}, Taylor and
Wiles~\cite{taylor-wiles1995}, and Clozel, Harris, and
Taylor~\cite{clozel-harris-taylor2008}.
For certain reducible three-dimensional Galois
representations, the deformation argument also involves
Bloch--Kato Selmer groups of two-dimensional modular
representations and their quadratic twists;
to show that these Selmer groups vanish,
\cite{alpoge} uses Kato's~\cite{kato2004} Euler system.

These bounds must allow the highest weights, and hence
the range of Tate twists, to grow.
So \cite{alpoge} also varies $E$ through cyclotomic
towers, using Iwasawa's~\cite{iwasawa1959} theory and
Ferrero and Washington's~\cite{ferrero-washington}
vanishing of the $\mu$-invariant for abelian fields.
Coarser bounds are needed at certain exceptional twists.
The freedom to choose intervals in
Proposition~\ref{prop:prime-power-bound} is used here:
\cite{alpoge} chooses an interval on which every
contributing exceptional index is small relative to $x$.
The resulting bound for the orders of
$\cals_\ell(E, j)$ is recorded in
Proposition~\ref{input:cohomological-window}.

\subsubsection*{The number of theta lifts and the exponent
\texorpdfstring{$1/2$}{1/2}}

After combining the bounds for period values, norms,
covolumes, and denominators, the dependence on the
number $m$ of theta lifts explains the exponent $1/2$.
The two principal errors in the bound for $\calg_\psi(x)$
have sizes $x/m$ and $m$, up to factors that are
arbitrarily small powers of $x$.
Taking $m$ close to $\sqrt{x}$ therefore makes both
errors close to $\sqrt{x}$.
The number fields, highest weights, and sets of complex
places must be chosen together with $m$;
Proposition~\ref{input:uniform-parameters} records the
simultaneous choice in \cite{alpoge}.
With these choices, Lemma~\ref{lem:numerical-balance}
gives Proposition~\ref{prop:prime-power-bound}, and the
nonvanishing argument in Section~\ref{sec:analytic}
then gives Conjecture~\ref{conj:grh}.

Figure~\ref{fig:dependencies} records the
overarching ingredients in the proof
of Conjecture~\ref{conj:grh} claimed in \cite{alpoge}.
Figures~\ref{fig:geometry}, \ref{fig:theta-periods},
and~\ref{fig:galois-cohomology} give more detail on
the fundamental ingredients from Arakelov theory,
integral $p$-adic Hodge theory,
theta correspondences, CM theory,
and Galois representations.

\begin{figure}[!htbp]
	\centering
	\begin{tikzpicture}[diagram]
		\node[text width = 7.8cm,
			font = \small\bfseries,
			anchor = north]
			(grh) at (0, 0) {
			Conjecture~\ref{conj:grh}:\\
			GRH for Dirichlet $L$-functions
		};
		\coordinate (row-one) at ([yshift = -.95cm]grh.south);
		\node[pair, anchor = north]
			(prime) at ([xshift = -3.15cm]row-one) {
			Proposition~\ref{prop:prime-power-bound}:\\
			upper bounds for $\calg_\psi$\\[2pt]
			$\calg_\psi(x) \leq x^{1/2 + \eta}$\\
			on arbitrarily large intervals $[Y, Y^{3/2}]$\\
			for every primitive character $\psi$\\
			and every $\eta > 0$.
		};
		\node[pair, anchor = north]
			(analytic) at ([xshift = 3.15cm]row-one) {
			Propositions~\ref{prop:window-criterion}
			and~\ref{prop:final-reduction}:\\
			moving from bounds for $\calg_\psi(x)$\\
			to nonvanishing of $L$-functions.\\[2pt]
			Landau~\cite{landau1905},
			Guinand~\cite{guinand1948}, \\
			Tur\'an~\cite{turan1949, turan1950},
			Weil~\cite{weil1952, weil1972}
		};
		\path let \p1 = (prime.south), \p2 = (analytic.south)
			in coordinate (row-two) at
			(0, {min(\y1, \y2)-.9cm});
		\node[pair, anchor = north]
			(balance) at ([xshift = -3.15cm]row-two) {
			Lemma~\ref{lem:numerical-balance}:\\
			choosing $m \asymp \sqrt{x}$\\
			to balance errors of sizes $x/m$ and $m$.\\
			Proposition~\ref{input:uniform-parameters}:\\
			automorphic representations, number fields, \\
			and complex places of $E$\\
			chosen together on each interval.
		};
		\node[pair, anchor = north]
			(characters) at ([xshift = 3.15cm]row-two) {
			Proposition~\ref{prop:fourier}:\\
			character orthogonality relates\\
			conditions on Frobenius in $\Gal(E/\Q)$\\
			in terms of the functions $G_\chi$.\\[2pt]
			Dirichlet~\cite{dirichlet1837}
		};
		\path let \p1 = (balance.south), \p2 = (characters.south)
			in coordinate (row-three) at
			(0, {min(\y1, \y2)-.85cm});
		\node[text width = 9.4cm, anchor = north]
			(excess) at (row-three) {
			Equation~\ref{eq:theta-bracket}:\\
			using valuations of $P_\alpha(f, g)$\\
			and norms of $b_\alpha$ to bound\\
			$\cala_{\tot} - \calm_{\tot}$.
		};
		\coordinate (row-four) at ([yshift = -1cm]excess.south);
		\node[ingredient,
			text width = 3.45cm,
			minimum height = 2.6cm,
			anchor = north]
			(heights) at ([xshift = -4.3cm]row-four) {
			Figure~\ref{fig:geometry}:\\
			period maps $b_\alpha$ \\
			and bounds on \\
			slopes of lattices of\\
			automorphic forms
		};
		\node[ingredient,
			text width = 3.45cm,
			minimum height = 2.6cm,
			anchor = north]
			(theta) at ([xshift = 0cm]row-four) {
			Figure~\ref{fig:theta-periods}:\\
			theta lifts and\\
			automorphic periods
		};
		\node[ingredient,
			text width = 3.45cm,
			minimum height = 2.6cm,
			anchor = north]
			(galois) at ([xshift = 4.3cm]row-four) {
			Figure~\ref{fig:galois-cohomology}:\\
			Galois representations\\
			and cohomology
		};
		\coordinate (grh-in) at ([yshift = -.4cm]grh.south);
		\draw[semithick] (prime.north) -- (grh-in);
		\draw[semithick] (analytic.north) -- (grh-in);
		\draw[flow] (grh-in) -- (grh.south);
		\coordinate (balance-out) at ([yshift = .4cm]balance.north);
		\coordinate (characters-out) at ([yshift = .4cm]characters.north);
		\draw[flow] (balance.north) -- (prime.south);
		\draw[semithick] (characters.north)
			-- (characters-out) -- (balance-out);
		\draw[flow] ([xshift = -3.15cm]excess.north)
			-- (balance.south);
		\coordinate (excess-in) at ([yshift = -.4cm]excess.south);
		\draw[semithick] (heights.north) -- (excess-in);
		\draw[semithick] (theta.north) -- (excess-in);
		\draw[semithick] (galois.north) -- (excess-in);
		\draw[flow] (excess-in) -- (excess.south);
		\draw[flow] (galois.west) -- (theta.east);
		\draw[flow] (theta.east) -- (galois.west);
		\draw[flow] (theta.west) -- (heights.east);
	\end{tikzpicture}
	\caption{The main ingredients in \cite{alpoge}, with
		selected historical references.}
	\label{fig:dependencies}
\end{figure}
\clearpage

\begin{figure}[p]
	\centering
	\begin{tikzpicture}[diagram]
		\node[text width = 10.8cm, anchor = north]
			(mean) at (0, 0) {
			Applying Proposition~\ref{prop:slope}:\\
			the maps $b_\alpha: N_\alpha \lra C$ give a lower bound
			for the mean slope of $C = M_W^\vee$, as in
			Equation~\ref{eq:refined-slope}.
		};
		\coordinate (row-one) at ([yshift = -.85cm]mean.south);
		\node[pair, anchor = north]
			(filtration) at ([xshift = -3.15cm]row-one) {
			Choose sublattices of large slope in the
			domains of the maps $b_\alpha$;
			bound the slopes of their images.\\[2pt]
			Harder--Narasimhan~\cite{harder-narasimhan1975}, \\
			Stuhler~\cite{stuhler1976}, \\
			Grayson~\cite{grayson1984},
			Bost~\cite{bost}
		};
		\node[pair, anchor = north]
			(span) at ([xshift = 3.15cm]row-one) {
			Lemma~\ref{lem:frame}:\\
			if restricting the domains of $b_\alpha$
			discards little of their total dimension,
			the images still span most of
			$C \otimes_{\calo_K} K = W^\vee$.
		};
		\path let \p1 = (filtration.south), \p2 = (span.south)
			in coordinate (row-two) at
			(0, {min(\y1, \y2)-.85cm});
		\node[pair, anchor = north]
			(lattices) at ([xshift = -3.15cm]row-two) {
			Section~\ref{subsec:geometry-lattices}:\\
			heights on models over\\
			compactifications of the\\
			unitary moduli schemes $\scm$;\\
			covolumes of lattices of automorphic forms.
		};
		\node[pair, anchor = north]
			(maps) at ([xshift = 3.15cm]row-two) {
			Figure~\ref{fig:theta-periods}:\\
			maps $b_\alpha : N_\alpha \to C$\\
			defined by automorphic periods, \\
			with bounded operator norms\\
			at the archimedean places of $K$.
		};
		\path let \p1 = (lattices.south), \p2 = (maps.south)
			in coordinate (row-three) at
			(0, {min(\y1, \y2)-1cm});
		\node[ingredient, anchor = north]
			(models) at ([xshift = -4.2cm]row-three) {
			Compactifications of $\scm$ \\
			and associated flag varieties; \\
			sections of automorphic bundles satisfying
			specified vanishing and nonvanishing conditions.\\[2pt]
			Hironaka~\cite{hironaka1964}, \\
			Ash--Mumford--Rapoport--Tai\\
			\cite{ash-mumford-rapoport-tai1975}, \\
			Mumford~\cite{mumford1977}, \\
			Kawamata--Viehweg\\
			\cite{kawamata1982, viehweg1982}, \\
			Faltings--Chai~\cite{faltings-chai1990}, \\
			Nadel~\cite{nadel1990}, \\
			Angehrn--Siu~\cite{angehrn-siu1995}
		};
		\node[ingredient, anchor = north]
			(sections) at ([xshift = 0cm]row-three) {
			Counting integral sections
			of Hermitian line bundles
			with bounded sup norms;
			arithmetic volumes and
			self-intersection numbers.\\[2pt]
			Gillet--Soul\'e~\cite{gillet-soule1988}, \\
			Bismut--Vasserot\\
			\cite{bismut-vasserot1989}, \\
			Abbes--Bouche~\cite{abbes-bouche1995}, \\
			Zhang~\cite{zhang1995positive}, \\
			Yuan~\cite{yuan2008big}, \\
			Moriwaki~\cite{moriwaki2009}
		};
		\node[ingredient, anchor = north]
			(finite) at ([xshift = 4.2cm]row-three) {
			Integral structures on spaces
			of automorphic forms at finite places:\\
			lifting Hodge filtrations \\
			and comparing Tate \\
			modules with invariant \\
			differentials of \\
			$p$-divisible groups.\\[2pt]
			Grothendieck--Messing\\
			\cite{messing1972}, \\
			Fargues~\cite{fargues2011}, \\
			Ansch\"utz--Le Bras\\
			\cite{anschutz-lebras2023}
		};
		\coordinate (mean-in) at ([yshift = -.35cm]mean.south);
		\draw[semithick] (filtration.north) -- (mean-in);
		\draw[semithick] (span.north) -- (mean-in);
		\draw[flow] (mean-in) -- (mean.south);
		\draw[flow] (lattices.north) -- (filtration.south);
		\draw[flow] (maps.north) -- (span.south);
		\coordinate (lattices-out) at ([yshift = .4cm]lattices.north);
		\coordinate (maps-out) at ([yshift = .4cm]maps.north);
		\draw[semithick] (maps.north) -- (maps-out)
			-- (lattices-out);
		\coordinate (lattices-in) at
			([xshift = -3.15cm, yshift = .45cm]row-three);
		\draw[semithick] (models.north) -- (lattices-in);
		\draw[semithick] (sections.north) -- (lattices-in);
		\draw[semithick] (finite.north) -- (lattices-in);
		\draw[flow] (lattices-in) -- (lattices.south);
	\end{tikzpicture}
	\caption{The maps defined by automorphic periods and the
		bounds for covolumes of lattices of automorphic forms in
		\cite{alpoge}, with selected historical references.}
	\label{fig:geometry}
\end{figure}
\clearpage

\begin{figure}[p]
	\centering
	\begin{tikzpicture}[diagram]
		\node[text width = 11.85cm, anchor = north]
			(periods) at (0, 0) {
			Sections~\ref{subsec:theta-lifts}
			and~\ref{subsec:theta-cancellation}:\\
			normalized automorphic periods $P_\alpha(f, g)$,
			viewed as linear functionals of $g \in W$;
			bounds for Petersson norms of theta lifts
			and divisibility of $P_\alpha(f, g)$.
		};
		\coordinate (row-one) at ([yshift = -.85cm]periods.south);
		\node[ingredient, anchor = north]
			(target) at ([xshift = -4.2cm]row-one) {
			Identifying the spaces of \\
			test automorphic forms \\
			with $W$, so that periods \\
			of different theta lifts define
			elements of $W^\vee$.\\[2pt]
			Kudla~\cite{kudla1984}
		};
		\node[ingredient, anchor = north]
			(norms) at ([xshift = 0cm]row-one) {
			Expressing Petersson norms of theta lifts
			through special values of $L$-functions
			and local integrals.\\[2pt]
			Rallis~\cite{rallis1987}, \\
			Gan--Qiu--Takeda\\
			\cite{gan-qiu-takeda2014}
		};
		\node[ingredient, anchor = north]
			(constants) at ([xshift = 4.2cm]row-one) {
			Expressing periods of CM abelian
			varieties\\
			using gamma values and
			logarithmic derivatives
			of Dirichlet $L$-functions.\\[2pt]
			Chowla--Selberg\\
			\cite{chowla-selberg1949}, \\
			Anderson~\cite{anderson1982}
		};
		\path let \p1 = (target.south), \p2 = (norms.south),
			\p3 = (constants.south)
			in coordinate (row-two) at
			(0, {min(\y1, \y2, \y3)-.85cm});
		\node[ingredient, anchor = north]
			(lifts) at ([xshift = -4.2cm]row-two) {
			Repeated theta lifts to increase
			divisibility of period values,
			and choosing complex places of $E$
			meeting short segments of
			Frobenius orbits in few points.\\[2pt]
			Salem--Spencer\\
			\cite{salem-spencer1942}, \\
			Behrend~\cite{behrend1946}
		};
		\node[ingredient, anchor = north]
			(counts) at ([xshift = 0cm]row-two) {
			Dimensions of spaces of automorphic forms,
			weighted counts of Hermitian lattices,
			and \\invariant
			volumes of arithmetic quotients.\\[2pt]
			Siegel~\cite{siegel1935}, \\
			Weyl~\cite{weyl1946}, \\
			Mumford~\cite{mumford1977}
		};
		\node[ingredient, anchor = north]
			(cm) at ([xshift = 4.2cm]row-two) {
			Galois conjugation of CM periods;\\
			denominators of their algebraic factors:\\
			reciprocity for elliptic curves with CM;\\
			integrality of modified abelian
			$L$-values at negative integers.\\[2pt]
			Shimura--Taniyama\\
			\cite{shimura-taniyama1961}, \\
			Deligne--Ribet~\cite{deligne-ribet1980}
		};
		\path let \p1 = (lifts.south), \p2 = (counts.south),
			\p3 = (cm.south)
			in coordinate (row-three) at
			(0, {min(\y1, \y2, \y3)-1cm});
		\node[pair, anchor = north]
			(theta) at ([xshift = -3.15cm]row-three) {
			Theta kernels from the Weil representation
			and reductive dual pairs.\\[2pt]
			Van Hove~\cite{vanhove1951}, \\
			Segal~\cite{segal1959},
			Shale~\cite{shale1962}, \\
			Weil~\cite{weil1964},
			Howe~\cite{howe1979}, \\
			Kudla~\cite{kudla1994splitting}
		};
		\node[pair, anchor = north]
			(local) at ([xshift = 3.15cm]row-three) {
			Section~\ref{subsec:automorphic-galois}
			and Figure~\ref{fig:galois-cohomology}:\\
			local components of automorphic representations;
			weak base change from $U(V)(\A_{E^+})$
			to $\GL_n(\A_E)$.\\[2pt]
			Gelfand--Kazhdan~\cite{gelfand-kazhdan1975}, \\
			Bernstein--Zelevinsky
			\cite{bernstein-zelevinsky1977}, \\
			Jacquet--Shalika
			\cite{jacquet-shalika1981a, jacquet-shalika1981b}, \\
			M\oe glin--Waldspurger
			\cite{moeglin-waldspurger1989}, \\
			Henniart~\cite{henniart2000}, \\
			Harris--Taylor~\cite{harris-taylor2001}, \\
			Labesse~\cite{labesse2011}
		};
		\coordinate (periods-in) at ([yshift = -.35cm]periods.south);
		\draw[semithick] (target.north) -- (periods-in);
		\draw[semithick] (norms.north) -- (periods-in);
		\draw[semithick] (constants.north) -- (periods-in);
		\draw[flow] (periods-in) -- (periods.south);
		\draw[flow] (lifts.north) -- (target.south);
		\draw[flow] (counts.north) -- (norms.south);
		\draw[flow] (cm.north) -- (constants.south);
		\coordinate (lifts-out) at ([yshift = .4cm]lifts.north);
		\coordinate (counts-out) at ([yshift = .4cm]counts.north);
		\draw[semithick] (lifts.north) -- (lifts-out)
			-- (counts-out);
		\coordinate (lifts-in) at
			([xshift = -4.2cm, yshift = .9cm]row-three);
		\draw[semithick] (theta.north) -- (lifts-in);
		\draw[semithick] (local.north) -- (lifts-in);
		\draw[flow] (lifts-in) -- (lifts.south);
	\end{tikzpicture}
	\caption{Theta lifts and CM periods in \cite{alpoge},
		with selected historical references.}
	\label{fig:theta-periods}
\end{figure}
\clearpage

\begin{figure}[p]
	\centering
	\begin{tikzpicture}[diagram]
		\node[text width = 11.85cm, anchor = north]
			(bound) at (0, 0) {
			Proposition~\ref{input:cohomological-window}:\\
			bounding the orders of $\cals_\ell(E, j)$ for all
			required fields $E$ and Tate twists $j$ on a common
			interval of values of $x$, to control denominators
			of projections onto Hecke eigenspaces in lattices of
			automorphic forms, as in
			Equation~\ref{eq:denominator-sum}.
		};
		\coordinate (row-one) at ([yshift = -.5cm]bound.south);
		\node[ingredient, anchor = north]
			(minus) at ([xshift = -4.2cm]row-one) {
			Equation~\ref{eq:minus-bound}:\\
			for odd $\ell$, bounding \\
			the order of the\\
			$(-1)^{j + 1}$-eigenspace for complex conjugation
			on $\cals_\ell(E, j)$, using generalized Bernoulli
			values of Dirichlet characters and annihilators
			of class groups.\\[2pt]
			Stickelberger~\cite{stickelberger1890}
		};
		\node[ingredient, anchor = north]
			(plus) at ([xshift = 0cm]row-one) {
			Equation~\ref{eq:plus-bound}:\\
			for odd $\ell$, bounding the order of the
			$(-1)^j$-eigenspace for complex conjugation
			on $\cals_\ell(E, j)$ using deformation
			theory, congruences between
			automorphic forms, and vanishing of Selmer
			groups for $2$-dim. modular
			representations.\\[2pt]
			Mazur~\cite{mazur1989}, \\
			Wiles~\cite{wiles1995}, \\
			Taylor--Wiles~\cite{taylor-wiles1995}, \\
			Kato~\cite{kato2004}, \\
			Weissauer~\cite{weissauer2005}, \\
			Clozel--Harris--Taylor\\
			\cite{clozel-harris-taylor2008}
		};
		\node[ingredient, anchor = north]
			(interval) at ([xshift = 4.2cm]row-one) {
			Lemma~\ref{lem:weight-window}:\\
			choosing an interval of values of $x$ that places
			exceptional indices $j$ below a small fixed power
			of $x$, where the coarser bound for
			$\#\cals_\ell(E, j)$ suffices.
		};
		\node[ingredient, anchor = north]
			(tower) at ([yshift = -.55cm]interval.south) {
			Bounding $\#\cals_\ell(E, j)$ as $E$ varies
			through cyclotomic towers, using vanishing
			of the Iwasawa $\mu$-invariant.\\[2pt]
			Iwasawa~\cite{iwasawa1959}, \\
			Ferrero--Washington\\
			\cite{ferrero-washington}
		};
		\path let \p1 = (minus.south), \p2 = (plus.south),
			\p3 = (tower.south)
			in coordinate (row-two) at
			(0, {min(\y1, \y2, \y3)-.5cm});
		\node[text width = 11.85cm, anchor = north]
			(classes) at (row-two) {
			Relating $\#\cals_\ell(E, j)$ to second Galois
			cohomology with coefficients $\Z_\ell(j + 1)$,
			with corrections from local and global invariants
			of $\Q_\ell/\Z_\ell(-j)$.\\[2pt]
			Duality: Tate~\cite{tate1963},
			Poitou~\cite{poitou1967}.\\
			The relation with special values of zeta functions:
			Lichtenbaum~\cite{lichtenbaum1973}.
		};
		\coordinate (row-three) at ([yshift = -.85cm]classes.south);
		\node[pair, anchor = north]
			(projection) at ([xshift = -3.15cm]row-three) {
			Lemma~\ref{lem:integral-projection}:\\
			projection onto Hecke eigenspaces can introduce
			denominators in lattices of automorphic forms;
			congruences between Hecke eigenvalues measure
			the obstruction to an integral decomposition.\\[2pt]
			Hida~\cite{hida1981}
		};
		\node[pair, anchor = north]
			(galois) at ([xshift = 3.15cm]row-three) {
			Theorem~\ref{thm:automorphic-galois}:\\
			Galois representations attached to regular algebraic
			polarized cuspidal representations of
			$\GL_n(\A_E)$; compatibility with local
			automorphic parameters.\\[2pt]
			Clozel~\cite{clozel1991},
			Kottwitz~\cite{kottwitz1992}, \\
			Henniart~\cite{henniart2000}, \\
			Harris--Taylor~\cite{harris-taylor2001}, \\
			Taylor--Yoshida~\cite{taylor-yoshida2007}, \\
			Clozel--Harris--Labesse
			\cite{clozel-harris-labesse2011}, \\
			Shin~\cite{shin2011},
			Caraiani~\cite{caraiani2012}, \\
			Chenevier--Harris~\cite{chenevier-harris2013}, \\
			Barnet-Lamb--Gee--Geraghty--Taylor\\
			\cite{barnet-lamb-gee-geraghty-taylor2014local}, \\
			Caraiani~\cite{caraiani2014}
		};
		\coordinate (bound-in) at ([yshift = -.35cm]bound.south);
		\draw[semithick] (minus.north) -- (bound-in);
		\draw[semithick] (plus.north) -- (bound-in);
		\draw[semithick] (interval.north) -- (bound-in);
		\draw[flow] (bound-in) -- (bound.south);
		\draw[flow] (tower.north) -- (interval.south);
		\coordinate (classes-out) at ([yshift = .25cm]classes.north);
		\draw[semithick] (classes.north) -- (classes-out);
		\draw[flow] (classes-out)
			-| (minus.south);
		\draw[flow] (classes-out) -- (plus.south);
		\draw[flow] (classes-out)
			-| (tower.south);
		\coordinate (classes-in) at ([yshift = -.325cm]classes.south);
		\draw[semithick] (projection.north) -- (classes-in);
		\draw[semithick] (galois.north) -- (classes-in);
		\draw[flow] (classes-in) -- (classes.south);
	\end{tikzpicture}
	\caption{Galois cohomology and the denominators introduced
		in projecting lattices of automorphic forms in
		\cite{alpoge}, with selected historical references.}
	\label{fig:galois-cohomology}
\end{figure}
\clearpage


\section{Detecting zeros from sums over prime powers}
\label{sec:analytic}

The estimate for $\calg_\psi$ sought in \cite{alpoge} has
two limitations: it holds only on certain intervals
$[Y, Y^{3/2}]$, with $Y$ arbitrarily large, and even there
it gives only an upper bound. To see why this suffices for
GRH, consider the effect of a zero of an $L$-function on
the Mellin transform of $\calg_\psi$.
The positive coefficients in the linear combination
$\calg_\psi$ of the corrected sums $G_\chi$ prevent
contributions from a shared zero from canceling.
By differentiating the Mellin transform many times,
\cite{alpoge} detects a pole using the upper bound for
$\calg_\psi$ on a single interval.
The freedom to choose these intervals is useful in
Section~\ref{sec:numerical}, where \cite{alpoge} chooses
auxiliary number fields and weights of automorphic
representations subject to several arithmetic conditions.

For this part of the argument, the important feature of
Equation~\ref{eq:family} is the positivity of its
coefficients. The nonvanishing criterion can therefore be
stated for a more general linear combination.
Let $\calx$ be a finite family of primitive Dirichlet
characters, possibly including $\one$.
For positive real numbers $a_\chi$, consider the combination
\[
	M_{\calx}(x) :=
	\sum_{\chi \in \calx} a_\chi \Re(G_\chi(x)),
\]
where the functions $G_\chi$ are defined in
Section~\ref{subsec:intro-prime-powers}.
Since the coefficients are positive,
the multiplicities of a zero in different $L$-functions
will add in the Mellin transform of $M_{\calx}$.
Proposition~\ref{prop:window-criterion} states the upper bound
for $M_{\calx}$ that will suffice.

\begin{proposition}
\label{prop:window-criterion}
	Let $0 < \vartheta < 1$, $\delta > 0$, and $C \in \R$.
	Suppose that there are arbitrarily large $Y \geq 2$ such that
	for every $x \in [Y, Y^{1 + \delta}]$,
	\[
		M_{\calx}(x) \leq Cx^\vartheta.
	\]
	Then every $L(s, \chi)$ with $\chi \in \calx$ is nonzero
	in $\Re(s) > \vartheta$, away from the pole of $\zeta(s)$
	at $s = 1$.
\end{proposition}

There is a useful classical precedent for recovering information
about singularities from a condition on signs.
Landau~\cite{landau1905} proved that a Dirichlet series with
nonnegative coefficients has a singularity at its finite real
abscissa of convergence. In the present situation, however, the
upper bound is available only on certain intervals, so Landau's
theorem does not apply directly. To concentrate an integral
on one interval where the bound holds, \cite{alpoge}
differentiates the Mellin transform of $M_{\calx}$ many times.
Between these intervals, a rough bound for $M_{\calx}$
will suffice.

\subsection{How the Mellin transform detects zeros}

The connection between primes and zeros begins with the
logarithmic derivative of an $L$-function: its Dirichlet series
involves prime powers, whereas its poles record zeros with
their multiplicities. This is the starting point of the
explicit formulas to which \cite[p.~3]{alpoge} refers.
Guinand~\cite{guinand1948} related weighted sums over prime
powers to weighted sums over zeros, under the Riemann
hypothesis. Weil~\cite{weil1952,weil1972} developed explicit
formulas for $L$-functions over number fields, keeping track
of the contributions from every place. For the weighted sums
$S_\chi$ used in \cite{alpoge}, the identity follows directly
by taking a Mellin transform, without assuming the Riemann
hypothesis.
The factor $x/n - 1$ contributes $1/(s(s - 1))$,
and the corrections in $G_\chi$ remove the singularity at $1$.

Indeed, the sum defining $S_\chi$ in
Section~\ref{subsec:intro-prime-powers} can be integrated
term by term for $\Re(s) > 2$. Since
\[
	\int_n^\infty \paren{\frac{x}{n} - 1}
		x^{-s - 1}\, dx
	= \frac{n^{-s}}{s(s - 1)},
\]
the Mellin transform of $S_\chi$ is
\[
	\int_1^\infty S_\chi(x)x^{-s - 1}\, dx
	= -\frac{1}{s(s - 1)}\frac{L'}{L}(s, \chi).
\]
Write $F_\chi(s)$ for the Mellin transform of $G_\chi$.
For a nonprincipal character, the term
$xL'(1, \chi)/L(1, \chi)$ added in the definition of $G_\chi$
therefore gives
\begin{equation}
\label{eq:mellin-nonprincipal}
	F_\chi(s)
	= -\frac{1}{s(s - 1)}\frac{L'}{L}(s, \chi)
	+ \frac{1}{s - 1}\frac{L'}{L}(1, \chi).
\end{equation}
For $\chi = \one$, the same calculation gives
\begin{equation}
\label{eq:mellin-principal}
	F_\one(s)
	= -\frac{1}{s(s - 1)}\frac{\zeta'}{\zeta}(s)
	- \frac{1}{(s - 1)^2} + \frac{1 + \gamma}{s - 1}.
\end{equation}
It is useful to check the cancellation at $s = 1$ explicitly.
For a nonprincipal character, $L$ is holomorphic and nonzero
at $1$, so the two terms in
Equation~\ref{eq:mellin-nonprincipal} have opposite residues
there.
In Equation~\ref{eq:mellin-principal}, the cancellation follows
from the expansion
$\zeta'/\zeta(s) = -(s - 1)^{-1} + \gamma + O(s - 1)$.
Thus both transforms are holomorphic at $1$.

Logarithmic coordinates make the intervals in
Proposition~\ref{prop:window-criterion} easier to handle.
Put $g(u) := M_{\calx}(e^u)$ for $u \geq 0$.
The interval $[Y, Y^{1 + \delta}]$ becomes
$[\log Y, (1 + \delta)\log Y]$. For $\Re(s) > 2$, the Mellin
transform can therefore be written as the Laplace transform
\[
	F(s) := \int_0^\infty g(u)e^{-su}\, du
	= \frac{1}{2} \sum_{\chi \in \calx} a_\chi
		\paren{F_\chi(s) + F_{\ol\chi}(s)}.
\]
The pairing of $\chi$ with $\ol\chi$ accounts for the real part
in the definition of $M_{\calx}$.
By Equations~\ref{eq:mellin-nonprincipal}
and~\ref{eq:mellin-principal}, $F$ extends meromorphically
to $\Re(s) > 0$.
The residues now show why the coefficients were chosen
to be positive.
Let $m_\chi(\rho)$ denote the multiplicity of a zero $\rho$ of
$L(s, \chi)$, with multiplicity $0$ if $\rho$ is not a zero.
If $\Re(\rho) > 0$ and $L(s, \chi)$ or $L(s, \ol\chi)$
vanishes at $\rho$ for some $\chi \in \calx$, then
\begin{equation}
\label{eq:positive-multiplicity-residue}
	\begin{aligned}
		\residue_{s = \rho} F(s)
		& = \frac{\nu_\rho}{\rho(1 - \rho)}, \\
		\nu_\rho
		& := \frac{1}{2} \sum_{\chi \in \calx} a_\chi
			\paren{m_\chi(\rho) + m_{\ol\chi}(\rho)}.
	\end{aligned}
\end{equation}
Notice that $\nu_\rho$ is positive even when several characters
have a zero at the same point. Thus no such zero disappears from
$F$. Hadamard~\cite[\S 10]{hadamard1896} proved nonvanishing
on $\Re(s) = 1$, and the Euler product excludes zeros for
$\Re(s) > 1$. The poles of $F$ in $\Re(s) > 0$ therefore
form a discrete subset of $0 < \Re(s) < 1$.
In particular, the residue at a real pole is positive;
this sign is used in the proof of
Proposition~\ref{prop:window-criterion}.

The poles of $F$ have now been identified, but its integral
expression involves all $u \geq 0$, including the gaps
between the intervals in
Proposition~\ref{prop:window-criterion}.
To control the contribution from those gaps, observe that
$|\Lambda(n)\chi(n)| \leq \log n$, so the corrected sums
$G_\chi(x)$ are $O(x\log^2(2x))$.
Consequently $|g(u)| \ll e^{2u}$ for $u \geq 0$.
The derivatives of $F$ will concentrate the integral on
one interval, leaving this rough bound to control its
complement.

\subsection{Using a bound for
\texorpdfstring{$M_{\calx}$}{M X} on one interval}

Each zero of $L(s, \chi)$ in the critical strip, for
$\chi \in \calx$, gives a pole of $F$.
The remaining difficulty is to detect one of these poles
from a bound for $M_{\calx}$, despite possible cancellation
between contributions from different poles.
Tur\'an~\cite{turan1949,turan1950} addressed
precisely this difficulty in studying errors in prime counting,
using lower bounds for power sums.
The discussion in \cite[pp.~3--4]{alpoge} explicitly
mentions this method.
In \cite{alpoge}, repeated differentiation of $F$ serves
a related purpose. The point of differentiation is chosen
so that one pole is nearer than all the others; its
contribution then dominates the derivatives of high order.

There is also a reason to use derivatives of high order
in the integral expression for $F$. Differentiating $k$
times introduces a factor $u^k$. After division by $k!$,
the factor multiplying $g(u)$ in the integral is a constant
multiple of a gamma density. When $k$ is proportional to
$\log Y$, most of the mass of this density lies inside the
interval where the upper bound for $g$ holds. The following
lemma bounds the integral outside that interval.

\begin{lemma}
\label{lem:gamma-kernel}
	Fix $\delta > 0$. There is a $\sigma > 2$ such that, for every
	sufficiently large $U$, there is an integer $k \geq U$
	with $k \asymp U$ and
	\[
		\int_{[0, \infty) \setminus [U, (1 + \delta)U]}
			\frac{u^k}{k!}e^{-(\sigma - 2)u}\, du
		\ll \sigma^{-k}.
	\]
	The constants depend only on $\delta$ and $\sigma$.
\end{lemma}

\begin{proof}
	Set $\tau := 1 + \delta/2$.
	For a sufficiently large $q > 0$, choose
	$k := \lfloor q\tau U\rfloor$.
	The measure $q^{k + 1}u^ke^{-qu}\, du/k!$ has total mass $1$
	and exponential moments $(q/(q - t))^{k + 1}$ for $t < q$.
	The exponential Markov inequality bounds its two tails using
	the function $I(v) := v - 1 - \log v$.
	The ratios of the two endpoints to the mean tend to
	$1/\tau < 1$ and $(1 + \delta)/\tau > 1$, respectively.
	Since $I$ is positive at both values, there is a constant
	$c > 0$, depending only on $\delta$, such that the mass
	outside $[U, (1 + \delta)U]$ is at most $2e^{-ck}$ for
	sufficiently large $U$.

	Choose $q$ large enough that $q\tau > 1$ and
	$\log((q + 2)/q) < c$, and set $\sigma := q + 2$.
	The integral in the statement is then at most
	$2q^{-k - 1}e^{-ck} \ll \sigma^{-k}$.
	This choice ensures that $k \geq U$ and
	$k \asymp U$ for sufficiently large $U$.
\end{proof}

Lemma~\ref{lem:gamma-kernel} controls the integral outside
one interval. Inside that interval, a different difficulty
remains: an upper bound for $g$ alone does not bound the
absolute value of its transform.
To use precisely the bound available, \cite{alpoge}
combines $|F^{(k)}(\sigma + it)|$ with
$(-1)^kF^{(k)}(\sigma)$, for real $t$.
After division by $k!$, this sum can be bounded using only
the positive part of $g$.
The proof below compares that upper bound with the faster
growth forced by a pole of real part greater than
$\vartheta$.

\begin{proof}[Proof of Proposition~\ref{prop:window-criterion}]
	Increase $C$ if necessary so that $C \geq 0$.
	In logarithmic coordinates, the hypothesis on $M_{\calx}$
	provides arbitrarily large $U$ such that, for every
	$u \in [U, (1 + \delta)U]$,
	\[
		g(u) \leq Ce^{\vartheta u}.
	\]
	Choose $\sigma$ as in Lemma~\ref{lem:gamma-kernel}, and set
	$R := \sigma - \vartheta$.
	The factor $u^k/k!$ from Lemma~\ref{lem:gamma-kernel}
	appears after differentiating $k$ times and dividing by $k!$.
	Absolute convergence justifies differentiation under the
	integral for $F$. For real $t$, write
	\[
		A_k(t) := \frac{(-1)^k}{k!}F^{(k)}(\sigma + it)
		= \int_0^\infty \frac{u^k}{k!}
			g(u)e^{-\sigma u}e^{-itu}\, du.
	\]
	Write $g(u)_+ := \max(g(u), 0)$.
	Since $g$ is real-valued,
	\[
		|A_k(t)| + A_k(0)
		\leq 2\int_0^\infty \frac{u^k}{k!}
			g(u)_+e^{-\sigma u}\, du.
	\]
	On $[U, (1 + \delta)U]$, the assumed upper bound for $g$
	and positivity of the integrand imply
	\[
		\int_U^{(1 + \delta)U} \frac{u^k}{k!}Ce^{-Ru}\, du
		\leq C\int_0^\infty \frac{u^k}{k!}e^{-Ru}\, du
		= CR^{-k - 1}.
	\]
	On the complement, the rough bound $|g(u)| \ll e^{2u}$
	is sufficient by Lemma~\ref{lem:gamma-kernel}.
	Consequently, along an unbounded sequence of integers $k$,
	\begin{equation}
	\label{eq:derivative-upper-bound}
		|A_k(t)| + A_k(0) \ll R^{-k},
	\end{equation}
	uniformly for real $t$.
	The implied constant is independent of the interval and of $t$.

	It remains to compare Equation~\ref{eq:derivative-upper-bound}
	with the contribution of a pole of $F$.
	Suppose that $F$ has a pole with real part greater
	than $\vartheta$. The argument separates into two
	cases, according to the poles nearest to the real point
	$\sigma$.

	First, suppose that the unique nearest pole is real, say
	$\beta$, and that $d := \sigma - \beta < R$.
	Choose $r$ with $d < r < R$ such that the disk of radius $r$
	centered at $\sigma$ contains no other pole.
	By Equation~\ref{eq:positive-multiplicity-residue},
	the residue $c$ at $\beta$ is positive.
	After subtracting $c/(s - \beta)$, the remainder is
	holomorphic on the disk of radius $r$, so that Cauchy's
	estimates imply
	\[
		A_k(0) = \frac{c}{d^{k + 1}} + O(r^{-k}).
	\]
	Since $d < R$, the resulting lower bound for $A_k(0)$
	contradicts Equation~\ref{eq:derivative-upper-bound}
	at $t = 0$.

	In every other case, there is a real $t$ and a unique pole
	$\rho$ nearest to $z := \sigma + it$ such that, on writing
	$d := |z - \rho|$,
	\begin{align*}
		d & < R, \\
		d & < \dist
			(\sigma, \{\text{poles of }F\}).
	\end{align*}
	To see this, suppose first that a nonreal pole is nearest to
	$\sigma$ at distance less than $R$.
	Move the center a small distance vertically towards this
	pole, thereby decreasing its distance to the center.
	If no pole has distance less than $R$ from $\sigma$, instead
	move the center to the imaginary part of a pole with
	real part greater than $\vartheta$.
	In either case, the displayed inequalities are strict and
	persist under a further sufficiently small perturbation.
	The perturbation can be chosen so that the nearest pole is
	unique. Indeed, only finitely many poles are relevant in the
	compact region under consideration, and equality of the
	distances to two different poles excludes at most one point
	of the vertical line. Poles with the same imaginary part
	cannot be equidistant from points on $\Re(s) = \sigma$,
	since their real parts are less than $\sigma$.

	Choose $r > d$ smaller than $R$, the distance from
	$\sigma$ to every pole, and the distance from $z$ to every
	pole other than $\rho$.
	Let $c \neq 0$ be the residue at $\rho$. Subtracting its
	principal part makes Cauchy's estimates applicable at $z$;
	at $\sigma$, the function $F$ is already holomorphic
	on the disk of radius $r$. Consequently,
	\begin{align*}
		A_k(t) & = \frac{c}{(z - \rho)^{k + 1}} + O(r^{-k}), \\
		A_k(0) & = O(r^{-k}).
	\end{align*}
	Hence
	\[
		|A_k(t)| + A_k(0)
		\geq |c|d^{-k - 1} - O(r^{-k}),
	\]
	which again contradicts
	Equation~\ref{eq:derivative-upper-bound}.
	Thus $F$ has no pole in $\Re(s) > \vartheta$.
	By Equation~\ref{eq:positive-multiplicity-residue},
	$L(s, \chi)$ has no zero in $\Re(s) > \vartheta$
	for any $\chi \in \calx$.
\end{proof}

\subsection{Excluding zeros on both sides of the critical line}

To apply Proposition~\ref{prop:window-criterion} to
$\calg_\psi$, recall that Equation~\ref{eq:family} expresses
it as a positive linear combination of the real parts of
the corrected sums $G_\chi$, including $G_\psi$.
Thus the upper bound for $\calg_\psi$ sought in
\cite{alpoge} rules out a zero of $L(s, \psi)$ to the right
of the critical line.
The functional equation then treats the other half of the strip.
For completeness, the following deduction also includes the
passage from primitive characters to all Dirichlet characters.

\begin{proposition}
\label{prop:final-reduction}
	If Equation~\ref{eq:window-target} holds for every primitive
	character $\psi$ and every $\eta > 0$, then GRH holds for
	all Dirichlet $L$-functions.
\end{proposition}

\begin{proof}
	Suppose that $L(s, \psi) = 0$ with $\Re(s) > 1/2$.
	Choose $\vartheta$ with
	$1/2 < \vartheta < \min(\Re(s), 1)$, and set
	$\eta := \vartheta - 1/2$.
	By Proposition~\ref{prop:window-criterion}, with
	$\delta = 1/2$, the bound in Equation~\ref{eq:window-target}
	excludes this zero.
	Thus every primitive Dirichlet $L$-function is
	nonzero to the right of the critical line.

	To treat the other half of the critical strip, let $\chi$
	be primitive of conductor $q$, and let
	$\kappa_\chi \in \{0, 1\}$ satisfy
	$\chi(-1) = (-1)^{\kappa_\chi}$.
	The completed function
	\[
		\Lambda(s, \chi)
		:= \paren{\frac{q}{\pi}}^{(s + \kappa_\chi)/2}
			\Gamma\paren{\frac{s + \kappa_\chi}{2}}
			L(s, \chi)
	\]
	satisfies the functional equation
	$\Lambda(s, \chi)
	= \varepsilon_\chi\Lambda(1 - s, \ol\chi)$,
	where $|\varepsilon_\chi| = 1$.
	Since the gamma factors have neither poles nor zeros in
	$0 < \Re(s) < 1$, a zero to the left of the critical line
	would give a zero to its right for $\ol\chi$.
	Thus every zero in the critical strip has real part $1/2$.

	Finally, let $\chi$ be any Dirichlet character modulo $N$,
	induced by a primitive character $\chi^*$ of conductor $q$.
	Then
	\[
		L(s, \chi)
		= L(s, \chi^*)
		\prod_{\substack{p \mid N\\ p \nmid q}}
			(1 - \chi^*(p)p^{-s}).
	\]
	For $\Re(s) > 0$, each added factor is nonzero because
	$|\chi^*(p)p^{-s}| < 1$.
	The conclusion follows for all Dirichlet characters,
	including the Riemann hypothesis in conductor $1$.
\end{proof}


\section{Recovering sums over prime powers
from divisibility of automorphic periods}
\label{sec:fourier}

Proposition~\ref{prop:window-criterion} turns upper bounds
for $\calg_\psi$ into nonvanishing of Dirichlet
$L$-functions. To obtain the sums over prime powers that
occur in $\calg_\psi$, \cite{alpoge} bounds the valuations
of the normalized automorphic periods $P_\alpha(f, g)$
from Section~\ref{subsec:intro-estimates} at finite
primes of their coefficient field $K$.
Character orthogonality provides the connection: just as
Dirichlet~\cite{dirichlet1837} separated residue classes using
characters, the argument here expresses a condition on
Frobenius as a sum of character values.
Proposition~\ref{prop:fourier} makes this relation explicit,
including the main term subtracted to obtain the functions
$G_\chi$. The choices of the integers $w_{j, \rho}$ from
Section~\ref{subsec:intro-estimates}, together with
averages over characters, then recover $\calg_\psi$.

\subsection{Expressing the Frobenius condition with characters}

A quadratic character distinguishes the coset in an abelian
Galois group whose Frobenius elements contribute to the
divisibility of period values in \cite{alpoge}.
The relation between the Frobenius condition and character
values can be stated in a finite group, before choosing
the abelian extension of $\Q$.
Let $\Gamma$ be a finite abelian group, written additively,
and let $\kappa : \Gamma \longrightarrow \{\pm1\}$ be a
nontrivial quadratic character.
Set $\Phi := \ker\kappa$ and $f := |\Phi|$, so that
$|\Gamma| = 2f$, and write $\widehat\Gamma$ for the character
group of $\Gamma$.

There is a small complication at ramified primes: a Frobenius
element is defined only modulo the inertia subgroup.
Averaging the character values over inertia removes the choice
of a representative and produces the coefficients of the
associated primitive Dirichlet $L$-function.
To make this explicit, for each prime $p$, take a subgroup
$I_p \subseteq \Gamma$ and a class $F_p \in \Gamma/I_p$.
To evaluate a character without choosing a preferred lift of
$F_p$, for each $j \geq 1$ and $\chi \in \widehat\Gamma$,
consider the average
\[
	a_\chi(p^j)
	:= \frac{1}{|I_p|}\sum_{h \in I_p}\chi(jF_p + h).
\]
If $\chi$ is trivial on $I_p$, the average equals
$\chi(F_p)^j$; otherwise it is zero. In particular, it is
independent of the chosen lift.
Extend $a_\chi$ multiplicatively, with $a_\chi(1) := 1$.
When $\Gamma$, $I_p$, and $F_p$ come from an abelian
extension of $\Q$, the numbers $a_\chi(n)$ are the coefficients
of the primitive Dirichlet $L$-function associated to $\chi$,
including at ramified primes.

Summing over characters recovers the indicator of the
Frobenius condition: for $g \in \Gamma$, character
orthogonality gives
\begin{equation}
\label{eq:inertia-orthogonality}
	\frac{1}{f}\sum_{\chi \in \widehat\Gamma}
		\ol{\chi(g)}a_\chi(p^j)
	= \frac{2}{|I_p|}\mathbf1_{\{g - jF_p \in I_p\}}.
\end{equation}
Indeed, the inner sum over characters is $|\Gamma|$ precisely when
$jF_p + h = g$, and is zero otherwise.
Although individual characters may take complex values, their
sum on the left is therefore real and nonnegative. This is the
identity that expresses the Frobenius condition at $p^j$
as a sum of character values.

In the lower bounds for valuations of $P_\alpha(f, g)$
in \cite{alpoge}, a prime power $p^j$ contributes only
while $a/p^j$ exceeds a positive parameter $w_\rho$.
In the automorphic application, these parameters specify
the blocks of Harish--Chandra parameters added by theta
lifting, as described in Section~\ref{subsec:theta-lifts}.
For the character identity below, however, $a$ and the
$w_\rho$ may be arbitrary positive real numbers.
The parameters $w_\rho$ are indexed by $\Phi$, whereas
the Frobenius terms run over $\Gamma \setminus \Phi$.
To match the indices, choose $c \in \Gamma \setminus \Phi$
and $t \in \Phi$, and use the bijection
$\rho_t(g) := c + g + t$ from $\Gamma \setminus \Phi$ to $\Phi$.
For the collection $w = (w_\rho)_{\rho \in \Phi}$,
the relevant sum is
\begin{equation}
\label{eq:arithmetic-sum}
	\cala(a, t, w)
	:= \frac{1}{f}\sum_{g \notin \Phi}
		\sum_{\chi \in \widehat\Gamma}\ol{\chi(g)}
		\sum_{n \geq 1}\Lambda(n)a_\chi(n)
		\paren{\frac{a}{n} - w_{\rho_t(g)}}_+,
\end{equation}
where $u_+ := \max(u, 0)$.
Each sum over $n$ is finite.
Equation~\ref{eq:inertia-orthogonality} expresses the same
quantity as
\[
	\cala(a, t, w)
	= \sum_p\log p\sum_{j \geq 1}\frac{2}{|I_p|}
		\sum_{\substack{g \notin \Phi\\ g - jF_p \in I_p}}
		\paren{\frac{a}{p^j} - w_{\rho_t(g)}}_+.
\]
In particular, $\cala(a, t, w) \geq 0$. The second expression
keeps the contributions to divisibility of period values visible
at each prime,
while Equation~\ref{eq:arithmetic-sum} expresses the same sum
in terms of the characters of Dirichlet $L$-functions.

\subsection{Removing the main contribution}
\label{subsec:fourier-correction}

The lower bounds for valuations involve $\cala(a, t, w)$,
whereas Proposition~\ref{prop:window-criterion} concerns
linear combinations of the corrected sums $G_\chi$.
To pass between these expressions,
\cite{alpoge} first collects the correction terms
in the definitions of $G_\chi$.
To relate the character calculation to the functions
$G_\chi$, take $\Gamma = \Gal(E/\Q)$ for an abelian
CM extension $E/\Q$ containing an imaginary quadratic
field, and let $\kappa$ be the quadratic character
corresponding to that subfield.
For each prime $p$, take $I_p$ to be the inertia subgroup
and $F_p$ the Frobenius class in $\Gamma/I_p$.
Use the same letter for a character of $\Gamma$ and
its associated primitive Dirichlet character.
Then $a_\chi(n) = \chi(n)$.

For each nonprincipal $\chi$, put
$\ell_\chi := L'(1, \chi)/L(1, \chi)$.
These logarithmic derivatives are defined because
$L(1, \chi) \neq 0$.
In particular, $\ell_\kappa$ is real, since $\kappa$
is real-valued.

Set $S_\chi(y) := 0$ for $0 < y < 1$.
The definitions in Section~\ref{subsec:intro-prime-powers}
then extend to every $y > 0$ by
\begin{align*}
	G_\chi(y)
	& := S_\chi(y) + y\ell_\chi
		\qquad\text{if }\chi \neq \one, \\
	G_\one(y)
	& := S_\one(y) - y\log y + (1 + \gamma)y.
\end{align*}
Since $\cala(a, t, w)$ sums over the nontrivial coset of
$\ker\kappa$, only the corrections for the trivial character
and $\kappa$ survive.

The surviving corrections form the real main term
\begin{equation}
\label{eq:fourier-main}
	\calm(a, w)
	:= a\paren{\log a - 1 - \gamma + \ell_\kappa
		- \frac{1}{f}\sum_{\rho \in \Phi}\log w_\rho}.
\end{equation}
After subtracting $\calm(a, w)$, the resulting expression
is a linear combination of the functions $G_\chi$.
More precisely,
we obtain the following identity.

\begin{proposition}
\label{prop:fourier}
	For $\cala$ and $\calm$ as in
	Equations~\ref{eq:arithmetic-sum} and~\ref{eq:fourier-main},
	\begin{equation}
	\label{eq:fourier-balance}
		\cala(a, t, w) - \calm(a, w)
		= \frac{1}{f}\sum_{g \notin \Phi}
			\sum_{\chi \in \widehat\Gamma}
			\ol{\chi(g)}w_{\rho_t(g)}
			G_\chi\!\paren{\frac{a}{w_{\rho_t(g)}}}.
	\end{equation}
\end{proposition}

\begin{proof}
	Since $w > 0$,
	$(a/n - w)_+ = w(a/(wn) - 1)_+$.
	Thus the inner sum over $n$ in
	Equation~\ref{eq:arithmetic-sum} is
	$w_{\rho_t(g)}S_\chi\paren{a/w_{\rho_t(g)}}$.
	For $\chi \neq \one$, the correction is $-a\ell_\chi$;
	for the trivial character, it is
	\[
		a\log a - a\log w_{\rho_t(g)} - (1 + \gamma)a.
	\]
	To see which corrections survive, sum over the nontrivial
	coset:
	\[
		\frac{1}{f}\sum_{g \notin \Phi}\ol{\chi(g)}
		= \begin{cases}
			1 & \text{if } \chi = \one, \\
			-1 & \text{if } \chi = \kappa, \\
			0 & \text{otherwise}.
		\end{cases}
	\]
	Among the nonprincipal characters, only $\chi = \kappa$
	therefore contributes a correction, namely $a\ell_\kappa$.
	Moreover, since $\rho_t$ is a bijection, the terms involving
	the logarithms of the parameters $w_\rho$ sum to
	$-(a/f)\sum_{\rho \in \Phi}\log w_\rho$.
	Together with the correction for $\one$, these terms
	give $\calm(a, w)$ in Equation~\ref{eq:fourier-main}.
\end{proof}

Only logarithmic derivatives at $1$ occur in this identity.
\begin{remark}
\label{rem:correction-at-one}
	The correction uses logarithmic derivatives only at $1$,
	where the nonprincipal Dirichlet $L$-functions are already
	known to be nonzero. Thus Equation~\ref{eq:fourier-balance}
	does not depend on nonvanishing inside the critical strip.
\end{remark}

The quantity to be bounded by automorphic periods is
therefore the excess $\cala(a, t, w) - \calm(a, w)$.
To use such a bound for $\calg_\psi(x)$, however,
\cite{alpoge} still has to retain the characters occurring
in Equation~\ref{eq:family} and arrange that their
arguments are close to $x$.

\subsection{Retaining the required characters and arguments}

The identity in Equation~\ref{eq:fourier-balance} sums over
all characters of $\Gamma$, while $\calg_\psi$ involves only
the primitive characters inducing powers of $\psi$.
Moreover, the arguments of $G_\chi$ are the ratios
$a/w_\rho$. To make the desired arguments close to $x$,
\cite{alpoge} chooses the integers $w_\rho$ specifying
the real automorphic representations at two different scales.
At selected complex places of $E$, the argument $a/w$
of $G_\chi$ is close to $x$; at the other complex places
it is much larger.
There, bounds for
$G_\chi(a/w)$ follow from regions in which the associated
$L$-functions have no zeros.
Averaging over a subgroup of the Galois group retains
the required characters.
To describe both this average and the parameters $w_\rho$,
\cite{alpoge} chooses an identification
\[
	\Gamma = \Gal(E/\Q) \simeq (\Z/2\Z)^2 \times H
\]
for a finite abelian group $H$, such that
$\kappa(\epsilon_1, \epsilon_2, h) = (-1)^{\epsilon_1}$.
After fixing one complex embedding of $E$,
the elements of $\Gamma$ label all embeddings $E \to \C$.
The complex places of $E$ are pairs of conjugate embeddings,
so their labels lie in the quotient of $\Gamma$ by complex
conjugation.
Since $\kappa$ corresponds to an imaginary quadratic
subfield, it takes the value $-1$ on complex conjugation.
Thus $\Phi = \ker\kappa$ contains one label from each
conjugate pair.
These representatives form a CM type of $E$, meaning
a choice of one embedding from each complex-conjugate pair.
They label the complex places indexing $w_\rho$.
At unramified finite primes, Frobenius acts on the complex
places. In the chosen representatives, this action includes
complex conjugation whenever the transported embedding lies
outside the CM type.

For each translate $u \in H$, \cite{alpoge} chooses
positive integers $w_{u, j, \rho}$, with
$1 \leq j \leq m$ and $\rho \in \Phi$.
At the real place of $E^+$ corresponding to $\rho$,
these integers specify the blocks of Harish--Chandra
parameters added to the representations in the $j$th
theta lift. Thus $w_{u, j, \rho}$ is the parameter denoted
by $e_{j - 1, \rho}$ in
Section~\ref{subsec:theta-lifts}, for the choice indexed by $u$.
The sets $T$ and $T_2$ label two selected sets of complex
places of $E$. Each $t \in T$ has a positive parameter $a_t$.
The places labeled by $T_2$ must occur sparsely in short
segments of Frobenius orbits. In
Section~\ref{subsec:period-bound}, \cite{alpoge} obtains
this property by adapting Behrend's~\cite{behrend1946}
construction.
For a small $\varepsilon > 0$, set $b := \exp(x^\varepsilon)$
and $b' := xb/\exp(x^{\varepsilon/3})$.
The parameters satisfy $a_t/b = x + O(1)$.
At the places labeled by $T_2$, the integers
$w_{u, j, \rho}$ lie between $b$ and $b + \eta_w + 1$,
where $\eta_w$ is much smaller than $b$.
Thus $a_t/w_{u, j, \rho}$ is close to $x$ at these places.
At every remaining complex place, including those labeled
by $T$, \cite{alpoge} chooses these integers so that
$w_{u, j, \rho} \leq 2b'$ for sufficiently large $x$.
Since $a_t/b = x + O(1)$, it follows that
$a_t/w_{u, j, \rho} \gg \exp(x^{\varepsilon/3})$.
This much larger argument is the reason for the second choice
of scale: estimates for $L$-functions in regions without zeros
control the terms $G_\chi(a_t/w)$ at these places. The
choice of parameters accounts for the dependence of those
estimates on the characters and conductors. The terms whose
arguments are close to $x$ are the ones retained.

It remains to select the characters. For a subgroup
$H_0 \subseteq H$, orthogonality gives
\[
	\sum_{u \in H_0}\chi(u)
	= \begin{cases}
		|H_0| & \text{if } \chi|_{H_0} = \one, \\
		0 & \text{otherwise},
	\end{cases}
\]
so that averaging over $H_0$ retains precisely the characters
trivial on $H_0$.
In \cite{alpoge}, the subgroup $H_0$ and the selected
complex places are chosen so that the primitive characters
inducing powers of $\psi$ survive this average.

The terms defining $\calg_\psi$ are now present in the
averaged identity, but two errors remain: the contributions
of other characters that survive the average, and the
replacement of arguments close to $x$ by $x$ itself.
In Section~\ref{sec:numerical}, \cite{alpoge} bounds
both errors as the fields, conductors, and weights vary.

It remains to obtain the upper bound for
$\cala(a, t, w) - \calm(a, w)$ to be used in the
averaged form of Equation~\ref{eq:fourier-balance}.
In Section~\ref{sec:theta}, \cite{alpoge} relates
$\cala(a, t, w)$ to the valuations of the normalized
periods $P_\alpha(f, g)$ at finite primes of $K$,
and compares those valuations with Petersson norms of
theta lifts and dimensions of spaces of automorphic forms.
The constants in that comparison reproduce
$\calm(a, w)$, leaving a bound for the required excess.


\section{Bounding sums over prime powers with automorphic periods}
\label{sec:theta}

After the character calculation in Section~\ref{sec:fourier},
the remaining problem is to bound
$\cala(a, t, w) - \calm(a, w)$.
At first, this may seem rather far from automorphic forms.
The connection in \cite{alpoge} comes from the
normalized automorphic pairings $P_\alpha(f, g)$ over
the coefficient number field $K$.
The valuations of $P_\alpha(f, g)$ at finite places of $K$
contain the summands of $\cala(a, t, w)$, while bounds for
the absolute values at the archimedean places limit how
divisible $P_\alpha(f, g)$ can be, as in the product formula.
The comparison
is useful only if its constants also recover $\calm(a, w)$:
the desired bound concerns $\cala(a, t, w) - \calm(a, w)$.

The comparison of finite valuations with archimedean norms
requires two further steps.
To obtain enough divisibility of period values relative to
the errors in their archimedean estimates, \cite{alpoge}
repeats the theta correspondence. It also varies the spaces
of automorphic forms being paired with the fixed test space
$W$. Pairing with elements of $W$ gives period maps into
the dual lattice $C$ introduced in
Section~\ref{subsec:intro-estimates}.
If the images of the period maps were confined to a small
subspace of $C \otimes_{\calo_K} K$, they would say little
about the covolume of $C$.
The linear algebra in Section~\ref{subsec:theta-slopes}
is what allows \cite{alpoge} to use enough of these images
to bound the mean slope of $C$.
Figures~\ref{fig:geometry} and~\ref{fig:theta-periods}
show how the construction of the periods and the bounds
for covolumes of lattices of automorphic forms enter the
estimate for $\cala(a, t, w) - \calm(a, w)$.

\subsection{Increasing divisibility of period values
by repeated theta lifts}
\label{subsec:theta-lifts}

Before describing the Bessel and Fourier--Jacobi pairings
used in the successive theta lifts, it helps to recall where the
theta correspondence came from. Its underlying representations
grew out of questions in quantum mechanics: a linear change of
position and momentum preserving the commutation relations
should, when possible, be realized by a unitary operator.
Van Hove~\cite{vanhove1951} had already studied this problem
for canonical transformations. In the real case,
Segal~\cite{segal1959} recognized the resulting projective
representation, and Shale~\cite{shale1962} developed the theory
in his study of the linear symmetries of free boson fields.
In his later account, Segal~\cite[pp.~31--33]{segal1963}
explained the relation to quantum mechanics and to van Hove's
work.

The passage to number theory required an extension to local
fields and adeles. In making this extension,
Weil~\cite[pp.~143--144]{weil1964} sought to understand the
modularity of theta series and the appearance of symplectic
groups in Siegel's theory of quadratic forms. He explicitly
credited Segal~\cite{segal1963} for the principle of his
existence proof and for the starting point in locally compact
abelian groups. Howe~\cite{howe1979} then organized the
representation theory around reductive dual pairs: two
reductive groups acting as mutual centralizers in a symplectic
group. Restricting the Weil representation to such a pair
made it possible to pass between representations of its two
members.

\subsubsection*{The unitary groups and the theta integral}

Let $E$ be the auxiliary CM field from
Section~\ref{sec:fourier},
with maximal totally real subfield $E^+$.
For a nondegenerate Hermitian space $(V, h_V)$ over $E$,
write $U(V)$ for the algebraic group over $E^+$
preserving $h_V$.
Its $E^+$-points are the
$E$-linear automorphisms $g$ satisfying
$h_V(gv, gw) = h_V(v, w)$ for every $v, w \in V$.
At a real place $\tau$ of $E^+$, a Hermitian form of
signature $(p_\tau, q_\tau)$ gives the real group
$U(p_\tau, q_\tau)$.
Thus a totally definite Hermitian space gives a compact
unitary group at every real place.

To write a theta kernel, first take a Hermitian space $V$
and a skew-Hermitian space $V'$ over $E$.
The trace of the tensor product of their forms makes
$V \otimes_E V'$ a symplectic space over $E^+$, on which
$U(V) \times U(V')$ acts as a reductive dual pair.
Multiplying a Hermitian form by an element
$\delta \in E^\times$ with $\bar\delta = -\delta$ makes it
skew-Hermitian without changing its unitary group.
Thus the theta correspondence for a Hermitian space and a
skew-Hermitian space also applies when both unitary groups
are described using Hermitian spaces; see
Gan~\cite[\S~1.7 and \S~2.2]{gan2023theta}
for these conventions.

Write $\A_F$ and $\A_{F, f}$ for the adeles and finite
adeles of a number field $F$.
The Weil representation also depends on a nontrivial
additive character $\psi_0$ of $E^+ \backslash \A_{E^+}$
and two unitary Hecke characters $\eta_V$ and $\eta_{V'}$
of $E^\times \backslash \A_E^\times$.
For the quadratic character $\omega_{E/E^+}$
associated to $E/E^+$, their restrictions satisfy
\begin{align*}
	\eta_V|_{\A_{E^+}^\times}
		& = \omega_{E/E^+}^{\dim_E V}, \\
	\eta_{V'}|_{\A_{E^+}^\times}
		& = \omega_{E/E^+}^{\dim_E V'}.
\end{align*}
The role of the Hecke characters is to specify lifts of
the unitary groups to the metaplectic group, the central
extension of the adelic symplectic group by the unit circle
$S^1$; see Gan~\cite[\S2.3 and \S3.2]{gan2023theta}.
Kudla~\cite{kudla1994splitting} constructed these splittings.
Pulling back the Weil representation along the splitting
gives a representation $\omega$ of
$U(V)(\A_{E^+}) \times U(V')(\A_{E^+})$.

Choose a polarization
$V \otimes_E V' = \mathbb X \oplus \mathbb Y$
into maximal isotropic subspaces. In the corresponding
Schr\"odinger model, $\omega$ acts on the Schwartz--Bruhat
space $\cals(\mathbb X(\A_{E^+}))$.
For $\varphi$ in this space, the theta kernel is
\[
	\theta_\varphi(g, h)
		= \sum_{x \in \mathbb X(E^+)}
			(\omega(g, h)\varphi)(x).
\]
For an algebraic group $G$ over $E^+$, write
$[G] := G(E^+) \backslash G(\A_{E^+})$.
For a cusp form $f$ on $[U(V)]$, its theta lift is
given by
\[
	\Theta_\varphi f(h)
		= c_V \int_{[U(V)]}
			\theta_\varphi(g, h) f(g)\,dg.
\]
The factor $c_V > 0$ records the normalization of the
Petersson pairing. With this definition,
$f \mapsto \Theta_\varphi f$ is $\C$-linear, as are
the theta lifting maps used in \cite{alpoge}.
In the convention of Gan, Qiu, and
Takeda~\cite[\S11.2]{gan-qiu-takeda2014}, the integral
contains $\bar f$; replacing $f$ by its conjugate passes
between the two conventions.
For cuspidal $f$ the integral converges absolutely and
defines an automorphic form on $[U(V')]$.

\subsubsection*{Which groups occur in the successive theta lifts}

To follow both arguments of the period pairing through
theta lifting, \cite{alpoge} uses two sequences of
Hermitian spaces $X_j$ and $Y_j$.
Write $k := \dim_E X_0$.
Let $m$ denote
the number of theta lifts in each sequence.
Both $k$ and $m$ are even.
Put $r := k + m - 1$, and choose an odd integer
$h \geq r + 5$ to govern the lengths of the blocks of
Harish--Chandra parameters added by theta lifting.
For $0 \leq j \leq m$, the dimensions are
\begin{align*}
	\dim_E X_j & = k + j(h + 1), \\
	\dim_E Y_j & = r + jh.
\end{align*}
At every real place, $X_j$ is positive definite and $Y_j$
has signature
\[
	\paren{r + jh - \left\lfloor\frac{m - j}{2}\right\rfloor,
		\left\lfloor\frac{m - j}{2}\right\rfloor}.
\]
Thus $Y_0$ has signature $(k + m/2 - 1, m/2)$, whereas
$Y_m$ is totally definite.
The isometric embeddings are
$X_j \hookrightarrow Y_j$ for $j < m$ and
$Y_m \hookrightarrow X_m$.
Notice that the direction reverses at the last stage:
$Y_m$ has codimension one in $X_m$.

The choice of representations at infinity is especially
explicit for the definite groups $U(X_j)$.
At a real place, each local component is an irreducible
representation of the compact group $U(\dim_E X_j)$.
Recall that an irreducible representation of $U(n)$ has
an integral highest weight
$\lambda_1 \geq \cdots \geq \lambda_n$.
Its Harish--Chandra parameters are the shifted numbers
$\lambda_i + (n + 1)/2 - i$ for $1 \leq i \leq n$.
These parameters describe the infinitesimal character,
meaning the character by which the centre of the enveloping
algebra of the complexified Lie algebra of $U(n)$ acts.

Label the real places by embeddings $\tau$ in the chosen
CM type of $E$.
For the theta lift from $U(X_j)$ to $U(X_{j + 1})$,
\cite{alpoge} retains the old Harish--Chandra parameters
and adds the block
\[
	-e_{j, \tau} + \frac{h}{2}, \quad
	-e_{j, \tau} + \frac{h}{2} - 1, \quad
	\ldots, \quad -e_{j, \tau} - \frac{h}{2},
\]
where $e_{j, \tau}$ is a given integer.
The scalar parameters in Section~\ref{sec:fourier} are
$w_{j + 1, \tau} = e_{j, \tau}$: the centre of
the added block is $-w_{j + 1, \tau}$.
The real local representations for $U(Y_j)$ instead acquire
blocks of length $h$, together with twists by
characters. Thus the two sequences of theta lifts add different
numbers of Harish--Chandra parameters.
The initial automorphic representations, auxiliary Hecke
characters of $E^\times \backslash \A_E^\times$, finite
levels, and integral lattices are chosen along with these
parameters.
In particular, \cite{alpoge} imposes additional conditions
at an auxiliary rational prime on the initial spaces of
automorphic forms on $[U(X_0)]$. These conditions select
the subspaces used as domains of the maps $b_\alpha$, and are
written explicitly in Section~\ref{subsec:theta-slopes}.

Notice why the theta lift is repeated.
The favorable terms in the lower bounds for finite
valuations are summed over the $m$ theta lifts.
Repeating the construction therefore supplies the factor
$m$ in the principal contribution, while the changes
in normalization and integral lattices also have to be
accounted for.
The analogy proposed in \cite{alpoge} is with the method
of Stepanov~\cite{stepanov1969}. To bound the number of
points on a curve over a finite field, Stepanov constructed
a nonzero auxiliary polynomial that vanished to high order
at those points. He then bounded the number of points by
comparing the degree with the orders of vanishing.
Schmidt~\cite{schmidt1973} extended this approach
to general absolutely irreducible plane curves.
The number of theta lifts $m$ plays the part of the order
of vanishing in this analogy.
But taking more theta lifts also enlarges the spaces of automorphic
forms. In choosing $m$, \cite{alpoge} therefore compares the
additional contributions to the lower bounds for finite
valuations with the errors in estimating the Petersson norms
and dimensions of these spaces.

\subsubsection*{From Bessel periods to linear functionals}

The embeddings between $X_j$ and $Y_j$ allow automorphic
forms on $[U(X_j)]$ and $[U(Y_j)]$ to be paired.
The initial pairing is a Bessel period for the inclusion
$U(X_0) \subset U(Y_0)$ of algebraic groups over $E^+$.
The orthogonal complement of $X_0$ in $Y_0$ consists of
$(m - 2)/2$ hyperbolic planes and a nonisotropic line.
Choose a maximal isotropic flag in this complement, and let
$N$ be the unipotent radical of its stabilizer in $U(Y_0)$.
Choose a $U(X_0)$-invariant Bessel character $\nu$ of
$N(\A_{E^+})$, trivial on $N(E^+)$, from the flag and the
nonisotropic line as in Gan, Gross, and
Prasad~\cite[\S~12 and \S~23]{gan-gross-prasad2012}.
For cusp forms $f$ on $[U(X_0)]$ and $g$ on $[U(Y_0)]$,
normalize $[N]$ to have volume one and use the inclusion
$U(X_0) \subset U(Y_0)$ to define the Bessel period
\[
	\calb_\nu(f, g)
		= c_{X_0} \int_{[U(X_0)]}\int_{[N]}
			\overline{f(h)} g(nh)\overline{\nu(n)}\,dn\,dh.
\]
The inner integral extracts the Fourier coefficient of $g$
attached to $(N, \nu)$; the outer integral pairs its
restriction to $[U(X_0)]$ with $f$.
Thus $\calb_\nu$ is linear in $g$ and conjugate-linear in $f$.

The point of the two sequences of theta lifts is that these
pairings can be followed from one stage to the next.
Kudla~\cite{kudla1984} proved seesaw identities by
integrating a theta kernel in two orders.
In \cite{alpoge}, the resulting identities relate the
successive periods to the final restriction pairing for
$U(Y_m) \subset U(X_m)$, where the unipotent integral
has disappeared because the codimension is one.
At the intermediate stages, the difference
$\dim_E Y_j - \dim_E X_j = m - 1 - j$ alternates in parity.
The periods are Bessel periods for even $j$ and
Fourier--Jacobi periods for odd $j$; the latter include
an additional theta function in the integrand, as in
Gan, Gross, and Prasad~\cite[\S23]{gan-gross-prasad2012}.

\subsubsection*{The spaces and lattices for the period pairings}

The seesaw identities compare integrals of complex-valued
automorphic forms. To compare the archimedean sizes of
period values with their finite valuations,
\cite{alpoge} also specifies models over $K$ and integral
lattices in the spaces being paired.
On the $U(Y_0)$ side, the space of test automorphic
forms depends on choices at both real and finite places.
Fix the embedding $K \to \C$ used to realize the periods.
For the real places $\tau$ of $E^+$, let $\pi_\tau$
be the local representations used in \cite{alpoge}, and
put $\pi_\infty := \bigotimes_\tau\pi_\tau$,
a representation of $U(Y_0)(E^+ \otimes_\Q \R)$.
Choose a unit vector $v_\tau$ in each $\pi_\tau$, and
put $v_\infty := \bigotimes_\tau v_\tau$.

At finite places, fix the compact open subgroup
$\calk_f \subset U(Y_0)(\A_{E^+, f})$ and the locally
constant unitary character $\xi_f$ of $\calk_f$ used in
\cite{alpoge}.
Normalized averaging of right translations against
$\ol{\xi_f}$ gives a projector $R_f$ onto functions
$F$ satisfying $F(xk) = \xi_f(k)F(x)$ for $k \in \calk_f$.
Write $\wt W$ for the finite-dimensional complex space
of functions $\ol{\iota(v_\infty)}$, where
$\iota : \pi_\infty \to L^2([U(Y_0)])$ is continuous
and linear, is equivariant for
$U(Y_0)(E^+ \otimes_\Q \R)$, and satisfies
$R_f\circ\iota = \iota$.
The complex conjugation is the convention used to make
the normalized period bilinear.

At the places of $E^+$ above two auxiliary rational
primes, \cite{alpoge} chooses representations of finite
groups obtained by reducing $U(Y_0)$ modulo those places.
Let $e_f^0$ be the projector onto the corresponding
isotypic components of $\wt W$; it is given by a
central idempotent in the group algebra of the product
of these finite groups.
Let $W$ be the $K$-model of its image supplied by
\cite{alpoge}, so that $W \otimes_K \C = e_f^0\wt W$.

With this conjugate realization of the test automorphic
forms, the associated bilinear pairing is
$(f, g) \mapsto \ol{\calb_\nu(f, \ol g)}$.
The periods $P_\alpha$ also include the translates and
normalizations used in \cite{alpoge}.

For the initial definite group $U(X_0)$, let $\alpha$
index the highest weights at the real places, and write
$\calu_\alpha$ for the corresponding $K$-space of
algebraic automorphic forms, as in Gross~\cite{gross1999}.
They are functions on $U(X_0)(\A_{E^+, f})$ with values
in the algebraic representation of the restriction of
scalars $\Res_{E^+/\Q}U(X_0)$ specified by $\alpha$.
The functions are equivariant under $U(X_0)(E^+)$ and
invariant on the right under a compact open subgroup
$\calk_{\alpha, f}$, also chosen for each $\alpha$.
The period pairing uses their realization as
scalar-valued functions on $[U(X_0)]$.
Since $X_0$ is definite, the double quotient
$U(X_0)(E^+)\backslash
U(X_0)(\A_{E^+, f})/\calk_{\alpha, f}$ is finite.
A form is therefore determined by coefficient vectors
at representatives of these double cosets.
To specify which coefficient vectors are integral,
\cite{alpoge} realizes each coefficient representation
as a determinant twist of a representation on polynomials
in matrix entries.
A highest-weight vector in the polynomial representation
is a product of leading principal minors.
Replacing one row by itself plus $t$ times another and
taking the coefficient of $t^k$ defines a divided power
operator.
The $\Z$-span generated from the highest-weight vector
by repeated applications of these operators is the
integral Weyl module.
Tensoring these modules over $\Z$, one for each real
place, gives the coefficient lattice.

At each finite prime of $K$, \cite{alpoge} extends this
lattice to the local ring and transports it using a local
integral basis of the Hermitian lattice associated with
the double coset.
A form belongs to $\wt M_\alpha$ when its coefficient
vector at every double coset lies in the resulting
lattices at every finite prime.
These conditions define the $\calo_K$-lattice
$\wt M_\alpha \subset \calu_\alpha$.
At an auxiliary rational prime $T_\alpha$ splitting
completely in $E^+$, \cite{alpoge} takes the intersection
of the kernels of averaging operators for the
multiplicative groups of the residue fields.
This defines $\calu_\alpha^\circ$ and hence
$M_\alpha := \wt M_\alpha \cap \calu_\alpha^\circ$.
The averaging operators and the resulting dimension are
written out in Section~\ref{subsec:theta-slopes}.
For the lower bounds on valuations of period values,
\cite{alpoge} then constructs a finite-index sublattice
$M'_\alpha \subseteq M_\alpha$, with the same
$K$-span $\calu_\alpha^\circ$.

The downward theta lifts on the test automorphic forms
also supply the integral structure in $W$.
For a tuple $\boldsymbol\mu = (\mu_1, \ldots, \mu_m)$
of auxiliary Hecke characters, write
$\Theta_{\boldsymbol\mu}$ for the composite of the theta
lifts from $[U(Y_m)]$ down to $[U(Y_0)]$, with the
normalizations of \cite{alpoge}.
For algebraic automorphic forms on the definite group
$U(Y_m)$, the same construction from integral Weyl
modules in the coefficient representations gives the
lattice $\wt M_{\boldsymbol\mu}$.
Let $V^0_{\boldsymbol\mu}$ be the image of the finite-place
projector corresponding to $e_f^0$.
The image of
$\wt M_{\boldsymbol\mu}\cap V^0_{\boldsymbol\mu}$
under $\Theta_{\boldsymbol\mu}$ lies in $W$.

For each finite prime $\mfp$ of $K$, write
$\calo_{K, \mfp}$ for the localization of $\calo_K$.
The tuple $\boldsymbol\mu(\mfp)$ chosen in \cite{alpoge}
defines the local lattice $(M_W)_\mfp$ as the
$\calo_{K, \mfp}$-span of the downward theta images:
\[
	(M_W)_\mfp = \calo_{K, \mfp}\,
	\Theta_{\boldsymbol\mu(\mfp)}
	\paren{\wt M_{\boldsymbol\mu(\mfp)}
		\cap V^0_{\boldsymbol\mu(\mfp)}}.
\]
The construction in \cite{alpoge} shows that these local
lattices define a lattice in $W$.
Equip $M_W$ with its Petersson norms and
$C = \Hom_{\calo_K}(M_W, \calo_K)$ with the dual norms.

After the identifications in the seesaw identities and
the normalization by periods of CM abelian varieties,
\cite{alpoge} obtains $K$-bilinear pairings
$P_\alpha : \calu_\alpha^\circ \times W \to K$.
For the fractional ideal $\mfa_\alpha$ in
Section~\ref{subsec:theta-cancellation}, the valuations
of these pairings satisfy
$P_\alpha(M'_\alpha, M_W) \subseteq \mfa_\alpha$.
Consequently $N_\alpha = \mfa_\alpha^{-1}M'_\alpha$
has the same $K$-span as $M_\alpha$, and
$b_\alpha : N_\alpha \to C$, defined by
$b_\alpha(f)(g) = P_\alpha(f, g)$ for $g \in M_W$,
is integral.

To compare the operator norms of $b_\alpha$ with the
divisibility of the period values $P_\alpha(f, g)$,
\cite{alpoge} estimates Petersson norms of the theta lifts
at the archimedean places of $K$.
Rallis~\cite{rallis1987} developed formulas expressing such
norms through special values of $L$-functions and local
integrals. Gan, Qiu, and
Takeda~\cite{gan-qiu-takeda2014} treated the unitary case
in their work on the regularized Siegel--Weil formula.

To bound the norms of $b_\alpha$, \cite{alpoge} uses
the following identity on subspaces of $W$ with fixed
Hecke eigenvalues.
Fix a complex embedding of $K$.
Let $B$ be a simultaneous Hecke eigensystem occurring in
$W \otimes_K \C$, and write $W[B]$ for its eigenspace.
At an unramified finite prime $\mathfrak p$ of $E$, let
$B_{\mathfrak p}$ be its multiset of $r$ Satake parameters,
in the arithmetic normalization of \cite{alpoge}.
For the tuple $\boldsymbol\mu$ of auxiliary Hecke
characters, let $S_{\boldsymbol\mu}$ be the finite set
of primes omitted from the Euler products.

With $q_{\mathfrak p}$ the norm of $\mathfrak p$ and
$\mu_j(\mathfrak p)$ its unramified character value, put
\[
	L^{S_{\boldsymbol\mu}}(s, B \otimes \mu_j^{-1})
		= \prod_{\mathfrak p \notin S_{\boldsymbol\mu}}
			\prod_{\beta \in B_{\mathfrak p}}
			(1 - \beta\mu_j(\mathfrak p)^{-1}
			q_{\mathfrak p}^{-s})^{-1}.
\]
The parameters satisfy $|\beta| \leq q_{\mathfrak p}^{(r - 1)/2}$.
Since $h \geq r + 5$, the point $s = (h + 1)/2$ lies in
the region of absolute convergence.

Write $\Theta_{\boldsymbol\mu}^*$ for the adjoint with
respect to the Petersson inner products.
With its chosen normalizations, \cite{alpoge} expresses
the change in norms through the identity
\[
	\Theta_{\boldsymbol\mu}\Theta_{\boldsymbol\mu}^*
		\big|_{W[B]}
		= \kappa_0 \prod_{j = 1}^m
			L^{S_{\boldsymbol\mu}}
			\paren{\frac{h + 1}{2}, B \otimes \mu_j^{-1}}
			\Id_{W[B]}.
\]
The positive factor $\kappa_0$ is independent of the tuple
$\boldsymbol\mu$ and the Hecke eigensystem $B$.
The factor $\kappa_0$ contains the archimedean factors
from the formulas for Petersson norms, together with the
constants from the chosen measures and levels.
Thus the adjoint of $\Theta_{\boldsymbol\mu}$ multiplies
squared norms on $W[B]$ by the displayed scalar.
In Section~\ref{subsec:theta-slopes}, \cite{alpoge} uses
this identity to bound the norms of the period maps
$b_\alpha$ when comparing the mean slopes of $N_\alpha$
and $C$.

The bound for the operator norms of $b_\alpha$ retains
the constants in this identity. Together with the
dimensions of the spaces of
automorphic forms and the normalization of the periods
of abelian varieties with complex multiplication,
they recover the main term $\calm(a, w)$ that was subtracted
in Section~\ref{sec:fourier}. The equality responsible for
this agreement is written out in
Section~\ref{subsec:theta-cancellation}.

\subsection{From Hecke eigenvalues to Galois representations}
\label{subsec:automorphic-galois}

The formulas for Petersson norms in
Section~\ref{subsec:theta-lifts} use individual Hecke
eigenspaces. Projection onto these eigenspaces can introduce
denominators in the lattices of automorphic forms.
To control the denominators, \cite{alpoge} studies
congruences between Hecke eigenvalues by attaching Galois
representations to them, as used in
Section~\ref{sec:cohomology}.
The passage from automorphic to Galois representations has
two steps; keeping them separate explains the Tate twists
that occur in the cohomology groups.
First, base change transfers automorphic representations of
$U(V)(\A_{E^+})$, with $V$ totally definite, to automorphic
representations of $\GL_n(\A_E)$, where $n = \dim_E V$.
The resulting representations need not be cuspidal.
Instead, \cite{alpoge} keeps track of pairs $(\Pi_a, d_a)$,
where $\Pi_a$ is a unitary conjugate self-dual cuspidal
representation of $\GL_{n_a}(\A_E)$ and $d_a \geq 1$.
For the nontrivial automorphism $c$ of $E/E^+$,
conjugate self-duality is the isomorphism
$\Pi_a^c \simeq \Pi_a^\vee$ with the contragredient.
For a unitary group in $n$ variables, their dimensions satisfy
$\sum_a n_a d_a = n$.
At a finite place $w$ of $E$, write $\rec_{E_w}$ for the
local Langlands correspondence from irreducible admissible
representations of general linear groups over $E_w$ to
Weil--Deligne representations, and write $|\cdot|$ for the
normalized absolute value on $E_w$.
At an unramified place, the parameter of the base change is
\[
	\bigoplus_a \bigoplus_{j = 0}^{d_a - 1}
	\rec_{E_w}(\Pi_{a, w})
	\otimes |\cdot|^{(d_a - 1)/2 - j} \,.
\]
Thus even a single cuspidal representation can contribute
several different powers of the norm character.
M\oe glin and Waldspurger~\cite{moeglin-waldspurger1989}
classified the discrete spectrum of the general linear
groups in these terms. The weak base change from unitary
groups used here is of the kind established by
Labesse~\cite[Corollary~5.3]{labesse2011}.

The second step attaches a Galois representation to a
cuspidal constituent, after the appropriate norm twist.
The Frobenius eigenvalues and the Tate twists in
Section~\ref{sec:cohomology} depend on the normalization
of this construction.
Fix a rational prime $\ell$.
Write $G_E := \Gal(\ol E/E)$, fix an isomorphism
$\iota : \ol\Q_\ell \simeq \C$, and normalize local
reciprocity to send a uniformizer to geometric Frobenius.
For Hodge--Tate weights, use the convention in which the
cyclotomic character $\epsilon_\ell$ has weight $-1$;
a Tate twist $V(j)$ means $V \otimes \epsilon_\ell^j$.
Consider a regular algebraic polarized cuspidal pair
$(\Pi, \omega)$, with $\Pi$ a cuspidal automorphic
representation of $\GL_n(\A_E)$ whose archimedean
component $\Pi_\infty$ has the infinitesimal character
of an algebraic representation of $\Res_{E/\Q}\GL_n$.
The character $\omega$ of
$(E^+)^\times \backslash \A_{E^+}^\times$ has the same sign
at every real place, and polarization means
\[
	\Pi^c \simeq \Pi^\vee
	\otimes (\omega \circ N_{E/E^+} \circ \det).
\]
For each embedding $\sigma : E \hookrightarrow \C$, write
$a_{\sigma, 1} \geq \cdots \geq a_{\sigma, n}$ for
the highest weights of the algebraic representation whose
dual has the infinitesimal character of $\Pi_\infty$.
Write $G_{E_w}$ for the absolute Galois group of $E_w$.
For an $\ell$-adic representation $\rho$ of $G_{E_w}$,
assumed potentially semistable when $w \mid \ell$,
write $\WD(\rho)$
for its associated Weil--Deligne representation.
At $w \nmid \ell$, this is
Deligne's~\cite[\S8]{deligne1973constants} construction;
at $w \mid \ell$, it is
Fontaine's~\cite[\S2.3.7]{fontaine1994pst} construction.
The superscript $\Fss$ means Frobenius semisimplification,
which retains the monodromy operator.
Write $\HT_\tau$ for the multiset of Hodge--Tate weights
at $\tau$.

\begin{samepage}
	The passage from $\Pi$ to a Galois representation is part
	of the global Langlands correspondence for $\GL_n$.
	The following theorem brings together the constructions
	of Clozel, Harris, and
	Labesse~\cite{clozel-harris-labesse2011},
	Shin~\cite{shin2011}, and Chenevier and
	Harris~\cite{chenevier-harris2013}
	with the further results on local--global compatibility;
	the argument in \cite{alpoge} uses a weaker form,
	only needing compatibility at unramified places
	and the assertions about inertia, monodromy,
	and $\ell$-adic Hodge theory
	needed for the particular local representations it chooses.
	We use conventions that agree with
	Barnet-Lamb, Gee, Geraghty, and
	Taylor~\cite[\S1]{barnet-lamb-gee-geraghty-taylor2014local}.

	\begin{theorem}
	\label{thm:automorphic-galois}
		There is a continuous semisimple representation
		$r_{\ell, \iota}(\Pi) : G_E \longrightarrow
		\GL_n(\ol\Q_\ell)$ such that, at every finite place $w$,
		\begin{equation}
		\label{eq:galois-local}
			\iota\,\WD
			\paren{r_{\ell, \iota}(\Pi)|_{G_{E_w}}}
			^{\Fss}
			\simeq \rec_{E_w}
			\paren{\Pi_w \otimes |\det|^{(1 - n)/2}}.
		\end{equation}
		At $w \mid \ell$, the representation is de Rham, with
		\[
			\HT_\tau(r_{\ell, \iota}(\Pi))
			= \{a_{\iota\tau, j} + n - j : 1 \leq j \leq n\}
		\]
		for each $\tau : E \hookrightarrow \ol\Q_\ell$ inducing
		$w$. If $\Pi_w$ is unramified, the representation is
		crystalline at $w$.
	\end{theorem}
\end{samepage}

The construction of $r_{\ell, \iota}(\Pi)$ began with
Clozel~\cite{clozel1991}, Kottwitz~\cite{kottwitz1992},
and Harris and Taylor~\cite{harris-taylor2001}, who used
the cohomology of Shimura varieties under additional
hypotheses at finite places.
Clozel, Harris, and Labesse~\cite{clozel-harris-labesse2011}
used the stable trace formula for unitary groups to remove
the discrete-series hypothesis at a finite place,
under an additional regularity condition on the weights.
Independently, Shin~\cite{shin2011} obtained the
construction for all regular algebraic weights in odd
dimension, and under a weaker extra regularity condition
in even dimension.
Chenevier and Harris~\cite{chenevier-harris2013}
then used $\ell$-adic families of automorphic forms to
treat the remaining weights and established the
crystalline assertion in
Theorem~\ref{thm:automorphic-galois}.
These developments matter in \cite{alpoge}, where the
dimensions and weights vary with the parameters.

The identification of local parameters in
Equation~\ref{eq:galois-local} required further work,
which we also briefly summarize.
Harris and Taylor~\cite{harris-taylor2001}
(with different proofs by Henniart~\cite{henniart2000}
and Scholze~\cite{scholze-llc})
proved the local correspondence for $\GL_n(F)$ over a
nonarchimedean local field $F$ of characteristic zero.
For the Galois representations in
Theorem~\ref{thm:automorphic-galois}, compatibility away
from $\ell$ was established under successively more general
hypotheses by Taylor and Yoshida~\cite{taylor-yoshida2007}
and Caraiani~\cite{caraiani2012}.
At places above $\ell$, Barnet-Lamb, Gee, Geraghty, and
Taylor~\cite{barnet-lamb-gee-geraghty-taylor2014local}
proved compatibility up to semisimplification, and up to
Frobenius semisimplification for the weights covered by
Shin's construction. Caraiani~\cite[Theorem~1.1]{caraiani2014}
identified the monodromy in the remaining cases.

At a place $w \nmid \ell$ where $\Pi_w$ is unramified,
the content of Equation~\ref{eq:galois-local} is especially
concrete.
If $\alpha_{w, 1}, \ldots, \alpha_{w, n}$ are the
Satake parameters of $\Pi_w$ and $q_w$ is the cardinality
of the residue field, then
\[
	\det\paren{X -
	\iota r_{\ell, \iota}(\Pi)(\Frob_w)}
	= \prod_{j = 1}^n
	\paren{X - q_w^{(n - 1)/2}\alpha_{w, j}}.
\]
The same normalization explains how \cite{alpoge} chooses
the twists of the cuspidal constituents.
Let $\Pi_0$ be one of the conjugate self-dual cuspidal
constituents above, now on $\GL_n(\A_E)$.
Suppose the parameters $z$ of its infinitesimal character
are distinct at every complex embedding.
Choose a real number $a_0$ for which every
$a_0 - z$ is an integer. Applying
Theorem~\ref{thm:automorphic-galois} to
$\Pi_0 \otimes |\det|^{(n - 1)/2 - a_0}$ gives Hodge--Tate
weights $a_0 - z$ and unramified Frobenius eigenvalues
$q_w^{a_0}\alpha_{w, j}$.
The parameter $a_0$ fixes these integral Hodge--Tate weights
and the powers of $q_w$ in the Frobenius eigenvalues.
The resulting twists are used when \cite{alpoge} assembles
the Galois representations attached to the different
cuspidal constituents.

Beyond the unramified characteristic polynomials,
\cite{alpoge} uses the following consequences of
Theorem~\ref{thm:automorphic-galois}
for its chosen local representations.
At the ramified places selected in \cite{alpoge}, the
local Langlands parameters have zero monodromy and
controlled tame inertia;
Equation~\ref{eq:galois-local} also identifies the
characteristic polynomials of inertia elements.
At places above $\ell$ where the automorphic representation
is unramified, crystallinity and the specified Hodge--Tate
weights allow \cite{alpoge} to compare Galois-stable
lattices in these representations. When the automorphic
representation at a place above $\ell$ is ramified but
has zero monodromy, the comparison of lattices uses
potential crystallinity.
The distinctions are necessary: knowing the Frobenius
eigenvalues at almost all places would not supply the
local conditions on extension classes used in
Section~\ref{sec:cohomology}.

Recognizing the cuspidal constituents from their local
parameters also uses older results.
Jacquet and Shalika~\cite{jacquet-shalika1981a,
jacquet-shalika1981b} proved the required uniqueness
from almost all local components, as well as the bounds
$q_w^{-1/2} < |\alpha| < q_w^{1/2}$ for unramified
Satake parameters of unitary cuspidal representations.
When \cite{alpoge} compares the local components of a
cuspidal representation of $\GL_n(\A_E)$ at conjugate
finite places, admissibility from Bernstein and
Zelevinsky~\cite[Theorem~2.5]{bernstein-zelevinsky1977}
allows the use of Gelfand and
Kazhdan~\cite{gelfand-kazhdan1975}: the contragredient
is obtained by composing with inverse transpose.

Finally, relating congruences between Hecke eigenvalues to
Galois cohomology requires more than a semisimple
representation over $\ol\Q_\ell$.
After enlarging the coefficient field, \cite{alpoge}
chooses Galois-stable lattices and compares their reductions
modulo a coefficient prime.
The congruences between Hecke eigenvalues then constrain
how the residual constituents can be joined by extensions.
These extension classes are the objects used to bound
the denominators of the projections onto Hecke eigenspaces in
Section~\ref{sec:cohomology}. Notice that the construction
of $r_{\ell, \iota}(\Pi)$ starts with automorphic forms
and attaches Galois
representations to them; the automorphy lifting arguments
in that section start with Galois representations and go
in the opposite direction.

\subsection{Obtaining bounds for lattices of automorphic forms}
\label{subsec:geometry-lattices}

The maps $b_\alpha : N_\alpha \to C$ compare lattices,
so their norms and denominators are only part of the
comparison. To bound the mean slope of $C$, \cite{alpoge}
also needs bounds for the covolumes of the initial
lattices $M_\alpha$ as levels and highest weights vary.
For this purpose, \cite{alpoge} uses holomorphic
automorphic forms on auxiliary unitary groups and their
realization as sections of bundles on unitary moduli schemes.
The argument calls for integral sections with controlled
archimedean norms, and for sections that do not vanish at
specified points.
Figure~\ref{fig:geometry} records the results from algebraic
and arithmetic geometry used here.

\subsubsection*{Automorphic bundles on unitary moduli schemes}

Fix the dimension, the action of $\calo_E$, its signature,
and the level structure in one of the moduli problems used
in \cite{alpoge}, and write $\scm$ for the scheme
parametrizing principally polarized abelian varieties
with these data.
The signature determines the dimensions of the eigenspaces
for $\calo_E$ in the tangent space of each abelian variety.
Let $\pi : \sca \to \scm$ be the universal abelian scheme,
with zero section $e$. Its Hodge bundle
$\omega := e^*\Omega^1_{\sca/\scm}$ is the bundle of
invariant differentials on the fibres of $\pi$.
The $\calo_E$-action decomposes $\omega$ into
eigensubbundles after extending the field of definition
so that the embeddings of $E$ split.
For general highest weights, \cite{alpoge} also uses flag
varieties of the Hodge eigensubbundles and their duals.
A point of such a flag variety specifies a filtration
with one-dimensional successive quotients.

To apply intersection theory to these bundles,
\cite{alpoge} works on compactifications of $\scm$ and
the associated flag varieties.
Ash, Mumford, Rapoport, and
Tai~\cite{ash-mumford-rapoport-tai1975} developed toroidal
compactifications of arithmetic quotients over $\C$.
To retain the integral lattices of holomorphic automorphic
forms, \cite{alpoge} also extends $\scm$ and its bundles
over rings of integers or their localizations, and then
compactifies the resulting integral models.
Integrality of a section is checked at all finite primes.
For the Siegel moduli schemes of principally polarized
abelian varieties with level structure, Faltings and
Chai~\cite[Chapters IV--V]{faltings-chai1990} constructed
arithmetic compactifications through degenerations to
semi-abelian varieties, which are extensions of abelian
varieties by algebraic tori.
In \cite{alpoge}, the boundary charts on compactifications
of $\scm$ allow cusp forms to be treated as sections
vanishing along the boundary.
On the associated flag varieties, the highest weights
specify tensor powers of the quotient lines and their duals.
The degrees of these line bundles enter the bounds for
covolumes of lattices of holomorphic automorphic forms.
The argument uses resolution and principalisation
in characteristic zero, going back to
Hironaka~\cite{hironaka1964}, to work on smooth models and
to make the base ideals of selected spaces of sections into
Cartier divisors on a common modification.
To compare the degrees of the determinant line bundles with
invariant volumes, \cite{alpoge} uses
Mumford's~\cite{mumford1977} study of metrics at the boundary.
The same degrees and volumes enter the formulas for dimensions
of spaces of automorphic forms in
Section~\ref{subsec:theta-cancellation}.

\begin{samepage}
	For sections of automorphic bundles on a compactification
	of $\scm$, there are two questions to answer.
	\begin{itemize}
		\item First, how large are the spaces of sections?
		\item Second, can a section be chosen nonzero
			at a given point?
	\end{itemize}
\end{samepage}
For the first question, \cite{alpoge} uses the theorems of
Kawamata~\cite{kawamata1982} and Viehweg~\cite{viehweg1982}
on vanishing of higher coherent cohomology, so that the
dimensions can be computed from Euler characteristics.
For the second, it uses multiplier ideals and vanishing
in the sense of Nadel~\cite{nadel1990}, together with
effective generation of sections of the kind proved by
Angehrn and Siu~\cite{angehrn-siu1995},
which bounds the positivity needed to obtain
a section that does not vanish at that point.
Together, these results are used in \cite{alpoge} to bound
the dimensions of spaces of sections, the orders of vanishing
of sections, and the covolumes of the integral lattices of
sections.

\subsubsection*{Small sections and arithmetic intersection numbers}

The integral sections of the automorphic bundles carry norms
at all archimedean places of their field of definition.
To compare the covolume of a lattice of sections with
degrees of line bundles on a compactification of $\scm$,
\cite{alpoge} uses arithmetic intersection numbers.
It is useful to state the relevant facts for a regular,
integral, projective scheme $X$ flat over $\calo_K$.
Write $d := \dim X$, so that $\dim X_K = d - 1$, and let
$\overline L$ be a line bundle with smooth Hermitian metrics
invariant under complex conjugation.
The number of integral sections of $L^{\otimes k}$ with
sup norm at most $1$ is measured by
\[
	\widehat h^0(k\overline L)
	:= \log\#\{s \in H^0(X, L^{\otimes k}) :
		\norm{s}_{\sup} \leq 1\},
\]
where the sup norm is taken over the complex fibres at all
archimedean places of $K$.
The leading growth of $\widehat h^0(k\overline L)$ is measured
by the arithmetic volume
\[
	\widehat{\vol}(\overline L)
	:= \limsup_{k \to \infty}
	\frac{d!}{k^d}\widehat h^0(k\overline L).
\]
Positive arithmetic volume means that $\overline L$ is
arithmetically big; in particular, some positive power
has a nonzero integral section with sup norm at most $1$.

The results used to produce small sections have different
positivity hypotheses. Nefness of $L$ on the geometric
fibres means that its degree on every curve in a geometric
fibre is nonnegative.
Semipositivity concerns the curvature of the Hermitian
metric at the archimedean places.
Arithmetic nefness requires, in addition, nonnegative
degrees on horizontal arithmetic curves, the closures in
$X$ of closed points of $X_K$.
Equivalently, the corresponding heights of algebraic points
of $X_K$ must be nonnegative.
For an algebraic point $P$ defined over a finite extension
$F/K$, properness extends $P$ over $\calo_F$, and its height is
\[
	h_{\overline L}(P)
	:= \frac{\widehat{\deg}(P^*\overline L)}{[F : \Q]}.
\]
The arithmetic degree of $P^*\overline L$ combines the
finite valuations of a nonzero rational section with the
logarithms of its archimedean norms.
This is the usual normalization of heights.

For positive Hermitian line bundles, Gillet and
Soul\'e~\cite{gillet-soule1988} related the asymptotic
covolumes of lattices of sections to arithmetic intersection
numbers, using the estimates for analytic torsion of Bismut
and Vasserot~\cite{bismut-vasserot1989}.
Abbes and Bouche~\cite{abbes-bouche1995} subsequently gave
another proof. Zhang~\cite[Theorem~1.4]{zhang1995positive}
extended this arithmetic Hilbert--Samuel formula to the
case where $L_K$ is ample, $L$ is nef on geometric fibres,
and its metric is smooth and semipositive.
To state the formula, write
$\chi_{\sup}(H^0(X, L^{\otimes k}))$ for the logarithm of
the volume of the unit ball for the sup norm divided
by the covolume of the lattice $H^0(X, L^{\otimes k})$.
Both volumes use the same Lebesgue measure on
$H^0(X, L^{\otimes k}) \otimes_\Z \R$.
With $\widehat c_1$ denoting the first arithmetic Chern
class and $\widehat{\deg}(\widehat c_1(\overline L)^d)$
its top arithmetic self-intersection, the formula is
\[
	\chi_{\sup}(H^0(X, L^{\otimes k}))
	= \frac{\widehat{\deg}
		(\widehat c_1(\overline L)^d)}{d!}k^d + o(k^d).
\]
Zhang~\cite[Corollary~1.9]{zhang1995positive} applied
Minkowski's theorem to deduce that positive arithmetic
self-intersection gives a nonzero strictly small integral
section of some positive tensor power, meaning that its
sup norm is less than $1$.

The argument in \cite{alpoge} also needs this conclusion
when $L_K$ is only nef. The further work of Yuan and
Moriwaki matters at precisely this point.
Yuan~\cite[Theorem~2.2]{yuan2008big} proved an arithmetic
analogue of the criterion for bigness of
Siu~\cite[\S1]{siu1993}. For arithmetically ample Hermitian
line bundles $\overline A$ and $\overline B$, the inequality
\[
	\widehat{\deg}\paren{\widehat c_1(\overline A)^d}
	> d\,\widehat{\deg}\paren{
		\widehat c_1(\overline A)^{d - 1}
		\widehat c_1(\overline B)}
\]
ensures that $\overline A \otimes \overline B^{-1}$ is
arithmetically big. The mixed intersection measures the
cost of subtracting $\overline B$ from $\overline A$.
Moriwaki~\cite{moriwaki2009} adapted Yuan's estimates for
changes in the number of small sections to prove continuity
of arithmetic volume. His results give
\[
	\widehat{\vol}(\overline L)
	\geq \widehat{\deg}
		\paren{\widehat c_1(\overline L)^d}
\]
when $L$ is nef on every geometric fibre and its metric is
smooth and semipositive. Under the stronger assumption that
$\overline L$ is arithmetically nef,
Moriwaki~\cite{moriwaki2009} proved the arithmetic
Hilbert--Samuel formula for the number of small sections:
\[
	\widehat h^0(k\overline L)
	= \frac{\widehat{\deg}
		(\widehat c_1(\overline L)^d)}{d!}k^d + o(k^d).
\]
The distinction between fibrewise nefness and arithmetic
nefness matters when a metric is rescaled: multiplying the
metric by a constant preserves its curvature, but can change
the signs of the heights on horizontal arithmetic curves.

\subsubsection*{From small sections to heights of points}

A small section allows \cite{alpoge} to compare heights of
points with the arithmetic self-intersection of the line bundle.
Suppose $L$ is nef on every geometric fibre, its metric is
smooth and semipositive, and
$\delta := \deg_{L_K}(X_K) > 0$.
Normalize the arithmetic self-intersection by putting
\[
	h_{\overline L}(X)
	:= \frac{\widehat{\deg}
		(\widehat c_1(\overline L)^d)}
		{d[K : \Q]\delta}.
\]
For a real number $c$, let $\overline L(-c)$ denote the
same line bundle with norms multiplied by $e^c$.
Arithmetic intersection theory gives
\begin{align*}
	h_{\overline L(-c)}(X)
		& = h_{\overline L}(X) - c, \\
	h_{\overline L(-c)}(P)
		& = h_{\overline L}(P) - c.
\end{align*}
If $c < h_{\overline L}(X)$, the rescaled bundle still has
positive arithmetic self-intersection. Moriwaki's theorem
therefore supplies a nonzero integral section $s$ of some
$L^{\otimes k}$ with
$\norm{s}_{\sup, \overline L} \leq e^{-kc}$.
For $P$ outside the zero divisor of $s$, the finite
valuations of $s(P)$ are nonnegative, while its archimedean
norms satisfy this bound. Consequently
$h_{\overline L}(P) \geq c$.

Zhang~\cite[proof of Theorem~5.2, p.~210]
{zhang1995positive} used this rescaling and evaluation of
small sections in his inequalities for successive minima.
The version in \cite{alpoge} uses Moriwaki's result to
obtain the section under the stated nefness hypotheses.
\begin{samepage}
	The two comparisons needed here are particularly simple.
	\begin{itemize}
		\item If $h_{\overline L}(P) \geq a$ for every
			algebraic point $P$, then
			$h_{\overline L}(X) \geq a$.
		\item If a Zariski dense set of algebraic points satisfies
			$h_{\overline L}(P) \leq b$, then
			$h_{\overline L}(X) \leq b$.
	\end{itemize}
\end{samepage}
For the lower bound $h_{\overline L}(X) \geq a$,
$\overline L(-a)$ is arithmetically nef. Applying Moriwaki's~\cite{moriwaki2009}
arithmetic Hilbert--Samuel formula to this bundle shows
that its top arithmetic self-intersection is nonnegative:
the quantities $\widehat h^0(k\overline L(-a))$ are
nonnegative because the zero section is included in the
count. Since $h_{\overline L(-a)}(X)
= h_{\overline L}(X) - a$, the desired bound follows.
For the upper bound $h_{\overline L}(X) \leq b$, suppose
instead that $h_{\overline L}(X) > b$, and choose $c$
strictly between $b$ and $h_{\overline L}(X)$. The section just
constructed forces every point of height at most $b$ into
its zero divisor, contradicting Zariski density.
Thus a lower bound for heights valid at every algebraic point
and an upper bound for heights on a Zariski dense set give
the same bounds for the normalized arithmetic self-intersection.

For the application to Hodge bundles, there is a difficulty
at the boundary: the natural metrics need not extend
smoothly to the compactification.
Let $X$ now be one of the projective arithmetic models over
a compactification of $\scm$ used in \cite{alpoge},
including the auxiliary models carrying flags of the Hodge
bundles. Again write $d := \dim X$, and let $\calL$ be the
extended line bundle formed from the chosen Hodge
quotients and their duals.
For a local nonvanishing section $e$ of $\calL$, write
$\phi := -\log\norm{e}$ for the metric potential.
The modification in \cite{alpoge} replaces $\phi$ by
$\phi + U/2$.
For a point $z$ in the interior of a complex fibre, let
$A_z$ be the principally polarized abelian variety with
$\calo_E$-action represented by $z$.
Write $\Lambda_z := H_1(A_z, \Z)$ for its first integral
homology group, viewed inside $\lie(A_z)$ by integration
of invariant differentials. Thus $\Lambda_z$ is the
period lattice of the complex abelian variety $A_z$.
The function $U$ is defined by
\[
	U(z) := \max\set{0, \sup_I(-\log N_z(I))},
\]
where $I$ runs over the nonzero saturated
$\calo_E$-sublattices of $\Lambda_z$ isotropic for the
alternating form supplied by the polarization.
To define $N_z(I)$, choose an $\calo_E$-linearly independent
family in $I$ whose span has finite index.
Project these vectors in $\lie(A_z)$ to its
$\calo_E$-eigenspaces corresponding to the chosen CM type
of $E$, with the Hermitian metrics given by the principal
polarization. Then $N_z(I)$ is the product of the resulting
Gram determinants divided by the index of the span in $I$.
Replacing $\phi$ by $\phi + U/2$ therefore multiplies the
norm of the local frame $e$ by $e^{-U/2}$.

The corrected potential is locally bounded near the
boundary. To smooth it, \cite{alpoge} convolves the local
potentials with mollifiers and glues the results using a
regularized maximum. The original Hodge potential is
regularized separately: the local potentials are truncated
from below before convolution, with the truncation level
tending to $-\infty$ as the smoothing parameter tends to $0$.
Fix a sufficiently large cutoff $B$ for rational primes.
Write $\calL_B$ for $\calL$ tensored with the line bundles
of the chosen vertical divisors above primes at most
$B$; these divisors are supported in the finite fibres.
Denote the two resulting smooth metrized line bundles by
$\overline{\calL}_{B, t'}^+$ and
$\overline{\calL}_{B, t}$, respectively, where $t', t > 0$
are the smoothing parameters.
To apply the arithmetic Hilbert--Samuel formula,
\cite{alpoge} also uses an auxiliary line bundle $\cala$
on $X$, with
a smooth metric of positive curvature, and, for integers
$1 \leq p \leq q$,
considers
\[
	\overline{\calm}_{p, q, t'}
	= (\overline{\calL}_{B, t'}^+)^{\otimes q}
	\otimes \overline{\cala}^{\otimes p}.
\]
For fixed $p$ and $q$ and sufficiently small $t'$, these
bundles are nef on the geometric fibres, ample on the
generic fibre, and have semipositive curvature and metrics
invariant under complex conjugation.

For a fixed cutoff $B$, \cite{alpoge} obtains a constant
$a$ independent of $p$, $q$, $t$, and $t'$ such that
$h_{\overline{\calm}_{p, q, t'}}(P)/q
\geq a - (p/q)K_{\cala}$ for every algebraic point $P$,
using a constant $K_{\cala}$ satisfying
$h_{\overline{\cala}}(P) \geq -K_{\cala}$.
The estimate includes boundary and interior points, so
the comparison between heights of points and arithmetic
self-intersection applies to all of $X$ and gives the same
lower bound for
$h_{\overline{\calm}_{p, q, t'}}(X)/q$.

It remains to remove the correction $U/2$ to the Hodge
metric potential. A Stokes formula compares the arithmetic
self-intersections for the potentials $\phi + U/2$ and $\phi$.
In \cite{alpoge}, the limits are taken first as
$t' \to 0$, then as $t \to 0$, and finally with $p = 1$
and $q \to \infty$ to remove the auxiliary bundle.
Write $\abrac{U}$ for the average of $U$ with respect to
the $(d - 1)$st power of the curvature form of the original
Hodge metric on $\calL$. More precisely, sum the integrals
over the interiors of the complex fibres and divide by
the same sum with $U$ replaced by $1$.
The resulting inequality for the normalized height of $X$ is
\[
	\lim_{t \to 0} h_{\overline{\calL}_{B, t}}(X)
	\geq a - \frac{1}{2}\abrac{U}.
\]
The bounds for the Hodge metrics near the boundary in
\cite{alpoge} justify these limits and the integration of $U$.
An upper bound for $\abrac{U}$ then turns the lower bounds
for heights of points into a lower bound for the arithmetic
self-intersection of the Hodge bundle. This is the bound
used to estimate covolumes of lattices of automorphic forms.

\subsubsection*{From heights to lines in Hermitian lattices}

A Zariski dense set of points of bounded height gives an
upper bound for normalized arithmetic self-intersection.
For a Grassmannian with its Pl\"ucker line bundle, the points
needed for this comparison are quite explicit.
For $0 < j < r$, let $\Gr(j, r)$ parametrize the
$j$-dimensional subspaces of $K^r$, equipped with its
standard Hermitian metrics. On the standard affine chart,
represent a subspace by the rows
of $[I_j\ Z]$, where $Z$ is a $j \times (r - j)$ matrix.
For the Pl\"ucker line bundle with its Fubini--Study metric,
the squared norm of the resulting Pl\"ucker vector is
$\det(I_j + ZZ^*)$, where $Z^*$ is the conjugate transpose.
Choose the entries of $Z$ to be roots of unity.
The Pl\"ucker coordinates are integral and include a
coordinate equal to $1$, so the finite places contribute
nothing to their height. At every complex embedding of the
field of definition of the point, Hadamard's inequality gives
\[
	\frac{1}{2}\log\det(I_j + ZZ^*)
	\leq \frac{j}{2}\log(r - j + 1).
\]
These points are Zariski dense in the Grassmannian.
The normalized arithmetic self-intersection of the
Pl\"ucker line bundle is therefore at most
$\frac{j}{2}\log(r - j + 1)$.
For the bounds on lattices of automorphic forms,
\cite{alpoge} also uses products of Grassmannians; the heights add for the product Pl\"ucker
line bundle.

The comparison between heights of points and arithmetic
self-intersection also produces lines of large degree in
Hermitian lattices. To see this, let $M$ be a Hermitian
$\calo_K$-lattice of positive rank $r$, with $K$ totally
imaginary.
Writing $\Delta_K$ for the discriminant of $K$, the
normalization used in this report is twice the usual
Arakelov slope:
\[
	\mu(M) := -\frac{2}{[K : \Q]r}
	\log\covol(M)
	- \log 2 + \frac{\log\verts{\Delta_K}}{[K : \Q]}.
\]
The discriminant term and $-\log 2$ make
$\mu(\calo_K^r) = 0$ for the standard metrics.
Thus a lower bound for $\mu(M)$ gives an upper bound for
the covolume, with the rank and the field fixed.
The maximum slope $\mu_{\max}(M)$ is the largest mean
slope of a nonzero saturated sublattice of $M$; the minimum
slope $\mu_{\min}(M)$ is the smallest mean slope of a
nonzero torsion-free quotient of $M$ with its quotient metrics.

The projective bundle $\P(M)$ has generic fibre
$\P(M \otimes_{\calo_K} K)$, parametrizing lines in
$M \otimes_{\calo_K} K$.
With $\calo(1)$ the dual of the tautological line and the
induced Fubini--Study metric, the calculation in
\cite{alpoge} gives
\[
	h_{\overline{\calo}(1)}\paren{\P(M)}
	\leq -\frac{1}{2}\mu(M) + \frac{1}{2}\log r.
\]
The comparison between heights of points and normalized
arithmetic self-intersection then supplies an algebraic
point of $\P(M)$ whose height is at most
$-\mu(M)/2 + (\log r)/2$ plus any given positive error.
If the point is defined over $K'/K$ and corresponds
to the saturated line
$L \subseteq M \otimes_{\calo_K} \calo_{K'}$, then
$h_{\overline{\calo}(1)}([L]) = -\mu(L)/2$.
A point of small height therefore gives a line of large
degree. Applying this construction of a line to a sublattice
attaining $\mu_{\max}(M)$ shows that, for every $\epsilon > 0$,
some finite extension $K'/K$ contains such a line with
\[
	\mu(L) \geq \mu_{\max}(M) - \log r - \epsilon.
\]
This is the absolute Siegel lemma used in the argument.
Gaudron and R\'emond~\cite[Theorem~1.1 and Lemma~3.2]
{gaudron-remond2013} deduced it, with a sharper constant,
from Zhang's inequalities~\cite{zhang1995positive}.
The finite extension is natural here: the point supplied
by the height comparison need not be $K$-rational.

For the maps $b_\alpha$ defined by the normalized
automorphic pairings $P_\alpha$,
\cite{alpoge} also needs to compare the slopes of a lattice
and its image under an integral map.
Bost's~\cite[\S4.1.4]{bost} method of slopes gives
the relevant inequality.
For a nonzero integral map $b : M \to N$ of Hermitian
$\calo_K$-lattices, let $b_v$ be its realization at a
complex place $v$, with the induced operator norm.
Normalize the height of $b$ with the same factor of two
used in the definition of $\mu(M)$:
\[
	h(b) := \frac{2}{[K : \Q]}\sum_{v \mid \infty}
	\log\norm{b_v}_{\op}^2.
\]
Each complex place occurs once.
With the induced metrics on the image, the inequality is
\[
	\mu_{\min}(b(M)) \geq \mu_{\min}(M) - h(b).
\]
In particular, bounding the operator norms limits how far
the minimum slope can fall under the map.
In Section~\ref{subsec:theta-slopes}, \cite{alpoge} uses
this inequality after selecting sublattices of the domains
$N_\alpha$ of $b_\alpha$ with the Harder--Narasimhan
filtration.

\subsubsection*{Integral structures and covolumes}

To apply the height comparisons to the automorphic
bundles on $\scm$, \cite{alpoge} also controls their
integral structures as the highest weights change.
These structures determine the contributions of finite
primes to the heights.
For the principally polarized abelian schemes $A$
parametrized by the integral models of $\scm$,
\cite{alpoge} studies these integral structures through
the $p$-divisible groups formed by their $p$-power torsion
$A[p^n]$.
Grothendieck--Messing theory, developed in
Messing's~\cite{messing1972} study of crystals associated
with $p$-divisible groups, describes deformations through
lifts of the Hodge filtration over nilpotent divided-power
thickenings. In \cite{alpoge}, this deformation theory enters
the construction of integral points of $\scm$ at good
primes and the comparison of contributions of finite
primes to heights as the highest weights change.
For an abelian scheme $A/\calo_F$ over the ring of
integers of a $p$-adic field $F$, write
$T_p(A) := \varprojlim_n A[p^n](\overline F)$
for its integral Tate module.
For these abelian schemes and their duals, \cite{alpoge}
also uses the estimates for Hodge--Tate maps in
Fargues~\cite[\S5.3.2]{fargues2011}.
After tensoring with the ring of integers in a completed
algebraic closure of the local field, this map sends
$T_p(A)$ to invariant differentials of $A^\vee$.
Fargues's estimates control the failure of its image to
fill the differential lattice and are compatible with
the corresponding map for $A^\vee$.
The later theory of Bhatt, Morrow, and
Scholze~\cite{bhatt-morrow-scholze2018} compared integral
$p$-adic cohomology theories through modules with Frobenius.
Bhatt and Scholze~\cite{bhatt-scholze2022} developed prismatic
cohomology, and Ansch\"utz and Le
Bras~\cite{anschutz-lebras2023} used it to classify
$p$-divisible groups over quasisyntomic rings by prismatic
Dieudonn\'e crystals.
For these $p$-divisible groups, \cite{alpoge} uses prismatic
Dieudonn\'e theory to identify the kernel of the Hodge--Tate
map with the annihilator of the kernel of the logarithmic
differential under the Tate pairing. The torsion terms in
these comparisons affect the finite valuations in heights
of points with respect to Hodge bundles, and hence the bounds
for covolumes of lattices of automorphic forms.

For each choice of level and highest weight,
\cite{alpoge} first bounds the heights of the compactified
components of $\scm$ and compares their algebraic degrees
with the dimensions of spaces of sections of the automorphic
bundles. It then uses the arithmetic Hilbert--Samuel formula
to bound the arithmetic degrees of the integral lattices
of sections. Adding these degrees over the components and
dividing by the total rank gives a lower bound for the mean
slope of the resulting lattice of holomorphic automorphic
forms, hence an upper bound for its logarithmic covolume.
The estimates retain the losses from changing highest
weights, passing between levels of $\scm$, and treating
its boundary in the compactification.
These lower bounds for mean slopes of lattices of automorphic
forms enter Proposition~\ref{prop:slope}. To transfer the
bounds through the maps $b_\alpha$ to a bound for $\mu(C)$,
\cite{alpoge} also uses information about the subspace of
$C \otimes_{\calo_K} K$ spanned by their images.

\subsection{How the maps defined by periods control the mean slope}
\label{subsec:theta-slopes}

Recall that $b_\alpha(f)$ is the functional
$g \mapsto P_\alpha(f, g)$ on the space $W$ of test
automorphic forms, with
$C \otimes_{\calo_K} K = W^\vee$.
There are many such maps $b_\alpha$, but their number
alone does not show that their images span nearly all
of $W^\vee$: the images could all lie in the same
small subspace.
Moreover, \cite{alpoge} restricts the maps to sublattices
of their domains chosen according to slope. An estimate
for the span of the original images would not suffice.
The linear algebra below bounds how much of the target
can be missed after those restrictions, in terms of the
dimensions removed from the domains. The hypotheses
measure how nearly the maps preserve lengths and how
widely their images span the target.

Let $\calh$ be a finite-dimensional complex Hilbert space,
and let $B_i : \C^{r_i} \to \calh$ be finitely many linear maps.
Put $D := \dim_\C \calh > 0$ and $R := \sum_i r_i > 0$.
Write $B_i^*$ for the adjoint and
$\norm{B_i}_{\HS}^2 := \Tr(B_i^* B_i)$ for the squared
Hilbert--Schmidt norm.
Choose positive real coefficients $\gamma_i$ and set
$K_i := \gamma_i B_i^* B_i$ and
$Q := \sum_i \gamma_i B_i B_i^*$.
Assume that $0 \leq e \leq 1/4$ and $\eta \geq 0$ satisfy
both of the following bounds:
\begin{align}
	\sum_i \norm{K_i - I}_{\HS}^2
		& \leq eR,
	\label{eq:frame-individual} \\
	\Tr(Q^2)
		& \leq (1 + \eta)\frac{\Tr(Q)^2}{D}.
	\label{eq:frame-total}
\end{align}
Equation~\ref{eq:frame-individual} says that the weighted
maps nearly preserve lengths, on average over the maps $B_i$.
To interpret Equation~\ref{eq:frame-total}, observe that
Cauchy--Schwarz always gives
$\Tr(Q^2) \geq \Tr(Q)^2/D$, with equality precisely when
$Q$ is scalar. Equation~\ref{eq:frame-total} therefore
requires $Q$ to be nearly scalar. In particular, the images
of the maps $B_i$ cannot all be concentrated in a small part
of $\calh$.

The equality case suggests a useful analogy with finite
tight frames: collections of vectors for which the sum
of the associated rank-one operators is a positive scalar
multiple of the identity.
In their study of such frames, Benedetto and
Fickus~\cite{benedetto-fickus2003} characterized finite
normalized tight frames by minimizing the sum of squared inner
products of their vectors. The maps $B_i$ have domains
of varying dimensions,
and Equations~\ref{eq:frame-individual} and~\ref{eq:frame-total}
allow small errors.
Nevertheless, the comparison with a scalar operator serves
the same purpose: it measures how evenly the images of the
maps $B_i$ occupy $\calh$.

Under these hypotheses, restricting the domains of the
$B_i$ loses only the following proportion of $\calh$.

\begin{lemma}
\label{lem:frame}
	Let $E_i \subseteq \C^{r_i}$ be subspaces such that
	$\sum_i \codim E_i \leq \epsilon R$,
	where $\epsilon \geq 0$.
	Then
	\[
		\codim_{\calh} \sum_i B_i E_i
		\leq (\eta + 4\epsilon + 4\sqrt{e})D.
	\]
\end{lemma}

\begin{proof}
	The point is to estimate the trace of $Q$ on the part of
	the target missed by the restricted maps.
	Write $P_U$ for orthogonal projection onto a subspace $U$,
	and put $T := (\sum_i B_i E_i)^\perp$,
	$w := \dim T$, and $t := \Tr Q$.
	By Cauchy--Schwarz and
	Equation~\ref{eq:frame-individual},
	$\verts{t - R} \leq R\sqrt{e}$, so $t \geq R/2$.
	Since $B_i^* T \subseteq E_i^\perp$,
	\begin{align*}
		\Tr(P_T Q)
		& \leq \sum_i \Tr(P_{E_i^\perp}K_i) \\
		& \leq \sum_i \codim E_i
			+ \paren{\sum_i \codim E_i}^{1/2}
			\paren{\sum_i \norm{K_i - I}_{\HS}^2}^{1/2}.
	\end{align*}
	Since $\sum_i \codim E_i \leq \epsilon R$,
	Equation~\ref{eq:frame-individual} now gives
	$\Tr(P_T Q) \leq R(\epsilon + \sqrt{\epsilon e})$.
	On the other hand, by Equation~\ref{eq:frame-total},
	\[
		\norm{Q - \frac{t}{D} I}_{\HS}^2
		\leq \eta\frac{t^2}{D}.
	\]
	Since $P_T$ has Hilbert--Schmidt norm $\sqrt{w}$,
	the trace on $T$ consequently satisfies
	\[
		\Tr(P_T Q)
		\geq \frac{tw}{D} - t\sqrt{\frac{\eta w}{D}}.
	\]
	Since $t \geq R/2$, the two bounds imply
	\[
		w - \sqrt{\eta Dw}
		\leq 2D(\epsilon + \sqrt{\epsilon e}).
	\]
	The inequality $\sqrt{\eta Dw} \leq (w + \eta D)/2$ implies
	$w \leq D(\eta + 4\epsilon + 4\sqrt{\epsilon e})$.
	For $\epsilon \leq 1$, this is the desired estimate;
	for $\epsilon \geq 1$, the bound $w \leq D$ suffices.
\end{proof}

To use Lemma~\ref{lem:frame} for the period maps,
\cite{alpoge} chooses the subspaces according to the slopes
of the lattices $N_\alpha$, using a filtration whose
construction came from vector bundles on curves.
Harder and Narasimhan~\cite{harder-narasimhan1975} introduced
a filtration of a vector bundle whose successive quotients
were semistable and had decreasing slopes.
For lattices, Arakelov degree plays the role of the degree
of a vector bundle. Stuhler~\cite{stuhler1976} carried
the construction over to Euclidean lattices, and
Grayson~\cite{grayson1984} developed the corresponding
reduction theory over rings of integers of number fields.
The successive quotients of the resulting filtration have
decreasing mean slopes and are semistable: no saturated
sublattice has larger mean slope than the quotient itself.

For a given slope threshold, \cite{alpoge} retains the
Harder--Narasimhan sublattice of each $N_\alpha$ with slopes
above that threshold, adjusted by the bound for the height
of $b_\alpha$. Bost's inequality from
Section~\ref{subsec:geometry-lattices} places the image of
this retained sublattice in the Harder--Narasimhan
sublattice of $C$ above the unadjusted threshold.
Lemma~\ref{lem:frame} bounds the codimension of the span
of these images in $C \otimes_{\calo_K} K$.
Only the resulting proportion of slopes of $C$ can lie
below the threshold. Varying the threshold and integrating
then gives a lower bound for the mean slope of $C$.

For Hermitian lattices over a totally imaginary field $K$,
use the normalization of slopes and heights in
Section~\ref{subsec:geometry-lattices}. The same factor of
two applies to all the Harder--Narasimhan slopes.

Consider full Hermitian $\calo_K$-lattices $C$ and $N_i$
of ranks $d > 0$ and $r_i > 0$, together with integral maps
$b_i : N_i \to C$.
Assume that $h(b_i) \leq h_i$ whenever $b_i \ne 0$,
and put $R := \sum_i r_i > 0$.
Choose $s \in \R$, $u \geq 0$, and $H \geq 0$ such that
\begin{align*}
	Rs & \leq \sum_i r_i\paren{\mu(N_i) - h_i}, \\
	\mu_{\max}(N_i) - h_i & \leq s + u, \\
	s - \mu_{\min}(C) & \leq H.
\end{align*}
The first inequality bounds the mean slope of the domain
lattices from below by $s$, after subtracting the bounds
$h_i$ for the heights of the maps.
The bound $s + u$ limits how far the largest adjusted slope
can lie above $s$; together, these two bounds limit
the proportion of adjusted slopes below a given threshold.
The number $H$ bounds how far a slope of $C$ can lie
below $s$.

At one archimedean place of $K$, assume also that, after
choosing invertible coordinates, the maps $b_i$ are projections
to $\C^d$ of maps
$B_i : \C^{r_i} \to \C^d \oplus \C^{d_1}$
satisfying the hypotheses of Lemma~\ref{lem:frame},
with positive coefficients $\gamma_i$,
$0 \leq e \leq 1/4$, and $\eta \geq 0$.
Put $D := d + d_1$ and assume that
$(1 - \delta)D \leq d$ for some $0 \leq \delta < 1$.
Thus Lemma~\ref{lem:frame} applies in a slightly larger
space before projection to the complex realization $\C^d$
of $C$. Proposition~\ref{prop:slope} bounds the mean slope
of $C$ in terms of the slopes of the domain lattices.

\begin{proposition}
\label{prop:slope}
	With the lattices, maps, and bounds just described,
	\begin{equation}
	\label{eq:refined-slope}
		\mu(C) \geq s -
		\frac{4u\log(1 + H/u) + (\eta + 4\sqrt{e})H}
			{1 - \delta}.
	\end{equation}
	When $u = 0$, interpret $u\log(1 + H/u)$ as zero.
\end{proposition}

\begin{proof}
	List the slopes of all $N_i$, with rank multiplicities,
	after subtracting $h_i$ in the $i$th summand.
	Their average is at least $s$, and each is at most $s + u$.
	For $\tau > 0$, let $k(\tau)$ count the adjusted slopes
	below $s - \tau$.
	Since
	\[
		Rs \leq k(\tau)(s - \tau)
		+ (R - k(\tau))(s + u),
	\]
	it follows that $k(\tau) \leq Ru/(u + \tau)$.
	If $u = 0$, every adjusted slope equals $s$,
	so the same conclusion holds.

	Let $N_i(\tau)$ be the Harder--Narasimhan sublattice
	with slopes at least $s - \tau + h_i$.
	Since $b_i$ is integral and has height at most $h_i$,
	the slope inequality of Bost~\cite[\S4.1.4]{bost},
	applied after quotienting by its kernel,
	shows that each nonzero image $b_i N_i(\tau)$ has
	minimum slope at least $s - \tau$.
	Thus the images $b_i N_i(\tau)$ lie in the
	Harder--Narasimhan part $C_{\geq s - \tau}$.

	By Lemma~\ref{lem:frame}, the images of the complex spans
	of the $N_i(\tau)$ have corank at most
	\[
		\paren{\eta + 4\frac{u}{u + \tau} + 4\sqrt{e}}D
	\]
	in $\C^d \oplus \C^{d_1}$.
	Projection to $\C^d$ cannot increase corank.
	Since $d \geq (1 - \delta)D$, the proportion of slopes
	of $C$ below $s - \tau$ is therefore at most
	\[
		\frac{1}{1 - \delta}
		\paren{\eta + 4\frac{u}{u + \tau} + 4\sqrt{e}}.
	\]
	Write $\lambda_1, \ldots, \lambda_d$ for the slopes of $C$.
	Each is at least $s - H$, so integration recovers the total
	deficit below $s$:
	\[
		s - \mu(C)
		\leq \frac{1}{d}\sum_{j = 1}^d(s - \lambda_j)_+
		= \int_0^H
		\frac{\#\{j : \lambda_j < s - \tau\}}{d}\,d\tau.
	\]
	Since $\int_0^H u/(u + \tau)\,d\tau = u\log(1 + H/u)$,
	the bound for the proportion of slopes of $C$ below
	$s - \tau$ proves Equation~\ref{eq:refined-slope}.
\end{proof}

Proposition~\ref{prop:slope} bounds the mean slope of $C$
from below, and hence its covolume from above, in terms of
the slopes of $N_i$ and the heights of the maps $b_i$.

\begin{remark}
\label{rem:slope-distribution}
	The logarithm in Equation~\ref{eq:refined-slope} comes
	from integrating the proportion of slopes that were
	discarded from the domains. In particular, the estimate
	uses the distribution of the images of all the maps,
	beyond what an estimate for any one map could provide.
\end{remark}

\subsubsection*{Applying the inequality to the period maps}

For each $\alpha$, let $h_\alpha$ bound the height of
$b_\alpha$, and let $s$ be the mean of
$\mu(N_\alpha) - h_\alpha$, weighted by the ranks of
$N_\alpha$. These are the quantities used for $h_i$ and
$s$ in Proposition~\ref{prop:slope}.
Recall from Section~\ref{sec:fourier} that $x$ is the
argument at which $\calg_\psi$ is to be bounded,
$\varepsilon > 0$ is a small parameter, and
$b = \exp(x^\varepsilon)$.

For the period maps, \cite{alpoge} proves the bounds in
Equations~\ref{eq:frame-individual} and~\ref{eq:frame-total}
before restricting the source spaces to
$\calu_\alpha^\circ$ and the test space to $W$.
Fix the complex embedding of $K$ used to realize the
periods. In the following comparison of matrices,
$\calu_\alpha$ denotes its complexification, with the
Petersson inner product.
Recall from Section~\ref{subsec:theta-lifts} that
$\wt W$ is the space of test automorphic functions
with the chosen vectors at the real places,
before applying the projector $e_f^0$.
Let $\calh$ be the conjugate Hilbert space of
$\wt W$.
The Petersson pairing identifies $\calh$ linearly with
$\wt W^\vee$; projecting to the part retained by
$e_f^0$ therefore gives $W^\vee\otimes_K\C$.

For each $\alpha$, the integrations in the Bessel pairing
$\calb_\nu$ of Section~\ref{subsec:theta-lifts},
with the chosen translates and conjugation convention,
define an operator
$\calp_\alpha : \calu_\alpha \to \calh$
through the Petersson pairing.
In orthonormal bases $(e_{\alpha, j})$ and $(f_a)$, its
matrix has entries
$\langle f_a, \calp_\alpha e_{\alpha, j}\rangle$.
Call this matrix $B_\alpha^{\full}$.
The positive coefficients $\gamma_\alpha$ in
Lemma~\ref{lem:frame} are fixed by Schur orthogonality
for these operators.
More precisely, recall from
Section~\ref{subsec:theta-lifts} that averaging over
$\calk_f \subset U(Y_0)(\A_{E^+, f})$ against the character
$\ol{\xi_f}$ defines the projector $R_f$.
Let $N$ be the unipotent subgroup occurring in the
Bessel pairing of Section~\ref{subsec:theta-lifts},
and put
$N_\infty := N(E^+ \otimes_\Q \R)$ and
$U_\infty = U(X_0)(E^+ \otimes_\Q \R)$.
The finite adelic translate $x_\alpha$ used in the period
specifies, with $n_f$ denoting the finite adelic component,
\[
	\Gamma_\alpha := \{n \in N(E^+) :
		n_f \in x_\alpha \calk_f x_\alpha^{-1}\}.
\]
If $\pi_\alpha$ is the representation of the compact group
$U_\infty$ determined by the weights, the normalizing
constant is
\[
	c_\alpha =
	\frac{\vol(\calk_f)
		\vol(\Gamma_\alpha \backslash N_\infty)
		\vol(U_\infty)}{\dim \pi_\alpha},
\]
and $\gamma_\alpha = c_\alpha^{-1}$.
The scalar in the normalization of the bilinear pairing
$\ol{\calb_\nu(f, \ol g)}$ is included in the change
of coordinates allowed in Proposition~\ref{prop:slope}.

Since the auxiliary prime $T_\alpha$ splits completely
in $E^+$, there are $f = [E^+ : \Q]$ places $v$ above
$T_\alpha$.
At each such place, let $\rho_{\alpha, v}$ denote the
action on
$\calu_\alpha$ of the multiplicative group of the
residue field $\F_{T_\alpha}$.
The subspace is
\[
	\calu_\alpha^\circ =
	\bigcap_{v \mid T_\alpha}
	\ker\paren{\sum_{c \in \F_{T_\alpha}^{\times}}
		\rho_{\alpha, v}(c)}.
\]

In other words, the component invariant under any of these
multiplicative groups is removed.
If $r_\alpha^{\full} := \dim\calu_\alpha$
and $r_\alpha$ is the retained dimension, the calculation
in \cite{alpoge} gives
\[
	r_\alpha = r_\alpha^{\full}
	\paren{1 - \frac{1}{T_\alpha - 1}}^f.
\]
For $T_\alpha \geq b \geq 3$, the proportion removed is
at most $2f/b$.
Choose an isometric inclusion $V_\alpha$ of
$\calu_\alpha^\circ$ in $\calu_\alpha$ and set
$B_\alpha := B_\alpha^{\full}V_\alpha$.
After the changes of coordinates just described, projecting
$B_\alpha$ to $W^\vee\otimes_K\C$ gives the complex
realization of $b_\alpha$.

The estimates compare the maps $B_\alpha^{\full}$ for
distinct $\alpha$ and measure how far each normalized map
is from an isometry.
Write $D_*$ for the main term in the dimension of the full
space of test automorphic forms. Its factors are an invariant
volume, indices of level subgroups, and formal degrees of
the representations at infinity. Put $D := \dim\calh$.
With nonnegative error bounds $\eta_0$, $\eta_1$, and $e_0$,
\cite{alpoge} proves, for distinct $\alpha$ and $\beta$,
\[
	\gamma_\alpha\gamma_\beta
	\norm{(B_\alpha^{\full})^*
		B_\beta^{\full}}_{\HS}^2
	\leq (1 + \eta_0)
	\frac{r_\alpha^{\full}
		r_\beta^{\full}}{D_*}.
\]
For each map $B_\alpha^{\full}$ and for the dimension
$D = \dim\calh$ of the space of test automorphic forms,
\cite{alpoge} proves
\begin{align*}
	\norm{\gamma_\alpha
		(B_\alpha^{\full})^*
		B_\alpha^{\full} - I}_{\HS}^2
		& \leq e_0 r_\alpha^{\full}, \\
	D & \leq (1 + \eta_1)D_*.
\end{align*}
The first of these two bounds says that each normalized
operator nearly preserves lengths. The second compares $\dim\calh$ with the main term $D_*$
used in the bound for
$\norm{(B_\alpha^{\full})^*B_\beta^{\full}}_{\HS}^2$
when $\alpha \neq \beta$.
The errors $\eta_0$, $\eta_1$, and $\sqrt{e_0}$ can be
bounded by $\exp(-x^{\varepsilon/8})$.

There are enough choices of $\alpha$ to make
$\sum_\alpha r_\alpha^{\full} \geq D_*/\sigma$
for a chosen $0 < \sigma \leq 1/20$.
Once $\eta_0$, $\eta_1$, and $\sqrt{e_0}$ are at most
$\sigma/2$, replacing the spaces $\calu_\alpha$ by the
retained domains of $B_\alpha$ and removing at most a
proportion $\delta_0 \leq 1/4$ of
$\sum_\alpha \dim\calu_\alpha$ yields
\[
	e = 2e_0
	\qquad\text{and}\qquad
	\eta = 5\sigma + 3\sqrt{\delta_0}
\]
in Lemma~\ref{lem:frame}.
The proportion of dimension removed by projecting $\calh$
to $W^\vee$ is bounded separately by $\delta$.
Restricting the domains $\calu_\alpha$ changes $e$
and $\eta$, whereas projecting $\calh$ to $W^\vee$
changes the denominator $1 - \delta$ in
Proposition~\ref{prop:slope}.

To integrate the proportions of slopes below a given
threshold, the proof of Proposition~\ref{prop:slope} also
uses a lower bound for $\mu_{\min}(C)$.
Since $C = M_W^\vee$, its smallest slope is
$\mu_{\min}(C) = -\mu_{\max}(M_W)$.
The estimates for $M_W$ give, for a fixed $C_H > 0$,
\[
	s + \mu_{\max}(M_W) \leq b x^{C_H}.
\]

Thus \cite{alpoge} can take $H = b x^{C_H}$ in
Proposition~\ref{prop:slope}. The number $u$ can be taken to be
$\max_\alpha(\mu_{\max}(N_\alpha) - h_\alpha) - s$.
The bounds for slopes of $M_\alpha$ and for the indices
arising from changes of integral lattices at finite primes
also bound $u$.
To combine Proposition~\ref{prop:slope} with the bounds for
norms of period maps, \cite{alpoge} keeps track of how
$s$, $u$, and $H$ vary with the automorphic weights and levels.
In particular, the choice of $T_\alpha$ relates the dimensions
of the spaces of automorphic forms to the norms of the
period maps.

\subsection{Recovering the main term
from normalized automorphic periods}
\label{subsec:theta-cancellation}

To bound $\cala(a, t, w) - \calm(a, w)$,
\cite{alpoge} combines the bounds for the norms of
$b_\alpha$ with those for the valuations of
$P_\alpha(f, g)$.
Equation~\ref{eq:fourier-balance} expresses the difference
$\cala(a, t, w) - \calm(a, w)$ in terms of the corrected
sums $G_\chi$.
A bound for $\cala(a, t, w)$ alone would not suffice.
The bounds for finite valuations of period values and
for archimedean norms in \cite{alpoge} recover
$\calm(a, w)$ with exactly the constants in that equation,
leaving an error small enough for the proposed proof.

The extension from CM elliptic curves to abelian varieties
in Anderson~\cite{anderson1982} drew on
Shimura's~\cite{shimura1979periods} relations between
periods, together with calculations of periods of Fermat
curves by Weil~\cite{weil1976periods} and by Rohrlich
in the appendix to Gross's~\cite{gross1978periods} paper.
Anderson~\cite[\S4]{anderson1982} also formulated and
proved a result of Deligne, unpublished at the time,
relating CM periods to gamma values.
The algebraic factors left undetermined by these
formulas also matter in \cite{alpoge}, because they
affect the finite valuations of the normalized
automorphic periods.

Accounting for these factors requires more than their
algebraicity. The argument also needs to know how the periods
change under Galois conjugation. For this, \cite{alpoge} uses
reciprocity for elliptic curves with complex multiplication:
the conjugate elliptic curve and the action on its torsion
are described through the Artin map. This is the elliptic
case of the theory of
Shimura and Taniyama~\cite{shimura-taniyama1961}; see
Milne~\cite[Theorem~3.13]{milne2007cm} for a statement in terms
of complex uniformization.
The algebraic factors in the formulas for CM periods can
also have denominators at finite places. To control these,
\cite{alpoge} uses the
integrality of suitable modified values of abelian
$L$-functions at negative integers over totally real fields,
proved by Deligne and Ribet~\cite{deligne-ribet1980}.
The reciprocity law and the integrality of the modified
$L$-values control the algebraic factors in the expressions
for CM periods; identities involving only absolute values
would not determine the valuations of these factors
at finite places.

The comparison of periods also involves dimensions and
multiplicities, because \cite{alpoge} averages the periods
over spaces of automorphic forms.
The dimensions of these spaces vary with the highest weights,
and the multiplicities of their automorphic representations
affect the average as well.
To compute the dimensions and multiplicities, \cite{alpoge}
uses Weyl's~\cite{weyl1946} formulas for dimensions of
representations at infinity together with the mass formulas
associated with Siegel~\cite{siegel1935}.
In Siegel's theory, weighted counts of lattices were related
to products of local densities.
Together with the Chowla--Selberg formula, the dimension
and mass formulas are singled out in \cite{alpoge} in
its explanation of the cancellation between the main
terms from norms of $b_\alpha$ and valuations of
$P_\alpha(f, g)$.

The leading terms in these dimensions also have a
geometric meaning. Hirzebruch's
proportionality principle related characteristic numbers of
compact locally symmetric spaces to those of their compact
duals.
Mumford~\cite{mumford1977} extended this comparison to
noncompact arithmetic quotients by controlling Hermitian
metrics near the boundary. In \cite{alpoge}, the resulting
relation between intersection numbers and invariant volumes
identifies the leading growth of the dimensions of spaces
of automorphic forms with a polynomial in the highest weights
of the representations at infinity. The intersection numbers
used to bound covolumes in
Section~\ref{subsec:geometry-lattices} thus also determine
the leading terms in these dimensions.

To see how the leading terms in \cite{alpoge} cancel, fix
one element $u \in H$ indexing the integers
$w_{u, j, \rho}$ in Section~\ref{sec:fourier},
and suppress $u$ from the notation.
Recall from Section~\ref{sec:fourier} that each selected
complex place $t \in T$ has a positive parameter $a_t$.
Write $w_{j, \rho} > 0$ for the integers specifying the
blocks of Harish--Chandra parameters at the real places
of $E^+$ in the $m$ theta lifts, as in
Section~\ref{subsec:theta-lifts}.
The indices $\rho \in \Phi$ represent these places in the
chosen CM type, and $f = |\Phi| = [E^+ : \Q]$, as in
Section~\ref{sec:fourier}.
Recall from Section~\ref{subsec:fourier-correction}
that $\kappa$ is the character of the chosen imaginary
quadratic subfield of $E$ and
$\ell_\kappa = L'(1, \kappa)/L(1, \kappa)$.
Let $\Delta_E$ be the discriminant of $E$, and put
$v := \verts{\Delta_E}^{1/[E : \Q]}/2$, half its root
discriminant.
Also put $A := \sum_{t \in T} a_t$.

Write $\log\Omega$ for the mean of the logarithms
of the CM period factors in the theta construction.
The normalization includes a correction from the
different of $E$ over the imaginary quadratic field
attached to $\kappa$.
With this correction, the Chowla--Selberg formula gives
\[
	\log\Omega = \gamma + \log\paren{\pi/v} - \ell_\kappa.
\]
Thus the logarithmic derivative in this expression
comes from the CM periods used to normalize the
automorphic construction.
The lower bounds for the valuations of period values
contribute the term $D_{\div}$ below. The quantity $L_w$
records the logarithms of the integers $w_{j, \rho}$:
\begin{align*}
	D_{\div}
		& := m\sum_{t \in T}
		\paren{a_t\log a_t - a_t - a_t\log\Omega}, \\*
	L_w & := \sum_{j = 1}^m\frac{1}{f}
		\sum_{\rho \in \Phi}\log(w_{j, \rho}v/\pi).
\end{align*}
The sum of the main terms from
Equation~\ref{eq:fourier-balance} is
\[
	\calm_{\tot}
	:= \sum_{j = 1}^m\sum_{t \in T}
	a_t\paren{\log a_t - 1 - \gamma + \ell_\kappa
	- \frac{1}{f}\sum_{\rho \in \Phi}\log w_{j, \rho}}.
\]
Since $\log(wv/\pi) = \log w + \log v - \log\pi$,
the contributions from $\log v - \log\pi$ cancel against
the corresponding terms in $\log\Omega$.
Consequently,
\begin{equation}
\label{eq:leading-cancellation}
	D_{\div} - AL_w = \calm_{\tot}.
\end{equation}
Observe that $\calm_{\tot}$ is exactly the main
term from Equation~\ref{eq:fourier-balance}, summed over
the theta lifts and the complex places indexed by $T$.
Thus the contributions from finite valuations and
archimedean norms account for precisely the main term
subtracted from the sums over prime powers.

To see how Equation~\ref{eq:leading-cancellation} enters
the comparison of norms of $b_\alpha$ with valuations
of $P_\alpha(f, g)$, consider first the choice of
$T_\alpha$.
This is an auxiliary rational prime in the level of the
initial automorphic forms, and \cite{alpoge} chooses its
size using the dimensions of the spaces of automorphic forms.
Write $d_\alpha^*$ for the product
of the mass, the indices of the fixed level subgroups,
and the dimensions of the representations at infinity
for the initial group. The full space at level $T_\alpha$,
before imposing the additional conditions at this prime,
has dimension $d_\alpha^*(T_\alpha^k - 1)^f$.
The factor $T_\alpha^k - 1$ counts nonzero vectors over
the residue field, and there are $f$ places above
$T_\alpha$ in $E^+$.

Recall the corresponding main term $D_*$ for the dimension
of the space of test automorphic forms from
Section~\ref{subsec:theta-slopes}.
The parameter $\Gamma_P > 1$ controls the dimensions of the
spaces of initial automorphic forms relative to the dimension
of the space of test automorphic forms: \cite{alpoge}
chooses $T_\alpha$ so that
\[
	\paren{\frac{D_*}{d_\alpha^*\Gamma_P^2}}^{1/(fk)}
	\leq T_\alpha \leq
	\paren{1 + \frac{1}{fk}}
	\paren{\frac{D_*}{d_\alpha^*\Gamma_P^2}}^{1/(fk)}.
\]
The prime also satisfies the required splitting and
congruence conditions. Thus the estimates from Weyl's formula
and the mass formula
determine a bound for $\log T_\alpha$. The term
$-A\log T_\alpha$ below comes from the period map at
this auxiliary prime.

With $T_\alpha$ chosen, \cite{alpoge} compares the
integral lattices in $\calu_\alpha^\circ$, keeping track
of how imposing divisibility of period values changes
their mean slopes.
The construction starts with
$M_\alpha = \wt M_\alpha\cap\calu_\alpha^\circ$.
The restriction to $\calu_\alpha^\circ$ has already
removed the invariant components at $T_\alpha$.
The subsequent construction in \cite{alpoge} gives a
finite-index sublattice $M'_\alpha \subseteq M_\alpha$
using local operators at the finite primes.
At the primes where valuations of period values are
bounded below, the construction combines images under
iterates of these operators with powers of the prime and
intersects with the chosen integral submodules.
Thus $M'_\alpha$ still spans $\calu_\alpha^\circ$ over
$K$. The change from $M_\alpha$ to $M'_\alpha$ is
measured by local lengths and does not remove further
dimensions from the space of automorphic forms.

At a finite prime $\mfp$ of $K$, let $e_\mfp$ be the
ramification index over the rational prime below $\mfp$.
Measure local exponents in units in which that rational
prime has valuation $1$.
For the $j$th theta lift, write $g_{j, \mfp}$ for its contribution
to the lower bound for valuations of period values,
$F_{j, \mfp}$ for the change from the local choice of Hecke
characters, and $E_{\alpha, j, \mfp}$ for the correction
from normalizing the theta lift.
Set $g_{j, \mfp} = 0$ at primes where the lower bound for
valuations of period values is not used.
All these exponents have finite support.
The fractional ideal recording these lower bounds is
\[
	\mfa_\alpha :=
	\prod_\mfp \mfp^{\left\lfloor e_\mfp
		\sum_{j = 1}^m
		(g_{j, \mfp} + F_{j, \mfp}
		- E_{\alpha, j, \mfp})\right\rfloor}.
\]
The valuation bounds say that
$P_\alpha(M'_\alpha, M_W) \subseteq \mfa_\alpha$.
Consequently $N_\alpha = \mfa_\alpha^{-1}M'_\alpha$
satisfies $P_\alpha(N_\alpha, M_W) \subseteq \calo_K$.
When an exponent in $\mfa_\alpha$ is positive, this
rescaling divides elements of $M'_\alpha$ by the
corresponding prime ideal power; the divisibility of the
period values is precisely what keeps their images
integral. The lattice $N_\alpha$ remains in the original
space $\calu_\alpha^\circ$, whose dimension is unchanged.

Passing from local exponents to slopes means weighting a
valuation by the logarithm of the norm of its prime ideal.
In the normalization of Section~\ref{subsec:geometry-lattices},
put $c_\mfp := 2e_\mfp\log(\rmn\mfp)/[K : \Q]$.
If $\tau_\mfp$ records the allowance for restricting
$M_\alpha$ to $M'_\alpha$ at $\mfp$, the contributions to
the change in mean slope are
\begin{align*}
	F & := \sum_\mfp c_\mfp\sum_{j = 1}^m F_{j, \mfp}, \\
	G & := \sum_\mfp c_\mfp
		\paren{\sum_{j = 1}^m g_{j, \mfp} - \tau_\mfp}, \\
	E_\alpha & := \sum_\mfp c_\mfp
		\sum_{j = 1}^m E_{\alpha, j, \mfp}.
\end{align*}
The local exponents in $G$ explain how sums over prime powers
enter the change in mean slope from $M_\alpha$ to $N_\alpha$.
Consider a rational prime $p$ unramified in $E$, of the inert
type selected in Section~\ref{sec:fourier}, and at which
the lower bound for valuations of period values is used.
The lower bound applies for
$p \leq |H|x\exp(x^{\varepsilon/3})$.
Fix a prime $\mfp$ of $K$ above $p$.
Let $T_\mfp \subseteq T$ consist of the selected places
for which the divisibility conditions on period values
at $\mfp$ hold, and let
$\tau_t$ be the representative of the place indexed by $t$
in the chosen CM type.
For an odd integer $\nu$, the relevant weight is
$w_{j, c\Frob_p^\nu\tau_t}$, where $c$ is complex
conjugation. The conjugation returns the transported place
to the chosen CM type.
These are the parameters in the blocks introduced in
Section~\ref{subsec:theta-lifts}:
$w_{j, \rho} = e_{j - 1, \rho}$ for a representative
$\rho$ in the CM type.
With $R_\mfp$ collecting the losses in the local estimate,
\cite{alpoge} obtains
\[
	\sum_{j = 1}^m g_{j, \mfp} - \tau_\mfp
	\geq \sum_{j = 1}^m\sum_{t \in T_\mfp}
	\sum_{\substack{\nu \geq 1\\\nu\ \text{odd}}}
	\paren{\frac{a_t}{p^\nu}
		- w_{j, c\Frob_p^\nu\tau_t}}_+
	- R_\mfp.
\]
The sum is finite because $w_{j, \rho} \geq 1$.
The local condition on Frobenius accounts for the odd
exponents. The coefficients $c_\mfp$ satisfy
$\sum_{\mfp \mid p}c_\mfp = 2\log p$, since
$\sum_{\mfp \mid p} e_\mfp\log(\rmn\mfp)
= [K : \Q]\log p$.
After accounting for the places of $T$ omitted from
$T_\mfp$, summing the bounds for valuations over
$\mfp \mid p$ reproduces the terms $(a_t/p^\nu - w)_+$
in Equation~\ref{eq:arithmetic-sum}.
To keep the losses from the omitted places and the error
$R_\mfp$ small,
\cite{alpoge} controls the number of selected places in
short segments of Frobenius orbits, as described in
Section~\ref{subsec:period-bound}.

Recall from Section~\ref{subsec:theta-slopes} that
$h_\alpha$ bounds the height of $b_\alpha$.
Write $L_\alpha$ for the remaining allowance for a
decrease in mean slope when passing from $M_\alpha$
to $N_\alpha$.
This allowance includes the loss from rounding the
exponents in the fractional ideal down to integers.
The local normalizations at two auxiliary primes $g_0$
and $g_1$ contribute $\ell_g := \log(g_0g_1)$.
The same term occurs in the estimate for $\log T_\alpha$.
With nonnegative error bounds
$E_{\div}$, $E_{\slopeerr}$,
$E_{\normerr}$, and $E_{\counterr}$,
the estimates in \cite{alpoge} take the form
\begin{align}
	\mu(C) + h_\alpha - F
		& \leq D_{\div} - A\log T_\alpha
		+ E_{\div},
	\label{eq:divisibility-input} \\
	\mu(N_\alpha)
		& \geq \mu(M_\alpha) + G + F - E_\alpha - L_\alpha,
	\label{eq:quotient-input} \\
	\mu(M_\alpha) & \geq -E_{\slopeerr},
	\notag \\
	E_\alpha & \leq mA\ell_g + E_{\normerr},
	\label{eq:source-input} \\
	\log T_\alpha & \geq L_w + m\ell_g - E_{\counterr}.
	\label{eq:dimension-input}
\end{align}
Equation~\ref{eq:divisibility-input} compares the height
$h_\alpha$ of the period map and the mean slope of $C$
with the valuations of period values,
while Equation~\ref{eq:quotient-input} records the effect
of restricting and rescaling the initial lattices.
The remaining bounds concern the slopes of
$M_\alpha$, the normalization of the theta lifts, and the
auxiliary prime $T_\alpha$ selected using the dimension
and mass formulas. Notice that the change $F$ in the local
normalizations occurs in both of the first two estimates,
and that $\ell_g$ occurs both in $E_\alpha$ and in
$\log T_\alpha$. These terms cancel when the inequalities
are combined; the remaining expression
$D_{\div} - AL_w$ is precisely the main term in
Equation~\ref{eq:leading-cancellation}.

Recall that $s$ is the mean of $\mu(N_\alpha) - h_\alpha$,
weighted by the ranks of $N_\alpha$.
Let $\ol L$ be the corresponding mean of $L_\alpha$.
By Equations~\eqref{eq:divisibility-input}--
\eqref{eq:dimension-input},
\[
	s \geq G + \mu(C) - \calm_{\tot}
	- \paren{E_{\slopeerr} + E_{\normerr}
	+ E_{\div} + AE_{\counterr}} - \ol L.
\]
The two occurrences of $mA\ell_g$ cancel, and
Equation~\ref{eq:leading-cancellation} identifies the
remaining main term with $\calm_{\tot}$.
Write $\cala_{\tot}$ for the sum of
$\cala(a_t, t, w_j)$ over $1 \leq j \leq m$ and $t \in T$,
where $w_j$ denotes the collection $(w_{j, \rho})_{\rho \in \Phi}$
of positive parameters in Equation~\ref{eq:arithmetic-sum},
and suppose
$\cala_{\tot} - G \leq E_{\loss}$.
Since Proposition~\ref{prop:slope} bounds $s - \mu(C)$,
the excess of the arithmetic sum over its main term satisfies
\begin{equation}
\label{eq:arithmetic-error}
	\begin{aligned}
		\cala_{\tot} - \calm_{\tot}
		& \leq E_{\slopeerr} + E_{\normerr}
		+ E_{\div} + AE_{\counterr} \\
		&\quad + \ol L + E_{\loss}
		+ \frac{4u\log(1 + H/u) + (\eta + 4\sqrt{e})H}
			{1 - \delta}.
	\end{aligned}
\end{equation}
The left-hand side is the sum of the differences
$\cala(a_t, t, w_j) - \calm(a_t, w_j)$ from
Equation~\ref{eq:fourier-balance}.
Thus, by comparing the norms of $b_\alpha$ with the
valuations of $P_\alpha(f, g)$, \cite{alpoge} has removed
exactly the main term in Equation~\ref{eq:fourier-balance}.
It remains to bound the errors on the right-hand side of
Equation~\ref{eq:arithmetic-error}.
Among them is $\ol L$, the mean allowance for a possible
decrease in slope when the integral lattices of automorphic
forms are changed.

\subsection{The bound for
\texorpdfstring{$\cala_{\tot} - \calm_{\tot}$}
{A total - M total}}
\label{subsec:period-bound}

To use Equation~\ref{eq:arithmetic-error} in the character
identity of Equation~\ref{eq:fourier-balance}, \cite{alpoge}
chooses the automorphic forms, weights, and complex places
of $E$ so that the bounds for valuations of period values,
norms of period maps, and slopes of lattices of automorphic
forms hold together.
Recall the group $H$, the sets $T$ and $T_2$ of selected
complex places of $E$, and the scale $b$ of $w_{j, \rho}$
from Section~\ref{sec:fourier}.
The chosen CM type supplies representatives for these places.
At unramified finite primes, Frobenius acts on the places;
in terms of the representatives, the action includes the
complex conjugation needed to stay in the chosen CM type.
The parameter $k$ is the dimension of the initial Hermitian
space $X_0$. Write $n := |H|$, $t := |T|$, and
$v_2 := |T_2|$, and let $a$ be an upper bound for the
parameters $a_t$.
The coefficient field is still denoted by $K$.

The choice of $T_2$ illustrates the competing requirements
on the selected complex places. More places in $T_2$ give
more divisibility of period values, but too many in a short
segment of a Frobenius orbit increase the losses in the
lower bounds for valuations. To choose a large set $T_2$
that meets each relevant short segment in few places,
\cite{alpoge} uses an idea from additive combinatorics.
Salem and Spencer~\cite{salem-spencer1942} studied large sets
of integers containing no nontrivial three-term arithmetic
progression. Behrend~\cite{behrend1946} obtained his stronger
construction by placing integer vectors on a sphere before
encoding them as integers.

The modification of Behrend's construction used in
\cite{alpoge} excludes three-term linear relations among
the selected integers with bounded nonzero coefficients
whose sum is zero.
After restricting and translating Behrend's set,
\cite{alpoge} uses its elements to select the places in $T_2$
so that a short segment of a Frobenius orbit meets $T_2$
in at most two points. Thus a method originally developed
to avoid arithmetic progressions also selects enough complex
places of $E$ for the period values to acquire the required
divisibility, while controlling how often the selected places
occur in a short segment of a Frobenius orbit.

With these choices of automorphic forms, weights, and
complex places, \cite{alpoge} bounds
$\cala_{\tot} - \calm_{\tot}$ as follows, for a fixed
exponent $c_{\err} \geq 0$:
\begin{equation}
\label{eq:theta-bracket}
	\cala_{\tot} - \calm_{\tot}
	\leq x^{c_{\err}\varepsilon}
	\paren{ta\paren{1 + \frac{m^2}{k}}
	+ m\paren{2nmbx^\varepsilon
	+ \frac{v_2 kbx^{2\varepsilon}}{n^2}}}.
\end{equation}

The terms in Equation~\ref{eq:theta-bracket} record the
errors in comparing the period values and slopes of lattices
of automorphic forms as the weights, levels, and selected
complex places of $E$ vary.

\begin{remark}
\label{rem:theta-errors}
	Estimates for the inner products arising from pairs of
	period maps $b_\alpha$ control $e$ and $\eta$ in
	Proposition~\ref{prop:slope}. Estimates for the changes in
	the integral lattices of automorphic forms control
	$\ol L$. The remaining terms account for divisibility
	of period values at finite places, the slopes of the
	initial lattices, and the dimensions of the spaces of
	automorphic forms. For the eventual choice of parameters,
	the crucial point is that $c_{\err}$ is independent
	of the small parameter $\varepsilon$.
\end{remark}

Equation~\ref{eq:theta-bracket} is the bound used with the
character identity in Equation~\ref{eq:fourier-balance}.
Before choosing the parameters, however, it remains to
account for the loss of divisibility of period values when
the integral lattices of automorphic forms are changed.
The bound for $\ol L$ included in
Equation~\ref{eq:theta-bracket} uses the Galois cohomology
of Section~\ref{sec:cohomology}.


\section{Controlling denominators with Galois cohomology}
\label{sec:cohomology}

The term $\ol L$ in Equation~\ref{eq:arithmetic-error}
allows for the decrease in mean slope when \cite{alpoge}
restricts and rescales the initial lattice of automorphic
forms to record divisibility of the period values.
One difficulty in bounding that decrease comes from projection
onto chosen Hecke eigenspaces. A decomposition of a vector
space need not split an integral lattice inside it, so
projection onto a summand can introduce denominators even
when the decomposition respects every Hecke operator.

To bound these denominators, \cite{alpoge} uses integral
operators that separate the chosen Hecke eigenspaces from
the other eigenspaces. The elementary step is recorded in
Lemma~\ref{lem:integral-projection}; the arithmetic enters
in the divisibility of the operators' eigenvalues.
The divisibility of these eigenvalues reflects congruences
between automorphic forms.
To measure those congruences, \cite{alpoge} passes to
extension classes of the associated Galois representations.
The bounds for the orders of the groups of extension
classes retain their dependence on the number fields,
weights, and representations, since all three change in
the construction of the periods.

\subsection{Denominators introduced by projection}

Recall from Section~\ref{subsec:theta-lifts} that
the pairings $P_\alpha$ have values in the coefficient
field $K$.
Fix a rational prime $\ell$ and a place $\lambda \mid \ell$
of $K$. Write $K_\lambda$ for the completion and
$\calo_\lambda$ for its ring of integers.
The valuation $\ord_{\calo_\lambda}$ takes the value $1$
on a uniformizer.
Consider a full $\calo_\lambda$-lattice $M$ in
$V = V_1 \oplus V_2$ over $K_\lambda$.
If $e$ denotes projection onto $V_1$, then
$M \cap V_1 \subseteq eM$; the quotient measures the
denominators introduced by the projection.
Suppose an endomorphism preserving $M$ acts by a nonzero
scalar on $V_1$ and vanishes on $V_2$.
Dividing by that scalar recovers the projection, and gives
the following bound.

\begin{lemma}
\label{lem:integral-projection}
	Suppose $T \in \End_{\calo_\lambda}(M)$ acts by a
	nonzero scalar $a \in \calo_\lambda$ on $V_1$ and by
	zero on $V_2$. Then $a eM \subseteq M \cap V_1$, and
	\[
		\length_{\calo_\lambda}
		\paren{eM/(M \cap V_1)}
		\leq \dim_{K_\lambda}(V_1)
		\ord_{\calo_\lambda}(a).
	\]
\end{lemma}

\begin{proof}
	For $m \in M$, the equality $aem = Tm$ shows that
	$aem \in M \cap V_1$.
	Thus $eM/(M \cap V_1)$ is a quotient of $eM/aeM$.
	Since $eM$ is free of rank $\dim_{K_\lambda} V_1$,
	the desired length bound follows.
\end{proof}

In the automorphic application, distinct systems of Hecke
eigenvalues can become congruent modulo $\lambda$.
An integral Hecke operator that vanishes on the eigenspace
for one system of Hecke eigenvalues has an eigenvalue
divisible by $\lambda$ on every congruent eigensystem.
Thus congruence ideals enter the bound for denominators
introduced by projection.
Suppose the integral Hecke algebra is a local subalgebra
$\mathbb T \subseteq \calo_\lambda^{\calx}$ that separates
the finite set $\calx$ of eigensystems and preserves $M$.
The coordinate $t_\pi$ of $t \in \mathbb T$ is its eigenvalue
on the eigenspace $V_\pi$ corresponding to $\pi \in \calx$.
Write
$V = \bigoplus_{\pi \in \calx} V_\pi$ and
$m_\pi := \dim_{K_\lambda} V_\pi$.
For a subset $Z \subseteq \calx$, let $e_Z$ project onto
$V_Z := \bigoplus_{\pi \in Z} V_\pi$.
For each $\pi \in Z$, the relevant congruence ideal is
\[
	\mfc_\pi :=
	\{t_\pi : t \in \mathbb T,
	\ t_{\pi'} = 0\text{ for every }\pi' \notin Z\}
	\subseteq \calo_\lambda.
\]
The ideal records the divisibility forced on the
eigenvalue at $\pi$ when an integral Hecke operator
kills every eigenspace outside $Z$. The estimate used in
\cite{alpoge} includes
\[
	\length_{\calo_\lambda}
	\paren{e_Z M/(M \cap V_Z)}
	\leq \sum_{\pi \in Z} m_\pi
	\length_{\calo_\lambda}
	(\calo_\lambda/\mfc_\pi).
\]
At two fixed auxiliary primes, \cite{alpoge} also uses
integral operators to retain only a subset of the eigenspaces
indexed by $Z$. If such an operator acts by an integer
$A \neq 0$ on the retained eigenspaces and by zero
on the other eigenspaces in $Z$, the bound has an
additional $\ord_{\calo_\lambda}(A)$ for each retained
eigenspace, counted with its dimension.

To bound the denominators introduced by $e_Z$, \cite{alpoge}
bounds the lengths of the quotients
$\calo_\lambda/\mfc_\pi$.
Hida~\cite{hida1981} had related congruences
between cusp forms to special values of their
$L$-functions. In \cite{alpoge}, the Galois representations
of Section~\ref{subsec:automorphic-galois} provide another
way to measure the congruences: integral lattices can
retain extension classes that disappear when the
representations are semisimplified over $K_\lambda$.
To identify the groups whose lengths enter the denominator
bound, it helps to write out the coefficients of these
extension classes and their restrictions at the finite places.

\subsection{Classes that vanish over the local fields}

The coefficients of the extension classes can be read from
the Galois representations attached to a theta lift.
Recall that $h$ is the odd integer introduced in
Section~\ref{subsec:theta-lifts} to specify the sizes of
the groups in the theta lifts;
$m$ is the number of theta lifts.
Use $G_E = \Gal(\ol E/E)$ and the cyclotomic character
$\epsilon_\ell$ with the conventions of
Section~\ref{subsec:automorphic-galois}.
The Tate twists in the denominator estimate come from an
auxiliary theta lift between unitary groups of Hermitian
$E$-spaces of dimensions $r = k + m - 1$ and $r + h$;
the space of dimension $r + h$ is totally definite.
For a retained Hecke eigensystem $\pi$ on the larger group,
the associated semisimple representation of $G_E$ over
$K_\lambda$ in \cite{alpoge} decomposes into an
$r$-dimensional representation $\rho_\lambda$ and
one-dimensional representations $\xi_1, \ldots, \xi_h$:
\begin{align*}
	R_\lambda & \simeq \rho_\lambda
	\oplus \bigoplus_{c = 1}^h \xi_c, \\
	\xi_c & = \xi_1\epsilon_\ell^{-(c - 1)}.
\end{align*}
The one-dimensional summands $\xi_c$ of $R_\lambda$
come from the additional characters in the base change
of the auxiliary theta lift. After tensoring with
$\xi_1^{-1}$, these summands become
$1, \epsilon_\ell^{-1}, \ldots,
\epsilon_\ell^{-(h - 1)}$.
This explains both the negative Tate twists and the
range $1 \leq j < h$ that will occur below.

The summand $\rho_\lambda$ also contributes to the bound
for denominators. To describe that contribution, choose
a Galois-stable lattice $T_\pi$ in
$\rho_\lambda \otimes \xi_1^{-1}$, and set
$A_\pi := (T_\pi \otimes_{\calo_\lambda} K_\lambda)/T_\pi$.
Write $H^i(E, A_\pi)$ for continuous Galois cohomology
$H^i(G_E, A_\pi)$, and use the same convention for
completions $E_w$ at finite places $w$ of $E$.
The corresponding term in \cite{alpoge} is the length of
a Selmer group: the subgroup of $H^1(E, A_\pi)$ whose
restrictions to the local fields satisfy specified conditions.
At $w \mid \ell$, take the finite, or crystalline, local
condition of Bloch and Kato~\cite[\S3]{bloch-kato1990}:
the image of
$H^1_f(E_w, T_\pi \otimes_{\calo_\lambda} K_\lambda)$
in $H^1(E_w, A_\pi)$.
Away from $\ell$ and the allowed places of ramification,
the classes are required to be unramified; at the allowed
places away from $\ell$, no local restriction is imposed.
The length of this Selmer group enters the denominator
estimate alongside lengths of cohomology groups with
coefficients $\Q_\ell/\Z_\ell(-j)$, for $1 \leq j < h$;
the twist means that $G_E$ acts on $\Q_\ell/\Z_\ell$
through $\epsilon_\ell^{-j}$.
Further terms measure the indices between the integral
lattices used in the local Galois comparisons, the class
number of $E$, and valuations of differences of roots of
unity.

To bound the length of the Selmer group for $A_\pi$,
\cite{alpoge} varies the auxiliary characters before
fixing the lattices.
Write $s_\pi$ for the $\calo_\lambda$-length of this group
divided by the ramification index
$e_\lambda := \ord_{\calo_\lambda}(\ell)$.
The chosen finite-order twists make the Selmer group finite
and give $s_\pi \leq \nu_\ell + \ell^{-2}$.
With $v_\ell$ normalized by $v_\ell(\ell) = 1$, put
\[
	\nu_\ell := \min_{g \in G_E}
	v_\ell\paren{\epsilon_\ell(g)^{hr} - 1}.
\]
The integer $\nu_\ell$ measures how close the $hr$-th
powers in the image of the cyclotomic character
are to $1$.
Recall from Section~\ref{subsec:period-bound} that
$n = |H|$, where
$\Gal(E/\Q) \simeq (\Z/2\Z)^2 \times H$.
With this notation, \cite{alpoge} obtains
\[
	\sum_\ell \nu_\ell\log\ell
	\leq 2\log n + \log h + \log r.
\]
Since $\sum_\ell \ell^{-2}\log\ell$ also converges,
\cite{alpoge} can bound the contribution from $\rho_\lambda$
after summing over the coefficient primes.
It remains to bound the contributions from the
one-dimensional summands of $R_\lambda$.
These contributions involve the groups $\cals_\ell(E, j)$,
which can be defined directly in Galois cohomology.
Let $S_\ell$ be the set of finite places of $E$ above
$\ell$, and write $G_{E, S_\ell}$ for the Galois group
of the maximal extension of $E$ unramified away from
$S_\ell$ and the archimedean places.
For $j \geq 1$, the group $\cals_\ell(E, j)$ is the kernel of
\[
	H^1\paren{G_{E, S_\ell}, \Q_\ell/\Z_\ell(-j)}
	\longrightarrow
	\prod_{w \mid \ell}
	H^1\paren{E_w, \Q_\ell/\Z_\ell(-j)}.
\]
When $\cals_\ell(E, j)$ has finite length, write
$s_\ell(E, j) := \length_{\Z_\ell} \cals_\ell(E, j)$.

\begin{remark}
	The groups $\cals_\ell(E, j)$ are Tate--Shafarevich
	groups for the Galois modules $\Q_\ell/\Z_\ell(-j)$.
	Although the definition only asks for vanishing at
	$w \mid \ell$, these classes are trivial over every
	completion of $E$.
	Indeed, let $w \nmid \ell$ have residue field of
	order $q_w$.
	The classes are unramified at $w$, and geometric
	Frobenius acts on $\Q_\ell/\Z_\ell(-j)$ by $q_w^j$.
	Since $j \geq 1$, multiplication by $q_w^j - 1$
	is surjective on $\Q_\ell/\Z_\ell$, so the
	unramified first cohomology at $w$ vanishes.
	The archimedean completions are complex because
	$E$ is a CM field, so their first cohomology
	also vanishes.
	The study of groups of locally trivial Galois cohomology
	classes, such as $\cals_\ell(E, j)$, goes back to the
	work of Tate~\cite[\S3, pp.~290--291]{tate1963}
	and Poitou~\cite{poitou1967} on global duality.
\end{remark}

The denominator bound adds the contributions from all
coefficient primes and all Tate twists in the required range.
For a finite $\ell$-primary module, its length times
$\log\ell$ is the logarithm of its order.
To record this total, for an integer $h' \geq 1$,
let $\calp$ range over the finite sets of rational primes
and put
\[
	\calv(E, h') := \sup_{\calp}
	\sum_{\ell \in \calp} \log \ell
	\sum_{1 \leq j < h'} s_\ell(E, j).
\]
Set $\calv(E, h') = \infty$ if $\cals_\ell(E, j)$ has infinite
length for any prime $\ell$ and any $1 \leq j < h'$.
A finite bound for $\calv(E, h')$ therefore bounds the orders
of the kernels $\cals_\ell(E, j)$ for all primes $\ell$ and
all $1 \leq j < h'$ at once, and includes their finiteness.
The denominator estimate uses this sum with $h' = h$.

For the theta lifts, \cite{alpoge} uses $\calv(E, h)$ to
bound the indices of projected lattices.
At a finite place $w \mid \ell$ of the coefficient field $K$,
let
$M^{\pr}_{j, w}$ be the lattice obtained by projecting
onto the retained Hecke eigenspaces at the $j$-th theta lift,
for $1 \leq j \leq m$.
Let $M^{\integ}_{j, w}$ be the intersection of those
same eigenspaces with the original integral lattice
of automorphic forms.
Write $\calo_w$ for the ring of integers of $K_w$, and
set $e_w := \ord_{\calo_w}(\ell)$ and
\[
	\eta_{j, w} := \frac{1}{e_w}
	\length_{\calo_w}
	\paren{M^{\pr}_{j, w}/M^{\integ}_{j, w}}.
\]
Among the tuples of auxiliary Hecke characters in
Section~\ref{subsec:theta-lifts}, \cite{alpoge} fixes one
tuple $\boldsymbol\mu_0$ as a reference.
Sum over the finitely many coefficient places where
\cite{alpoge} uses auxiliary characters different from the
fixed reference choice. Writing $\rmn w$ for the
cardinality of the residue field at $w$, put
\[
	\eta_j := \frac{1}{[K : \Q]} \sum_w
	e_w\eta_{j, w}\log\rmn w.
\]
Let $Z_j(\boldsymbol\mu_0)$ be the image of
the auxiliary theta lift at step $j$, and put
$d_j := \dim_\C Z_j(\boldsymbol\mu_0)$.
For the parameter choices in \cite{alpoge}, the reference
theta lift is injective, so $d_j$ is also the dimension of its
source. These source dimensions are independent of $j$.
For sufficiently large $x$, \cite{alpoge} obtains,
simultaneously for $1 \leq j \leq m$, the following bound
in the parameters of Section~\ref{subsec:period-bound},
with $f = [E^+ : \Q]$:
\begin{equation}
\label{eq:denominator-sum}
	\eta_j \leq d_j\paren{
	C_2bx^{2\varepsilon}
	\paren{fm + \frac{|T_2|k(\log x)^2}{n^2}}
	+ \calv(E, h)},
\end{equation}
provided $\calv(E, h) < \infty$.
The constant $C_2$ is independent of the varying parameters.
The factor $e_w$ restores the $\calo_w$-length in the
definition of $\eta_{j, w}$ before summing over $w$.
For the normalization of mean slope in
Section~\ref{subsec:geometry-lattices}, a quotient of lattices
of rank $d_j$ changes mean slope by twice its normalized
logarithmic index divided by $d_j$.
Using Equation~\ref{eq:denominator-sum}, \cite{alpoge}
therefore bounds the change in mean slope caused by
projection onto the retained Hecke eigenspaces.
Together with the bounds for the other changes of integral
lattices at finite primes, this gives the allowance
for denominators in Equation~\ref{eq:arithmetic-error}.

The term $\calv(E, h)$ in
Equation~\ref{eq:denominator-sum} is therefore the part of
the denominator bound still to be estimated.
Its appearance also recalls the conjectures of
Lichtenbaum~\cite{lichtenbaum1973}, which related zeta
values to the orders of \'etale cohomology groups and
algebraic $K$-groups; \cite{alpoge} explicitly points to
this perspective.

For the application to periods, the required estimate is
$\calv(E, h) \leq \exp(x^\varepsilon/2)$ for every field
$E$ and odd integer $h$ used in the theta lifts,
uniformly for $x$ in one selected long interval.
For sufficiently large $x$, the parameter choices in
\cite{alpoge} satisfy $h \leq \lfloor x^{401}\rfloor$.
Since the lengths $s_\ell(E, j)$ are nonnegative,
$\calv(E, h) \leq \calv(E, \lfloor x^{401}\rfloor)$.
In Proposition~\ref{input:cohomological-window},
\cite{alpoge} obtains the required bound by estimating
$\calv(E, h')$ at the larger cutoff
$h' = \lfloor x^{401}\rfloor$.

\subsection{Choosing number fields for bounds on the orders
of Galois cohomology groups}
\label{subsec:cohomology-fields}

The freedom to choose $E$ is useful for bounding
the length $s_\ell(E, j)$ of the
Tate--Shafarevich group $\cals_\ell(E, j)$.
To recover $\calg_\psi$ by the character averages in
Section~\ref{sec:fourier}, however, $E$ must contain
the field cut out by $\psi$.
For a primitive Dirichlet character $\psi$ of conductor
$N_\psi$, denote this field by $A_\psi$.
Thus $A_\psi$ is the fixed field of $\ker\psi$ in
$\Q(\zeta_{N_\psi})$, where $\zeta_N$ is a primitive
$N$-th root of unity.
To retain this condition while obtaining uniform bounds
for $s_\ell(E, j)$, \cite{alpoge} enlarges $A_\psi$ by
a real cyclotomic layer and two imaginary quadratic fields.
More precisely, for $a \in \Znn$
and primes $q \equiv 3 \pmod 8$ and $d \equiv 7 \pmod{16}$,
set
\[
	E(\psi, a, q, d) :=
	A_\psi \Q(\zeta_{2^{a + 2}})^+
	\Q(\sqrt{-q}) \Q(\sqrt{-d}).
\]
The compositum is taken inside a common cyclotomic field;
its factors need not be linearly disjoint.
The superscript $+$ denotes the maximal real subfield.
Write $\sigma_b$ for the cyclotomic automorphism that raises
roots of unity to their $b$-th powers. Among these automorphisms,
those fixing $E(\psi, a, q, d)$ satisfy exactly the following
conditions:
\begin{enumerate}[(i)]
	\item $b \equiv \pm 1 \pmod{2^{a + 2}}$;
	\item $\psi(b) = 1$;
	\item $\paren{\frac{b}{q}} = 1$;
	\item $\paren{\frac{b}{d}} = 1$.
\end{enumerate}
The field $A_\psi$ remains fixed, while $a$ grows with
the argument $x$ of $\calg_\psi(x)$.

The congruences imposed on $q$ and $d$ enter both the choice
of local automorphic representations and the uniform bounds
for $s_\ell(E, j)$. The conditions on their sizes, for
$Z > 1$ and $\varepsilon > 0$, are
\begin{align*}
	\tfrac{1}{2} Z^{\varepsilon/5}
	& < \log q \leq Z^{\varepsilon/5}, \\
	\tfrac{1}{2} Z^{\varepsilon/5}(\log Z)^2
	& < \log d \leq Z^{\varepsilon/5}(\log Z)^2.
\end{align*}
In addition, \cite{alpoge} imposes $q \mid d + 1$ and
$p \mid d + 1$
for every odd prime $p \leq Z^{\varepsilon/5}$.
Since both $q$ and $d$ are $3$ modulo $4$, the fields $E$
are CM.
The existence of pairs of primes satisfying all these size
and congruence conditions is proved in \cite{alpoge}.

\begin{samepage}
	The uniform bound for $\calv(E, h')$ can now be stated.
	Fix $0 < \varepsilon < 1/52$, and choose a function
	$a(x) \in \Znn$ such that, for every $x \geq 1$,
	\[
		x^{2 + 8\varepsilon} \leq 2^{a(x)}
		\leq 2x^{2 + 8\varepsilon}.
	\]
\end{samepage}
In the following estimate from \cite{alpoge}, the auxiliary
primes $q, d$ remain fixed throughout the interval, while
the cyclotomic layer varies with $x$.
This is the uniformity needed for the application to periods.

\begin{proposition}
\label{input:cohomological-window}
	For the choices of $\psi$, $\varepsilon$, and $a(x)$ in
	Section~\ref{subsec:cohomology-fields}, there are $J \geq 1$
	and $X_0$ such that, for every $X \geq X_0$ and every pair
	of primes $q, d$ satisfying the specified bounds and
	congruences with $Z = X^{1/J}$,
	there is $Y \geq X^{1/J}$ with $Y^2 \leq X$ for which
	\begin{equation}
	\label{eq:cohomological-window}
		\calv\paren{E(\psi, a(x), q, d),
		\lfloor x^{401}\rfloor}
		\leq \exp\paren{\tfrac{1}{2} x^\varepsilon}
	\end{equation}
	for every $x \in [Y, Y^2]$.
\end{proposition}

\begin{remark}
\label{rem:cohomological-uniformity}
	The exponent $401$ in \cite{alpoge} leaves room for all
	the Tate twists arising from the repeated theta lifts;
	its precise value plays no further role.
	The interval $[Y, Y^2]$ works for every rational prime $\ell$.
	The primes $q, d$ remain fixed while $a(x)$, and hence $E$,
	may change; the bounds for $s_\ell(E, j)$ hold throughout
	that interval as both $\ell$ and $j$ vary.
\end{remark}

\subsection{The two eigenspaces for complex conjugation}

To estimate the length $s_\ell(E, j)$ of the
Tate--Shafarevich group $\cals_\ell(E, j)$,
\cite{alpoge} separates the two
eigenspaces for complex conjugation on $\cals_\ell(E, j)$.
The two parts lead to different arithmetic arguments,
while the prime $2$ needs separate treatment because the
usual projections involve division by $2$.
Let $c$ be complex conjugation on $E$.
For odd $\ell$, split $\cals_\ell(E, j)$ into the
eigenspaces on which $c$ acts as $(-1)^j$ and $(-1)^{j + 1}$.
Denote their lengths by $s_\ell^+(E, j)$ and
$s_\ell^-(E, j)$, respectively.
The labels $+$ and $-$ therefore depend on the parity of $j$.
Since $2$ is invertible in $\Z_\ell$, the projections
$\paren{1 \pm (-1)^j c}/2$ show that
$s_\ell = s_\ell^+ + s_\ell^-$.

For a cutoff $h' \geq 1$, write $B_2$ for a bound on
$\sum_{1 \leq j < h'} s_2(E, j)$,
and write $B_\pm$ for bounds on the sums of $s_\ell^\pm(E, j)$
over odd primes $\ell$ and $1 \leq j < h'$, weighted by
$\log \ell$.
These bounds imply
\begin{equation}
\label{eq:cohomology-three-parts}
	\calv(E, h') \leq B_2 \log 2 + B_- + B_+.
\end{equation}
To estimate $s_\ell^+(E, j)$ and $s_\ell^-(E, j)$,
\cite{alpoge} uses global duality to relate the kernels
$\cals_\ell(E, j)$ to cohomology of positive Tate twists.
Poitou~\cite{poitou1967} and Tate~\cite{tate1963} established
the duality theorems relating global cohomology to its local
restrictions. In the application here, their theorems express
$s_\ell(E, j)$ in terms of $H^2$, with corrections from local
and global $H^0$.

When the cohomology groups have finite length,
the identity relating $s_\ell(E, j)$ to
the second Galois cohomology group in
\cite{alpoge} is
\begin{align*}
	\length_{\Z_\ell} H^2(G_{E, S_\ell}, \Z_\ell(j + 1))
		+ &\length_{\Z_\ell}
		H^0(G_{E, S_\ell}, \Q_\ell/\Z_\ell(-j)) \\
	&= s_\ell(E, j) + \sum_{w \mid \ell} \length_{\Z_\ell}
		H^0(E_w, \Q_\ell/\Z_\ell(-j)).
\end{align*}
The lengths of the local groups
$H^0(E_w, \Q_\ell/\Z_\ell(-j))$ therefore contribute to
the bound for $s_\ell(E, j)$.

\cite{alpoge} bounds $s_\ell^-(E, j)$ through generalized
Bernoulli numbers, with different arguments according to
whether $\ell$ divides $[E : \Q]$.
Write $n := [E : \Q]$ and $G := \Gal(E/\Q)$, and let
$N_E$ be the conductor of $E$, the least positive integer
such that $E \subseteq \Q(\zeta_{N_E})$.
It is enough to consider $h' \geq 2$, since the sum
defining $B_-$ is empty when $h' = 1$.

For $j \geq 1$, let $\calx_j$ consist of the characters
$\eta : G \longrightarrow \C^\times$ satisfying
$\eta(c) = (-1)^{j + 1}$, where $c$ is complex conjugation.
Write $\chi_\eta$ for the corresponding primitive
Dirichlet character.
To estimate the generalized Bernoulli numbers, write
$f_\eta$ for the conductor of $\chi_\eta$.
In terms of the Bernoulli polynomials $B_k(t)$, the
normalization in Washington~\cite[Chapter~4]{washington1997}
gives
\[
	B_{j + 1, \chi_\eta}
	= f_\eta^j \sum_{a = 1}^{f_\eta}\chi_\eta(a)
	B_{j + 1}\paren{\frac{a}{f_\eta}}.
\]
These numbers satisfy
$L(-j, \chi_\eta) = -B_{j + 1, \chi_\eta}/(j + 1)$.
To work with algebraic integers, \cite{alpoge} sets
\[
	\beta_{j, \eta}
	:= N_E
	\paren{\prod_{\substack{p \leq j + 2\\p\text{ prime}}}p}
	B_{j + 1, \chi_\eta}.
\]
The integer multiplying $B_{j + 1, \chi_\eta}$ clears its
denominator. The parity condition on $\eta$ also ensures
that $B_{j + 1, \chi_\eta}$ is nonzero.

Suppose first that $\ell$ is an odd prime not dividing $n$.
After embedding the character values in $\ol\Q_\ell$,
the projectors
$e_\eta := \frac{1}{n}
\sum_{\sigma \in G}\eta(\sigma)^{-1}\sigma$
are integral over the ring of integers of an
$\ell$-adic field containing those values.
Thus the character components can be treated separately.
The arithmetic estimate proved in \cite{alpoge} is
\[
	s_\ell^-(E, j)
	\leq \sum_{\eta \in \calx_j}v_\ell(\beta_{j, \eta}),
\]
with $v_\ell(\ell) = 1$.
For this estimate, \cite{alpoge} constructs compatible
elements in cyclotomic fields from Jacobi sums and
Stickelberger elements, forms cohomology classes using
Kolyvagin's~\cite{kolyvagin1990} derivative operators,
and applies global reciprocity.
Rubin~\cite{rubin1991} explained the corresponding
method for class groups using Gauss sums and
Stickelberger ideals.

The passage from this estimate to a sum over $\ell$ is
more elementary.
The set $\calx_j$ is stable under the Galois action on
character values, so
$M_j := \prod_{\eta \in \calx_j}\beta_{j, \eta}$
is a nonzero rational integer.
Consequently,
\[
	\sum_{\substack{\ell\text{ odd}\\\ell \nmid n}}
	s_\ell^-(E, j)\log\ell
	\leq \sum_\ell v_\ell(M_j)\log\ell
	= \log|M_j|.
\]
It remains to bound the complex absolute values of the
factors. The Fourier series of the Bernoulli polynomials
gives $|B_k(t)| \leq 4k!/(2\pi)^k$ for $k \geq 2$
and $0 \leq t \leq 1$.
Applying this inequality to the expression for
$B_{j + 1, \chi_\eta}$, and using $f_\eta \leq N_E$
and $\prod_{\substack{p \leq j + 2\\p\text{ prime}}}p
\leq 4^{j + 2}$, gives
$|\beta_{j, \eta}| \leq 16N_E^{j + 2}(j + 1)!$.
Since $|\calx_j| \leq n$, it follows that
$\log|M_j| \leq n\log\paren{16N_E^{j + 2}(j + 1)!}$.
For $1 \leq j < h'$, the inequalities
$16 \leq (h'N_E)^4$,
$N_E^{j + 2} \leq (h'N_E)^{h' + 1}$, and
$(j + 1)! \leq (h'N_E)^{h'}$ give
$\log\paren{16N_E^{j + 2}(j + 1)!}
\leq (2h' + 5)\log(h'N_E)$.
Summing over $j$ and using
$(h' - 1)(2h' + 5) \leq 3(h')^2$ therefore gives
\[
	\sum_{1 \leq j < h'}
	\sum_{\substack{\ell\text{ odd}\\\ell \nmid n}}
	s_\ell^-(E, j)\log\ell
	\leq 3n(h')^2\log(h'N_E).
\]

At an odd prime $\ell \mid n$, the projectors $e_\eta$
are no longer integral, so \cite{alpoge} instead uses
annihilators in $\Z_\ell[G]$.
This part of the argument continues
Stickelberger's~\cite{stickelberger1890}
construction of annihilators of class groups.
Let $\cals_\ell^-(E, j)$ denote the
$(-1)^{j + 1}$-eigenspace of $\cals_\ell(E, j)$.
Using a higher Stickelberger element at modulus
$N_E\ell$, \cite{alpoge} constructs
$z \in \Z_\ell[G]$ annihilating
$\varphi(N_E\ell)\cals_\ell(E, j)$, where
$\varphi$ is Euler's totient function.
Multiplication by $z$ on
$\Z_\ell[G]/\paren{c - (-1)^{j + 1}}$
has nonzero determinant $\Delta$.
The adjugate identity then shows that
$\Delta\varphi(N_E\ell)$ annihilates
$\cals_\ell^-(E, j)$.
Estimating the valuation of this scalar gives a bound
for the exponent of $\cals_\ell^-(E, j)$.
Together with a separate bound for its $\ell$-torsion,
\cite{alpoge} obtains an integer $r \geq 0$ such that
\begin{align*}
	\ell^r\cals_\ell^-(E, j) & = 0,\\
	r\log\ell & \leq C_0n(j + 1)\log(j\ell N_E),\\
	\dim_{\F_\ell}\cals_\ell^-(E, j)[\ell]
	& \leq 8\ell n\log(\ell N_E),
\end{align*}
where $C_0$ is absolute.
Filtering $\cals_\ell^-(E, j)$ by the subgroups killed
by successive powers of $\ell$ bounds its length by
$r\dim_{\F_\ell}\cals_\ell^-(E, j)[\ell]$.
After summing over $1 \leq j < h'$, this gives
\[
	\sum_{1 \leq j < h'}s_\ell^-(E, j)\log\ell
	\leq 8C_0\ell n^2(h')^2\log(h'\ell N_E)^2.
\]

Every odd prime dividing $n$ divides $[A_\psi : \Q]$,
since the cyclotomic and quadratic extensions adjoined
to $A_\psi$ have degrees that are powers of $2$.
Combining the two bounds therefore gives
\begin{equation}
\label{eq:minus-bound}
	B_- \leq 3 [E : \Q] (h')^2 \log(h' N_E)
	+ C\sum_{\substack{\ell \mid [A_\psi : \Q]\\
		\ell\text{ odd}}}
	\ell [E : \Q]^2 (h')^2 \log(h' \ell N_E)^2.
\end{equation}
The constant $C$ is absolute, so the same bound applies
throughout the interval in
Proposition~\ref{input:cohomological-window}
as $a(x)$ and $h'$ vary.

For $s_\ell^+(E, j)$, \cite{alpoge} instead uses congruences
between automorphic forms and deformations of Galois
representations.
For the fixed character $\psi$,
\cite{alpoge} first sets aside a finite set of exceptional
odd primes. At the remaining primes, it decomposes the coefficient
modules of the Galois cohomology groups according to their
prime-to-$\ell$ characters, parity, and congruences involving
$\ell - 1$ and $j$. The resulting bound for the total contribution $B_+$ in
\cite{alpoge} takes the form
\begin{equation}
\label{eq:plus-bound}
	B_+ \leq (N_E h')^C + C B_{\exc},
\end{equation}
where $B_{\exc}$ is a common bound for the contribution
to $B_+$ at each of finitely many exceptional cyclotomic
layers, after summing over the twists indexed by $j$.
The constant $C$ includes the number of these layers.

It is worth pausing at Equation~\ref{eq:plus-bound}, since
its proof in \cite{alpoge} is one of the substantial arithmetic
steps in the argument.
The bound uses deformations of Galois representations and
congruences between automorphic forms on the adelic
quotients for unitary groups in three variables and for
the group $\GSp_4$ of symplectic similitudes in four
variables, together with automorphy lifting and the
associated local and global Galois representations.
The representations in
Section~\ref{subsec:automorphic-galois} were obtained from
automorphic representations. In bounding $B_+$,
\cite{alpoge} also uses automorphy lifting to recognize
suitable deformations of Galois representations as arising
from automorphic forms.
The connection with cohomology already appears in
Mazur's~\cite[\S1.6]{mazur1989} study of deformations.
For the basic calculation, let $F$ be a number field,
let $S$ contain the archimedean places, the places above
$\ell$, and the allowed places of ramification,
and let $k$ be a finite field of characteristic $\ell$.
Write $G_{F, S}$ for the Galois group of the maximal
extension of $F$ unramified outside $S$.
For a continuous residual representation
$\ol\rho : G_{F, S} \longrightarrow \GL_n(k)$,
the adjoint module $\ad\ol\rho$ is $\End_k(k^n)$
with action $g \cdot X := \ol\rho(g)X\ol\rho(g)^{-1}$.

A lift to $k[\varepsilon]/(\varepsilon^2)$ has the form
\[
	\rho_\varepsilon(g)
	= \paren{1 + \varepsilon c(g)}\ol\rho(g).
\]
The homomorphism condition makes $c$ a $1$-cocycle,
and conjugation by a matrix congruent to the identity
changes $c$ by a coboundary.
Thus $H^1(G_{F, S}, \ad\ol\rho)$ parametrizes these
deformations up to equivalence.
For a small extension of coefficient rings with kernel
$I$, the obstruction to lifting lies in
$H^2(G_{F, S}, \ad\ol\rho) \otimes_k I$.
Imposing local conditions on the lifts restricts
$H^1(G_{F, S}, \ad\ol\rho)$ to a Selmer subspace.
In his proof of modularity for semistable elliptic curves,
Wiles~\cite{wiles1995} compared deformation rings with Hecke
algebras, with Selmer groups controlling the deformations
of Galois representations.
The work of Taylor--Wiles~\cite{taylor-wiles1995} established
the needed complete-intersection property of the Hecke algebras
by varying auxiliary primes.
Thus the attempt to show that Galois representations come
from modular forms also gave a method for relating the size
of a cohomology group to congruences between modular forms.

For higher-dimensional Galois representations, the comparison
between deformation rings and Hecke algebras was developed by
Clozel--Harris--Taylor~\cite{clozel-harris-taylor2008},
who extended the method using automorphic forms on unitary
groups.
For the part involving $\GSp_4$, \cite{alpoge} also uses
the four-dimensional Galois representations that
Weissauer~\cite{weissauer2005} constructed from certain
cuspidal automorphic representations of
$\GSp_4(\A_\Q)$.

For the bound on $B_+$, \cite{alpoge} studies deformations
of three-dimensional Galois representations over an
auxiliary imaginary quadratic field $F_0/\Q$,
with a polarization expressing conjugate self-duality.
Automorphy lifting relates these deformations to
automorphic forms on unitary groups attached to
three-dimensional Hermitian spaces over $F_0/\Q$.
Let $\theta : G_\Q \longrightarrow \{\pm 1\}$ be the
quadratic character of $F_0/\Q$.
At the reducible points relevant here, the representation
of $G_{F_0}$ is isomorphic to
$\one \oplus \restr{V}{G_{F_0}}$, where $\one$ denotes
the trivial representation and $V$ is a two-dimensional
representation of $G_\Q$ with $\det V = \theta$.
The polarization gives an action of $G_\Q$ on the
four-dimensional subspace of the adjoint module
consisting of homomorphisms between the two summands.
For this action, \cite{alpoge} identifies that subspace
with $V \oplus \paren{V \otimes_{\ol\Q_\ell}\theta}$.

For a fixed Tate twist $-j$ with $j \geq 1$,
automorphy lifting and descent in \cite{alpoge}
produce a classical cuspidal newform $f$ of weight
$2j + 1$.
Write $\rho_f : G_\Q \longrightarrow \GL_2(\ol\Q_\ell)$
for the representation attached to $f$ by
Deligne~\cite{deligne1971}, with the cohomological
normalization giving Hodge--Tate weights $\{0, 2j\}$.
In these conventions, \cite{alpoge} identifies
$V \simeq \rho_f(j)$.

The twist $j$ is a noncentral critical twist.
Kato~\cite[Theorem~14.2(1), p.~235]{kato2004}
proved finiteness of the corresponding Selmer groups
with torsion coefficients.
The Bloch--Kato Selmer groups with characteristic-zero
coefficients therefore vanish.
Applying this result to the two constituents,
\cite{alpoge} obtains
\[
	H_f^1(\Q, V) = 0
	\quad\text{and}\quad
	H_f^1\paren{\Q, V \otimes_{\ol\Q_\ell}\theta} = 0.
\]
Consequently, the projections of an adjoint Selmer class
to these two constituents vanish.
This removes their contributions to the deformation
calculation used to bound $B_+$.

The bound for $B_+$ involves all odd primes $\ell$,
so it remains to explain how \cite{alpoge} sums the
bounds obtained from these deformation problems.
The identity used for the products $M_j$ of generalized
Bernoulli numbers occurs again, but the integer now
comes from differences of Frobenius traces.

Consider first the primes $\ell$ outside the finite set
of exceptional primes chosen for $\psi$, with
$(\ell - 1) \nmid 2j$.
Fix the Tate twist $j \geq 1$, a modulus $N$ for the
Dirichlet characters, and the corresponding conditions
on the levels of the automorphic representations.
Let $\calx$ be one Galois orbit of these characters
modulo $N$, fixed independently of $\ell$.
Choose an auxiliary prime $p \geq 7$ with
$p \nmid N\Delta_{F_0}$, where $\Delta_{F_0}$ is the
discriminant of $F_0$.
For a place $w$ of $F_0$ above $p$, put
$Q := \#\paren{\calo_{F_0}/w}$,
so $Q$ is either $p$ or $p^2$.
For $\eta \in \calx$, view $\eta$ as an $\ell$-adic
character of $G_\Q$, and let $\epsilon_\ell$ be the
cyclotomic character.
The argument in \cite{alpoge} deforms the restriction
to $G_{F_0}$ of
$\eta\epsilon_\ell^j \oplus \one
\oplus \eta^{-1}\epsilon_\ell^{-j}$.
Its trace at geometric Frobenius is
\[
	t_\eta := Q^{-j}\eta(Q)^{-1} + 1 + Q^j\eta(Q).
\]

For the automorphic representations occurring in the
deformation problem, \cite{alpoge} constructs a finite
list $a_1, \ldots, a_D$ of algebraic Frobenius traces
that is independent of $\ell$.
This list includes the traces from irreducible
three-dimensional representations and from the
representations $\one \oplus \restr{\rho_f(j)}{G_{F_0}}$
arising from modular forms.
Galois conjugation permutes the indexed list, each
$Q^j a_s$ is an algebraic integer, and the bounds
for the complex absolute values give
$\verts{a_s} \leq \sqrt{Q} + 2$.
The number $D$ is bounded polynomially in $N$ and
$j + 1$, with constants depending on $F_0$.

The product
\[
	M_{j, p} :=
	\prod_{\eta \in \calx}\prod_{s = 1}^D
	Q^j(a_s - t_\eta)
\]
is therefore a rational integer.
It is nonzero because $\eta(Q)$ is a root of unity and
$\verts{t_\eta} \geq Q^j - 1 - Q^{-j} > \sqrt{Q} + 2$.
The same bounds for the factors give
$\log\verts{M_{j, p}}
\leq D\#\calx\paren{2j\log Q + 1}$.

For each character component, the deformation argument
bounds the length of an auxiliary Selmer group over
its coefficient ring, divided by the ramification index
of that ring over $\Z_\ell$.
After summing over $\eta \in \calx$, the sum of these
normalized lengths is at most $2v_\ell(M_{j, p})$
for the primes under consideration with $\ell \neq p$,
where $v_\ell(\ell) = 1$.
Because $M_{j, p}$ is independent of $\ell$,
\cite{alpoge} can now use
\[
	\sum_\ell v_\ell(M_{j, p})\log\ell
	= \log\verts{M_{j, p}}
\]
to sum the bounds over $\ell$.
Repeating the construction with a second auxiliary
prime accounts for the contribution at $\ell = p$.
The bounds for $D$ and $\log\verts{M_{j, p}}$,
summed over the character orbits and Tate twists,
then give the polynomial contribution to
Equation~\ref{eq:plus-bound}.

The remaining character components require separate
arguments.
For certain components with $j \geq 2$,
\cite{alpoge} uses automorphic forms on
$\GSp_4(\A_\Q)$ and introduces an auxiliary character
whose conductor is a power of $2$ depending on $\ell$.
A generalized Bernoulli number that is an $\ell$-adic
unit makes the additional Selmer contribution vanish.
Other components at the excluded primes are treated
by descent through cyclotomic extensions.
There is also a trivial-character case in which the
Selmer group vanishes.
For $j = 1$ at the excluded primes, the argument uses
unitary groups attached to Hermitian spaces over
$\Q(i)/\Q$ or the coarser bounds for second Galois
cohomology, according to the conductor.

These arguments leave the contribution $B_{\exc}$
in Equation~\ref{eq:plus-bound}.
For Proposition~\ref{input:cohomological-window},
the constant $C$ in that equation is fixed throughout
the chosen interval, while the conductor $N_E$
and cutoff $h'$ may vary.

Equation~\ref{eq:plus-bound} leaves the contribution
$B_{\exc}$ from exceptional cyclotomic layers, while
Equation~\ref{eq:cohomology-three-parts} also includes
$B_2$ from the prime $2$.
For these contributions, the bounds will depend on the
location of the interval $[Y, Y^2]$, not just on how
large $Y$ is.
This is why \cite{alpoge} retains the freedom to choose
$Y$ in Proposition~\ref{input:cohomological-window}.

\begin{samepage}
	\subsection{Choosing intervals for the exceptional Tate twists}
	To bound the contributions from the exceptional cyclotomic
	layers and from $\ell = 2$,
	\cite{alpoge} studies how the
	lengths $s_\ell(E, j)$ vary through cyclotomic towers.
	\par
\end{samepage}

The variation through a tower brings the argument
in \cite{alpoge} back to the
problem that originally motivated Iwasawa theory,
namely the growth of class groups as the field runs up a tower.
Iwasawa~\cite{iwasawa1959} studied that growth by treating
inverse limits of class groups as modules with a continuous
Galois action.
For abelian fields, Ferrero--Washington~\cite{ferrero-washington}
proved that the Iwasawa $\mu$-invariant vanishes.
In the eventual formula for the $\ell$-adic valuation of the
class number, $\mu$ is the coefficient of $\ell^\nu$ at the
layer of degree $\ell^\nu$ over the base field.
The argument in \cite{alpoge} uses this vanishing to estimate
the lengths $s_\ell(E, j)$, keeping track of the dependence
on the base field as the auxiliary primes and the cyclotomic
layers vary.

To identify the indices $j$ that require a coarser bound
for $s_\ell(E, j)$, \cite{alpoge} uses the following
estimate along cyclotomic towers.
Let $L_0$ be an abelian number field containing the
$\ell$-th roots of unity, and also $i$ if $\ell = 2$.
Let $\mu_{\ell^\infty}$ denote the roots of unity of
$\ell$-power order, and write $L_\nu$ for the layer of
$L_0(\mu_{\ell^\infty})/L_0$ with
$[L_\nu : L_0] = \ell^\nu$.
There are a positive integer $R$, at most $R$ elements $s_i$
in an extension of $\Q_\ell$, and constants $j_0, c_0$ such
that, for every $B \in \Znn$, if
$\verts{s_i - j}_\ell \geq \ell^{-B}$ for every $i$, then
\[
	s_\ell(L_\nu, j)
	\leq R\paren{\max(\nu, j_0) + c_0 + B}.
\]
The values $s_i$ are the finitely many $\ell$-adic parameters
that the integer $j$ has to avoid for this estimate to apply.
The number $B$ sets the lower bound $\ell^{-B}$ on the
distances from these parameters.
For $\ell = 2$, the base field in \cite{alpoge} is
$L_0 = A_\psi(i, \sqrt{-q}, \sqrt{-d})$.
For this base field, \cite{alpoge} bounds
$s_2(E(\psi, a, q, d), j)$ by
$1 + s_2(L_0(\zeta_{2^{a + 2}}), j)$.
The field $L_0(\zeta_{2^{a + 2}})$ is a layer $L_\nu$ with
$\nu \leq a + 2$.
For each exceptional odd prime $\ell$, \cite{alpoge}
applies the bound for $s_\ell(L_\nu, j)$ with
$L_0 = \Q(\zeta_{\ell N_\psi})$ and the fixed layer
$\nu = \lfloor\log_\ell R\rfloor + 3$.
The number $R$ is independent of the layer $\nu$.
For $\ell = 2$, \cite{alpoge} also obtains a choice of $R$
independent of $q$ and $d$, using the congruences imposed on
these primes in Section~\ref{subsec:cohomology-fields}.

Although the parameters $s_i$ are $\ell$-adic, the indices $j$
of the Tate twists are ordinary integers. A bounded interval
of integers can therefore contain only a few indices $j$
that are very close to some $s_i$ in the $\ell$-adic metric.
To see why, fix $Z \geq 1$.
For a fixed $s_i$, the condition
$\verts{s_i - j}_\ell
< \ell^{-\lfloor\log_\ell Z\rfloor}$
can hold for at most one integer $1 \leq j \leq Z$.
Indeed, if two distinct integers satisfy the condition,
then the ultrametric inequality forces their difference
to have $\ell$-adic valuation greater than
$\lfloor\log_\ell Z\rfloor$.
This is impossible for a nonzero integer of ordinary
absolute value at most $Z$.
Thus there are at most $R$ exceptional indices $j$ between
$1$ and $Z$.

At the exceptional indices, \cite{alpoge} has a much coarser
bound for $s_\ell(E, j)$, which suffices only when $j$ is
small relative to $x$. It therefore chooses the interval
of values of $x$ so that every exceptional index in the
range of Proposition~\ref{input:cohomological-window} lies
below a small fixed power of $x$.
When $x \leq X$, every Tate twist included in
$\calv(E, \lfloor x^{401}\rfloor)$ has index $j < X^{401}$.
The exceptional indices in this finite range determine
the choice of interval, using the following elementary
observation.
Let $0 < \eta \leq C_0$, let $R \in \Znn$, and let
$\cale \subseteq \N$ have cardinality at most $R$.
Set $J := 2^{R + 2}(C_0/\eta)^R$.

\begin{lemma}
\label{lem:weight-window}
	For every $X > 1$, there is $Y \geq X^{1/J}$
	with $Y^2 \leq X$ such that, for every
	$x \in [Y, Y^2]$ and $j \in \cale$,
	\[
		j \leq x^{C_0} \quad\Longrightarrow\quad
		j \leq x^\eta.
	\]
\end{lemma}

\begin{proof}
	Let $L := \log X$.
	For $0 \leq i \leq R$, set
	$u_i := (L/2)(\eta/(2C_0))^i$.
	The $R + 1$ intervals $(\eta u_i, 2C_0 u_i]$
	are pairwise disjoint, since $2C_0u_{i + 1} = \eta u_i$
	for $0 \leq i < R$.
	At least one of these intervals contains no point
	$\log j$ with $j \in \cale$.
	Choose such an $i$ and set $Y := e^{u_i}$.
	Since $u_i \leq L/2$ and
	\[
		u_i \geq \frac{L}{2^{R + 1}(C_0/\eta)^R}
		\geq L/J,
	\]
	the required bounds on $Y$ hold.
	If $x \in [Y, Y^2]$ and $x^\eta < j \leq x^{C_0}$,
	then $\eta u_i < \log j \leq 2C_0 u_i$,
	contrary to the choice of $i$.
\end{proof}

For the exceptional indices $j \leq x^\eta$,
\cite{alpoge} bounds second Galois cohomology with
coefficients in $\Z_\ell(j + 1)$ for the layers $L_\nu$
used for $\ell = 2$ and the exceptional odd primes.
These layers are totally complex and contain the
$\ell$-th roots of unity, or the fourth roots of unity
when $\ell = 2$.
For such a layer $L$, let $S_\ell$ be its places above
$\ell$ and $\Delta_L$ its discriminant.

The argument passes through bounds for torsion in the
homology of the groups $\GL_N(\calo_L)$.
Soul\'e~\cite{soule2003} used this approach to bound
torsion in the algebraic $K$-groups of rings of integers;
Bayer-Fluckiger, Emery, and
Houriet~\cite{bayer-fluckiger-emery-houriet2015}
subsequently improved the bounds.
The estimate established in \cite{alpoge}, with a
fixed constant $C_K$, is
\[
	\log\#H^2(G_{L, S_\ell}, \Z_\ell(j + 1))
	\leq \exp\paren{(2j[L : \Q])^{C_K}
	\log(2\verts{\Delta_L})}.
\]
The restriction $j \leq x^\eta$ is useful here because $j$
occurs in the exponent. With $\eta$ sufficiently small,
\cite{alpoge} can keep the sum of these coarse bounds within
the estimate sought in
Proposition~\ref{input:cohomological-window}.
For indices $j$ outside the exceptional set, the distances
from the parameters $s_i$ allow the bound for
$s_\ell(L_\nu, j)$ that is linear in $B$, with $B$
logarithmic in the upper bound $X^{401}$ for the indices
of the Tate twists.
Consequently, for the cutoff $h' = \lfloor x^{401}\rfloor$,
the contribution $B_2$ at $\ell = 2$ and the contribution
$B_{\exc}$ from exceptional cyclotomic layers satisfy
the following bounds for every $x$ in the chosen
interval $[Y, Y^2]$:
\[
	B_2 \leq \exp(x^{4\varepsilon/5})
	\qquad\text{and}\qquad
	B_{\exc} \leq \exp(x^{4\varepsilon/5}).
\]

The bounds for $H^2(G_{L, S_\ell}, \Z_\ell(j + 1))$
also relate to special values of zeta functions.
\begin{remark}
	Soul\'e~\cite[\S5.4]{soule2003} discussed
	the connection between bounds for these second
	cohomology groups and lower bounds for higher
	regulators through Lichtenbaum's formula.
	This gives another interpretation of the
	cohomological quantities bounded in this section.
\end{remark}

\subsection{Completing the bound for the orders of
Galois cohomology groups}

To recover Proposition~\ref{input:cohomological-window},
\cite{alpoge} combines the bounds for $B_-$, $B_+$, and $B_2$.
For the application in \cite{alpoge}, take
$E := E(\psi, a(x), q, d)$ and $h' := \lfloor x^{401}\rfloor$.
Since $N_E \leq 2^{a(x) + 2}N_\psi qd$,
the bounds on $a(x)$, $q$, $d$, and $h'$ imply
$\log(N_E h') \leq 2x^{\varepsilon/4}$
for sufficiently large $x$ in the selected interval.
Since $[E : \Q] \leq \varphi(N_E) \leq N_E$, with
$\varphi$ denoting Euler's totient function, the right
side of Equation~\ref{eq:minus-bound} is at most
$C_1\exp(8x^{\varepsilon/4})$ for a fixed $C_1$.
Combining this estimate with
Equations~\eqref{eq:cohomology-three-parts}
and~\eqref{eq:plus-bound} gives
\begin{align*}
	\calv(E, h')
	& \leq \exp(x^{4\varepsilon/5})\log 2
	+ C_1\exp(8x^{\varepsilon/4}) + (N_E h')^C
	+ C\exp(x^{4\varepsilon/5}) \\
	& \leq \exp(x^{4\varepsilon/5})\log 2
	+ C_1\exp(8x^{\varepsilon/4}) + \exp(2Cx^{\varepsilon/4})
	+ C\exp(x^{4\varepsilon/5}).
\end{align*}
Each exponent is $o(x^\varepsilon)$.
For fixed $C, C_1, \varepsilon > 0$ and sufficiently large $x$,
the sum is therefore at most
$\exp(\tfrac{1}{2} x^\varepsilon)$.
This is Equation~\ref{eq:cohomological-window} in
Proposition~\ref{input:cohomological-window}.

The bound for $\calv(E, h')$ controls the contribution of
locally trivial extension classes to the denominators
introduced by projection onto Hecke eigenspaces.
Together with the bounds for the other indices between
integral lattices of automorphic forms, it bounds $\ol L$
in Equation~\ref{eq:arithmetic-error} and keeps the loss
caused by denominators within the error allowed in
Equation~\ref{eq:theta-bracket}.
The remaining choice of parameters, including the number
of theta lifts, is made in Section~\ref{sec:numerical}.
With those choices, \cite{alpoge} obtains a bound for
$\calg_\psi(x)$ with exponent as close to $1/2$ as required.


\section{Choosing the parameters to obtain GRH}
\label{sec:numerical}

The bound for $\calv(E, h')$ in
Proposition~\ref{input:cohomological-window} completes the
estimates for denominators needed in
Equation~\ref{eq:theta-bracket}.
That equation bounds $\cala_{\tot} - \calm_{\tot}$ using
automorphic periods and integral lattices of automorphic
forms, while the character expansion in
Section~\ref{sec:fourier} relates this difference to
$\calg_\psi(x)$.
It remains to choose the parameters so that the resulting
upper bound for $\calg_\psi(x)$ has exponent arbitrarily
close to $1/2$, as required in
Proposition~\ref{prop:prime-power-bound}.

Increasing the number $m$ of theta lifts has two competing
effects on the bound. After division by the coefficient of
$\calg_\psi(x)$, two of the terms have sizes $x/m$ and $m$,
up to fixed powers of $x^\varepsilon$.
Increasing $m$ decreases $x/m$ and increases $m$.
Taking $m$ close to $\sqrt{x}$ keeps both terms close to
$\sqrt{x}$, which explains the exponent $1/2$.
The remaining terms depend on the dimension of the initial
Hermitian space and the sizes of the selected sets of complex
places of $E$. In \cite{alpoge}, those parameters are chosen
together with $m$ to bound every remaining term by $x^{1/2}$
times a fixed power of $x^\varepsilon$.

\subsection{The number of theta lifts and the size of the error}
\label{subsec:numerical-inequality}

Recall the bound in Equation~\ref{eq:theta-bracket}.
With $H$, $T$, and $T_2$ as in
Section~\ref{subsec:period-bound}, put
$n = |H|$, $t = |T|$, and $v_2 = |T_2|$,
while $m$ is the number of theta lifts.
The number $b$ is the scale of the integers $w_{j, \rho}$
for the complex places $\rho \in T_2$, as in
Section~\ref{sec:fourier}; these integers specify blocks
of parameters of the real unitary representations.
The parameter $k = \dim_E X_0$ is the dimension of the initial
Hermitian space, and $a$ bounds the positive parameters
$a_t$ indexed by the places in $T$.
The estimates in \cite{alpoge} allow multiplicative factors
that are fixed powers of $x^\varepsilon$, so the parameters
are chosen within ranges. The elementary consequence of
those ranges is given in Lemma~\ref{lem:numerical-balance}.
The simultaneous choices in \cite{alpoge} are recorded in
Proposition~\ref{input:uniform-parameters}.

Fix $x \geq 3$, $\varepsilon > 0$, and $C \geq 0$.
Suppose $n, t, v_2, m$ are positive integers,
$b, k \in \R_{>0}$, and $a \in \R_{\geq 0}$ such that
\begin{align*}
	&a \leq 2xb, \\
	\frac{n}{2}x^{-\varepsilon/8} \leq &\, t, \\
	nx^{-\varepsilon} \leq &\, v_2 \leq n, \\
	x^{1/2 - \varepsilon} \leq &\, m
	\leq x^{1/2 + \varepsilon/2}, \\
	xm \leq &\, k \leq n^2x^{1/2 - \varepsilon}.
\end{align*}
Write
\[
	B := ta\paren{1 + \frac{m^2}{k}}
	+ m\paren{2nmbx^\varepsilon
	+ \frac{v_2kb x^{2\varepsilon}}{n^2}}
\]
for the expression in brackets in
Equation~\ref{eq:theta-bracket}.
The calculation in Section~\ref{sec:fourier} leads to a
coefficient proportional to $tmbv_2/n$ for $\calg_\psi(x)$.
Dividing by this coefficient turns the bound for
$\cala_{\tot} - \calm_{\tot}$ into a bound for
$\calg_\psi(x)$.
In Lemma~\ref{lem:numerical-balance}, $Z$ represents
$\calg_\psi(x)$ after subtracting a bound for the terms
from additional characters retained by the averaging
over $H_0$ in Section~\ref{sec:fourier}.

\begin{lemma}
\label{lem:numerical-balance}
	Assume the parameter bounds in
	Section~\ref{subsec:numerical-inequality}.
	If $Z \in \R$ satisfies
	\begin{equation}
	\label{eq:scalar-balance}
		\frac{tmbv_2}{2n}
		\paren{Z - 4x^{1/2 + \varepsilon}}
		\leq x^{C\varepsilon}B + \frac{2tmb}{x},
	\end{equation}
	then $Z \leq 26x^{1/2 + (C + 21/8)\varepsilon}$.
	In particular, if $26 \leq x^{3\varepsilon/8}$,
	then $Z \leq x^{1/2 + (C + 3)\varepsilon}$.
\end{lemma}

\begin{proof}
	It is convenient to divide first by $Q := tmb$
	and to write $d := v_2/n$.
	The effect of increasing $m$ is visible in the summand $ta/Q$:
	\[
		\frac{ta}{Q} = \frac{a}{mb} \leq \frac{2x}{m}
		\leq 2x^{1/2 + \varepsilon}.
	\]
	The summand $ta(m^2/k)/Q$ stays bounded because $k \geq xm$:
	\[
		\frac{ta(m^2/k)}{Q} = \frac{am}{bk}
		\leq \frac{2xm}{k} \leq 2.
	\]
	The summand $2nm^2b x^\varepsilon/Q$ also involves the
	ratio $t/n = |T|/|H|$.
	The lower bound on $t/n$ ensures that
	\[
		\frac{2nm^2b x^\varepsilon}{Q}
		= \frac{2nm x^\varepsilon}{t}
		\leq 4m x^{9\varepsilon/8}
		\leq 4x^{1/2 + 13\varepsilon/8}.
	\]
	For the last term of $B/Q$, the upper bound on $k$ is needed
	as well:
	\[
		\frac{mv_2kb x^{2\varepsilon}/n^2}{Q}
		= \frac{v_2k x^{2\varepsilon}}{n^2t}
		\leq \frac{2k}{n^2}x^{17\varepsilon/8}
		\leq 2x^{1/2 + 9\varepsilon/8}.
	\]
	Since $x \geq 1$, the sum of the four terms is bounded by
	\[
		\frac{B}{Q} \leq 10x^{1/2 + 13\varepsilon/8}.
	\]
	Dividing Equation~\ref{eq:scalar-balance} by $Q/2 > 0$
	and using the bound for $B/Q$ gives
	\[
		d\paren{Z - 4x^{1/2 + \varepsilon}}
		\leq 20x^{1/2 + (C + 13/8)\varepsilon}
		+ \frac{4}{x}
		\leq 22x^{1/2 + (C + 13/8)\varepsilon}.
	\]
	The last inequality uses $x \geq 3$ and
	$x^{1/2 + (C + 13/8)\varepsilon} \geq 1$.
	Since $d \geq x^{-\varepsilon} > 0$, it follows that
	\[
		Z \leq 4x^{1/2 + \varepsilon}
		+ 22x^{1/2 + (C + 21/8)\varepsilon}
		\leq 26x^{1/2 + (C + 21/8)\varepsilon}.
	\]
	If $26 \leq x^{3\varepsilon/8}$,
	the factor $26$ is absorbed by $x^{3\varepsilon/8}$.
\end{proof}

\begin{remark}
\label{rem:numerical-parameters}
	Notice how the parameter bounds in
	Lemma~\ref{lem:numerical-balance} enter its proof.
	The bounds on the number $m$ of theta lifts keep the terms
	$x/m$ and $m$ close to $\sqrt{x}$.
	The bounds on $k = \dim_E X_0$ control the two terms
	involving $k$ in $B/Q$.
	The lower bounds on $t/n$ and $v_2/n$ ensure that division by
	the coefficient of $Z$ introduces at most a fixed power of
	$x^\varepsilon$. To satisfy these conditions simultaneously,
	\cite{alpoge} chooses the Hermitian spaces, highest weights,
	and selected complex places of $E$ together.
\end{remark}

\subsection{Obtaining the bound for
\texorpdfstring{$\calg_\psi$}{G psi}}

It remains to realize the ranges in
Lemma~\ref{lem:numerical-balance} by choices of number fields,
highest weights, and selected complex places in \cite{alpoge}.
The choices must work throughout arbitrarily large intervals
$[Y, Y^{3/2}]$, since the argument about zeros in
Section~\ref{sec:analytic} needs a bound for
$\calg_\psi(x)$ at every point of such an interval.

Before applying Lemma~\ref{lem:numerical-balance},
\cite{alpoge} bounds the terms in the expansion of
$\cala_{\tot} - \calm_{\tot}$ from characters retained
by the averaging over $H_0$ in Section~\ref{sec:fourier}
but not used in $\calg_\psi$.
For the choices in \cite{alpoge}, the sum of the absolute
values of these additional contributions is at most
$4r x^{1/2 + \varepsilon}$, where $r$ is the order of $\psi$.
The following proposition records the uniform choices in
\cite{alpoge}, with the term $4r x^{1/2 + \varepsilon}$
subtracted in the definition of $Z$.

\begin{proposition}
\label{input:uniform-parameters}
	Let $\psi$ be a primitive Dirichlet character of order $r$.
	There is $C \geq 0$ such that, for every sufficiently small
	$\varepsilon > 0$, there are arbitrarily large $Y \geq 3$
	for which the hypotheses of Lemma~\ref{lem:numerical-balance}
	can be satisfied at every $x \in [Y, Y^{3/2}]$ with this
	$C$ and
	\[
		Z = \calg_\psi(x) - 4r x^{1/2 + \varepsilon}.
	\]
\end{proposition}

The constant $C$ in Proposition~\ref{input:uniform-parameters}
accounts for the errors in the estimates for
period values and in the comparisons between integral lattices
of automorphic forms.
It is fixed before $\varepsilon$ is chosen; the remaining
parameters may depend on $x$.
This order of choices allows the exponent in
Lemma~\ref{lem:numerical-balance} to approach $1/2$.

\begin{proof}[Proof of Proposition~\ref{prop:prime-power-bound}]
	Fix $\psi$, $\eta > 0$, and $A \geq 2$.
	Let $r$ be the order of $\psi$, and choose $C$ as in
	Proposition~\ref{input:uniform-parameters}.
	Choose $\varepsilon > 0$ small enough that the proposition
	applies and $(C + 4)\varepsilon \leq \eta$.
	Since Proposition~\ref{input:uniform-parameters} permits
	arbitrarily large $Y$, choose one with
	\[
		Y \geq \max\set{
			A, 3, 26^{8/(3\varepsilon)},
			(1 + 4r)^{1/\varepsilon}}.
	\]
	For each $x \in [Y, Y^{3/2}]$, choose the parameters in
	Proposition~\ref{input:uniform-parameters} with the same $C$.
	The choice of $Y$ ensures that
	$26 \leq x^{3\varepsilon/8}$, so
	Lemma~\ref{lem:numerical-balance} gives
	\[
		\calg_\psi(x)
		\leq x^{1/2 + (C + 3)\varepsilon}
		+ 4r x^{1/2 + \varepsilon}.
	\]
	Since $C + 3 \geq 1$ and
	$1 + 4r \leq x^\varepsilon$, it follows that
	\[
		\calg_\psi(x) \leq (1 + 4r)
		x^{1/2 + (C + 3)\varepsilon}
		\leq x^{1/2 + (C + 4)\varepsilon}
		\leq x^{1/2 + \eta}.
	\]
	This holds throughout the chosen interval, with $Y \geq A$.
\end{proof}

With the interval bound of
Proposition~\ref{prop:prime-power-bound} in place,
\cite{alpoge} applies Proposition~\ref{prop:final-reduction}
to exclude zeros of the Dirichlet $L$-functions to the right
of the critical line. The functional equation then excludes
zeros in $0 < \Re(s) < 1/2$, completing the proposed
argument for Conjecture~\ref{conj:grh}.


\bibliographystyle{alpha}
\bibliography{GRH}

@preamble{"\providecommand{\noopsort}[1]{}"}

@misc{alpoge,
	author = {Alp{\"o}ge, Levent},
	title = {{{[Announcement concerning the Riemann hypothesis]}}},
	year = {2026},
	howpublished = {\url{https://alpo.ge/remark.pdf}},
	note = {Announcement of an argument developed with Claude.
		The Lean formalization is available in fourteen archive
		parts, to be concatenated in the indicated order:
		\href{https://alpo.ge/lean.tar.gz.part01}{part01},
		\href{https://alpo.ge/lean.tar.gz.part02}{part02},
		\href{https://alpo.ge/lean.tar.gz.part03}{part03},
		\href{https://alpo.ge/lean.tar.gz.part04}{part04},
		\href{https://alpo.ge/lean.tar.gz.part05}{part05},
		\href{https://alpo.ge/lean.tar.gz.part06}{part06},
		\href{https://alpo.ge/lean.tar.gz.part07}{part07},
		\href{https://alpo.ge/lean.tar.gz.part08}{part08},
		\href{https://alpo.ge/lean.tar.gz.part09}{part09},
		\href{https://alpo.ge/lean.tar.gz.part10}{part10},
		\href{https://alpo.ge/lean.tar.gz.part11}{part11},
		\href{https://alpo.ge/lean.tar.gz.part12}{part12},
		\href{https://alpo.ge/lean.tar.gz.part13}{part13},
		\href{https://alpo.ge/lean.tar.gz.part14}{part14}.
		Accessed November 20, 2026}
}

@article{bost,
	author = {Bost, Jean-Beno{\^i}t},
	title = {{Algebraic leaves of algebraic foliations
		over number fields}},
	journal = {Publ. Math. Inst. Hautes {\'E}tudes Sci.},
	volume = {93},
	year = {2001},
	pages = {161--221}
}

@article{ferrero-washington,
	author = {Ferrero, Bruce and Washington, Lawrence C.},
	title = {{The {Iwasawa} invariant $\mu_p$ vanishes
		for abelian number fields}},
	journal = {Ann. of Math. (2)},
	volume = {109},
	number = {2},
	year = {1979},
	pages = {377--395}
}

@misc{harris2026,
	author = {Harris, Michael},
	title = {{Now all mathematicians can be {Mechanical Turks}}},
	year = {2026},
	howpublished = {Silicon Reckoner, October 8},
	note = {\fullurl{https://siliconreckoner.substack.com/p/}
		{now-all-mathematicians-can-be-mechanical}}
}

@article{riemann1859,
	author = {Riemann, Bernhard},
	title = {{Ueber die Anzahl der Primzahlen unter einer
		gegebenen Gr{\"o}sse}},
	journal = {Monatsber. K{\"o}nigl. Preuss. Akad. Wiss.
		Berlin},
	year = {1859},
	pages = {671--680}
}

@book{piltz1884,
	author = {Piltz, Adolf},
	title = {{{\"U}ber die H{\"a}ufigkeit der Primzahlen
		in arithmetischen Progressionen und {\"u}ber
		verwandte Gesetze}},
	publisher = {A. Neuenhahn},
	address = {Jena},
	year = {1884},
	note = {Habilitationsschrift, Universit{\"a}t Jena}
}

@article{dirichlet1837,
	author = {Dirichlet, Peter Gustav Lejeune},
	title = {{Beweis des Satzes, da{\ss} jede unbegrenzte
		arithmetische Progression, deren erstes Glied und
		Differenz ganze Zahlen ohne gemeinschaftlichen Factor
		sind, unendlich viele Primzahlen enth{\"a}lt}},
	journal = {Abh. K{\"o}nigl. Preuss. Akad. Wiss. Berlin},
	year = {1837},
	pages = {45--71}
}

@article{benedetto-fickus2003,
	author = {Benedetto, John J. and Fickus, Matthew},
	title = {{Finite normalized tight frames}},
	journal = {Adv. Comput. Math.},
	volume = {18},
	number = {2--4},
	year = {2003},
	pages = {357--385}
}

@misc{harris-gift2026,
	author = {Harris, Michael},
	title = {{Mathematics as gift economy}},
	year = {2026},
	howpublished = {Silicon Reckoner, November 20},
	note = {\fullurl{https://siliconreckoner.substack.com/p/}
		{mathematics-as-gift-economy}}
}

@misc{masullo2026,
	author = {Masullo, Alessandro Maria},
	title = {{The Music of the Primes}},
	year = {2026},
	howpublished = {\fullurl
		{https://math216.wordpress.com/wp-content/}
		{uploads/2026/11/the-music-of-the-primes.pdf}},
	note = {Draft released November 20, 2026.
		Announced by Ravi Vakil on November 20, 2026,
		on the Math 216 course website:
		\fullurl
		{https://math216.wordpress.com/2026/11/20/}
		{hurried-announcement-alessandro-masullo-grh/}}
}

@article{hadamard1896,
	author = {Hadamard, Jacques},
	title = {{Sur la distribution des z\'eros de la fonction
		$\zeta(s)$ et ses cons\'equences arithm\'etiques}},
	journal = {Bulletin de la Soci\'et\'e Math\'ematique de France},
	volume = {24},
	year = {1896},
	pages = {199--220}
}

@article{landau1905,
	author = {Landau, Edmund},
	title = {{\"Uber einen {Satz} von {Tschebyschef}}},
	journal = {Math. Ann.},
	volume = {61},
	year = {1905},
	pages = {527--550}
}

@article{guinand1948,
	author = {Guinand, A. P.},
	title = {{A summation formula in the theory of prime numbers}},
	journal = {Proc. London Math. Soc. (2)},
	series = {2},
	volume = {50},
	year = {1948},
	pages = {107--119}
}

@article{turan1949,
	author = {Tur\'an, P\'al},
	title = {{On a new method in the analysis with applications}},
	journal = {\v{C}asopis pro p\v{e}stov\'an\'i matematiky
		a fysiky},
	volume = {74},
	number = {2},
	year = {1949},
	pages = {123--131}
}

@article{turan1950,
	author = {Tur\'an, Paul},
	title = {{On the remainder-term of the prime-number
		formula, {I}}},
	journal = {Acta Math. Acad. Sci. Hungar.},
	volume = {1},
	year = {1950},
	pages = {48--63}
}

@article{weil1952,
	author = {Weil, Andr\'e},
	title = {{Sur les ``formules explicites'' de la th\'eorie
		des nombres premiers}},
	journal = {Communications du S\'eminaire Math\'ematique
		de l'Universit\'e de Lund},
	year = {1952},
	pages = {252--265},
	note = {Tome suppl\'ementaire}
}

@article{stepanov1969,
	author = {Stepanov, S. A.},
	title = {{On the number of points of a hyperelliptic curve
		over a finite prime field}},
	journal = {Math. USSR-Izv.},
	volume = {3},
	number = {5},
	year = {1969},
	pages = {1103--1114}
}

@article{weil1972,
	author = {Weil, Andr\'e},
	title = {{Sur les formules explicites de th\'eorie
		des nombres}},
	journal = {Math. USSR-Izv.},
	volume = {6},
	number = {1},
	year = {1972},
	pages = {1--17}
}

@article{schmidt1973,
	author = {Schmidt, Wolfgang M.},
	title = {{Zur {Methode} von {Stepanov}}},
	journal = {Acta Arith.},
	volume = {24},
	number = {4},
	year = {1973},
	pages = {347--367}
}

@article{anderson1982,
	author = {Anderson, Greg W.},
	title = {{Logarithmic derivatives of {Dirichlet} {$L$}-functions
		and the periods of abelian varieties}},
	journal = {Compos. Math.},
	volume = {45},
	number = {3},
	pages = {315--332},
	year = {1982}
}

@article{chowla-selberg1949,
	author = {Chowla, Sarvadaman and Selberg, Atle},
	title = {{On {Epstein}'s zeta function. {I}}},
	journal = {Proc. Natl. Acad. Sci. USA},
	volume = {35},
	number = {7},
	pages = {371--374},
	year = {1949}
}

@incollection{gan-gross-prasad2012,
	author = {Gan, Wee Teck and Gross, Benedict H.
		and Prasad, Dipendra},
	title = {{Symplectic local root numbers, central critical
		{$L$}-values, and restriction problems in the
		representation theory of classical groups}},
	booktitle = {Sur les conjectures de {Gross} et {Prasad}. {I}},
	series = {Ast{\'e}risque},
	number = {346},
	pages = {1--109},
	publisher = {Soci{\'e}t{\'e} Math{\'e}matique de France},
	address = {Paris},
	year = {2012}
}

@article{gan-qiu-takeda2014,
	author = {Gan, Wee Teck and Qiu, Yannan and Takeda, Shuichiro},
	title = {{The regularized {Siegel--Weil} formula
		(the second term identity) and the {Rallis}
		inner product formula}},
	journal = {Invent. Math.},
	volume = {198},
	number = {3},
	pages = {739--831},
	year = {2014}
}

@article{grayson1984,
	author = {Grayson, Daniel R.},
	title = {{Reduction theory using semistability}},
	journal = {Comment. Math. Helv.},
	volume = {59},
	number = {4},
	pages = {600--634},
	year = {1984}
}

@article{harder-narasimhan1975,
	author = {Harder, G{\"u}nter
		and Narasimhan, Mudumbai Seshachalu},
	title = {{On the cohomology groups of moduli spaces
		of vector bundles on curves}},
	journal = {Math. Ann.},
	volume = {212},
	number = {3},
	pages = {215--248},
	year = {1975}
}

@incollection{howe1979,
	author = {Howe, Roger},
	title = {{{$\theta$}-series and invariant theory}},
	booktitle = {Automorphic Forms, Representations
		and {$L$}-Functions, Part 1},
	editor = {Borel, Armand and Casselman, William},
	series = {Proceedings of Symposia in Pure Mathematics},
	volume = {33},
	pages = {275--285},
	publisher = {American Mathematical Society},
	address = {Providence, RI},
	year = {1979}
}

@incollection{kudla1984,
	author = {Kudla, Stephen S.},
	title = {{Seesaw dual reductive pairs}},
	booktitle = {Automorphic Forms of Several Variables
		({Katata}, 1983)},
	editor = {Satake, Ichir{\^o} and Morita, Yasuo},
	series = {Progress in Mathematics},
	volume = {46},
	pages = {244--268},
	publisher = {Birkh{\"a}user},
	address = {Boston, MA},
	year = {1984}
}

@book{rallis1987,
	author = {Rallis, Stephen},
	title = {{{$L$}-Functions and the Oscillator Representation}},
	series = {Lecture Notes in Mathematics},
	volume = {1245},
	publisher = {Springer-Verlag},
	address = {Berlin},
	year = {1987}
}

@article{siegel1935,
	author = {Siegel, Carl Ludwig},
	title = {{{\"U}ber die analytische Theorie
		der quadratischen Formen}},
	journal = {Ann. of Math. (2)},
	series = {2},
	volume = {36},
	number = {3},
	pages = {527--606},
	year = {1935}
}

@article{stuhler1976,
	author = {Stuhler, Ulrich},
	title = {{Eine Bemerkung zur Reduktionstheorie
		quadratischer Formen}},
	journal = {Arch. Math. (Basel)},
	volume = {27},
	number = {6},
	pages = {604--610},
	year = {1976}
}

@article{weil1964,
	author = {Weil, Andr{\'e}},
	title = {{Sur certains groupes d'op{\'e}rateurs unitaires}},
	journal = {Acta Math.},
	volume = {111},
	pages = {143--211},
	year = {1964}
}

@book{weyl1946,
	author = {Weyl, Hermann},
	title = {{The Classical Groups:
		Their Invariants and Representations}},
	series = {Princeton Mathematical Series},
	volume = {1},
	edition = {Second},
	publisher = {Princeton University Press},
	address = {Princeton, NJ},
	year = {1946},
	note = {First published in 1939}
}

@article{hida1981,
	author = {Hida, Haruzo},
	title = {{Congruences of cusp forms and special values
		of their zeta functions}},
	journal = {Invent. Math.},
	volume = {63},
	number = {2},
	year = {1981},
	pages = {225--261}
}

@book{poitou1967,
	editor = {Poitou, Georges},
	title = {{Cohomologie galoisienne des modules finis}},
	series = {Travaux et Recherches Math{\'e}matiques},
	number = {13},
	note = {S{\'e}minaire de l'Institut de math{\'e}matiques
		de Lille, 1962--1963},
	publisher = {Dunod},
	address = {Paris},
	year = {1967}
}

@inproceedings{tate1963,
	author = {Tate, John},
	title = {{Duality theorems in {Galois} cohomology
		over number fields}},
	booktitle = {Proceedings of the International Congress
		of Mathematicians (Stockholm, 1962)},
	publisher = {Institut Mittag-Leffler},
	address = {Djursholm},
	year = {1963},
	pages = {288--295}
}

@incollection{lichtenbaum1973,
	author = {Lichtenbaum, Stephen},
	title = {{Values of zeta-functions, {\'e}tale cohomology,
		and algebraic {$K$}-theory}},
	booktitle = {Algebraic {$K$}-Theory, {II}:
		``Classical'' Algebraic {$K$}-Theory,
		and Connections with Arithmetic},
	editor = {Bass, Hyman},
	series = {Lecture Notes in Mathematics},
	volume = {342},
	publisher = {Springer},
	address = {Berlin},
	year = {1973},
	pages = {489--501}
}

@misc{radchenko-wheeler-II,
	key = {Stark units},
	title = {{Stark units for real quadratic fields and
		reciprocity laws}},
	month = {4~October},
	year = {2026},
	note = {Available at
		\url{https://www.danrad.net/papers/stark-reciprocity.pdf}}
}

@article{stickelberger1890,
	author = {Stickelberger, Ludwig},
	title = {{Ueber eine Verallgemeinerung der Kreistheilung}},
	journal = {Math. Ann.},
	volume = {37},
	number = {3},
	year = {1890},
	pages = {321--367}
}

@incollection{mazur1989,
	author = {Mazur, Barry},
	title = {{Deforming {Galois} representations}},
	booktitle = {Galois Groups over {$\mathbf{Q}$}},
	editor = {Ihara, Yasutaka and Ribet, Kenneth A.
		and Serre, Jean-Pierre},
	series = {Mathematical Sciences Research Institute
		Publications},
	volume = {16},
	publisher = {Springer},
	address = {New York},
	year = {1989},
	pages = {385--437}
}

@article{wiles1995,
	author = {Wiles, Andrew},
	title = {{Modular elliptic curves and {Fermat}'s
		last theorem}},
	journal = {Ann. of Math. (2)},
	volume = {141},
	number = {3},
	year = {1995},
	pages = {443--551}
}

@article{taylor-wiles1995,
	author = {Taylor, Richard and Wiles, Andrew},
	title = {{Ring-theoretic properties of certain
		{Hecke} algebras}},
	journal = {Ann. of Math. (2)},
	volume = {141},
	number = {3},
	year = {1995},
	pages = {553--572}
}

@article{clozel-harris-taylor2008,
	author = {Clozel, Laurent and Harris, Michael
		and Taylor, Richard},
	title = {{Automorphy for some {$l$}-adic lifts of
		automorphic mod {$l$} {Galois} representations}},
	journal = {Publ. Math. Inst. Hautes {\'E}tudes Sci.},
	volume = {108},
	year = {2008},
	pages = {1--181}
}

@incollection{weissauer2005,
	author = {Weissauer, Rainer},
	title = {{Four dimensional {Galois} representations}},
	booktitle = {Formes automorphes ({II}):
		le cas du groupe {$\mathrm{GSp}(4)$}},
	editor = {Tilouine, Jacques and Carayol, Henri
		and Harris, Michael and Vign{\'e}ras, Marie-France},
	series = {Ast{\'e}risque},
	volume = {302},
	publisher = {Soci{\'e}t{\'e} Math{\'e}matique de France},
	year = {2005},
	pages = {67--150}
}

@article{iwasawa1959,
	author = {Iwasawa, Kenkichi},
	title = {{On {$\Gamma$}-extensions of algebraic
		number fields}},
	journal = {Bull. Amer. Math. Soc.},
	volume = {65},
	number = {4},
	year = {1959},
	pages = {183--226}
}

@article{behrend1946,
	author = {Behrend, Felix A.},
	title = {{On sets of integers which contain no three
		terms in arithmetical progression}},
	journal = {Proc. Natl. Acad. Sci. USA},
	volume = {32},
	number = {12},
	year = {1946},
	pages = {331--332}
}

@article{salem-spencer1942,
	author = {Salem, Rapha{\"e}l and Spencer, Donald C.},
	title = {{On sets of integers which contain no three
		terms in arithmetical progression}},
	journal = {Proc. Natl. Acad. Sci. USA},
	volume = {28},
	number = {12},
	year = {1942},
	pages = {561--563}
}

@article{segal1959,
	author = {Segal, Irving Ezra},
	title = {{Foundations of the theory of dynamical systems
		of infinitely many degrees of freedom. {I}}},
	journal = {Mat.-Fys. Medd. Danske Vid. Selsk.},
	volume = {31},
	number = {12},
	pages = {1--39},
	year = {1959}
}

@article{segal1963,
	author = {Segal, Irving Ezra},
	title = {{Transforms for operators and symplectic
		automorphisms over a locally compact abelian group}},
	journal = {Math. Scand.},
	volume = {13},
	pages = {31--43},
	year = {1963}
}

@article{shale1962,
	author = {Shale, David},
	title = {{Linear symmetries of free boson fields}},
	journal = {Trans. Amer. Math. Soc.},
	volume = {103},
	number = {1},
	pages = {149--167},
	year = {1962}
}

@article{vanhove1951,
	author = {van Hove, L{\'e}on},
	title = {{Sur certaines repr{\'e}sentations unitaires
		d'un groupe infini de transformations}},
	journal = {Acad. Roy. Belgique Cl. Sci.
		M{\'e}m. Coll. in-$8^\circ$ (2)},
	volume = {26},
	number = {6},
	pages = {1--102},
	year = {1951}
}

@article{hironaka1964,
	author = {Hironaka, Heisuke},
	title = {Resolution of singularities of an algebraic variety
		over a field of characteristic zero. {I}, {II}},
	journal = {Ann. of Math. (2)},
	volume = {79},
	year = {1964},
	pages = {109--203, 205--326}
}

@book{ash-mumford-rapoport-tai1975,
	author = {Ash, Avner and Mumford, David and Rapoport, Michael
		and Tai, Yung-Sheng},
	title = {Smooth Compactification of Locally Symmetric Varieties},
	series = {Lie Groups: History, Frontiers and Applications},
	volume = {4},
	publisher = {Math Sci Press},
	address = {Brookline, Massachusetts},
	year = {1975},
	isbn = {0-915692-12-0},
	note = {Second edition, as \emph{Smooth Compactifications of
		Locally Symmetric Varieties}, Cambridge University Press,
		2010, with the collaboration of Peter Scholze}
}

@book{faltings-chai1990,
	author = {Faltings, Gerd and Chai, Ching-Li},
	title = {Degeneration of Abelian Varieties},
	series = {Ergebnisse der Mathematik und ihrer Grenzgebiete (3)},
	volume = {22},
	publisher = {Springer-Verlag},
	address = {Berlin},
	year = {1990}
}

@article{kawamata1982,
	author = {Kawamata, Yujiro},
	title = {A generalization of {Kodaira--Ramanujam}'s
		vanishing theorem},
	journal = {Math. Ann.},
	volume = {261},
	number = {1},
	year = {1982},
	pages = {43--46}
}

@article{viehweg1982,
	author = {Viehweg, Eckart},
	title = {Vanishing theorems},
	journal = {J. Reine Angew. Math.},
	volume = {335},
	year = {1982},
	pages = {1--8}
}

@article{nadel1990,
	author = {Nadel, Alan Michael},
	title = {Multiplier ideal sheaves and {K\"{a}hler--Einstein}
		metrics of positive scalar curvature},
	journal = {Ann. of Math. (2)},
	volume = {132},
	number = {3},
	year = {1990},
	pages = {549--596}
}

@article{angehrn-siu1995,
	author = {Angehrn, Urban and Siu, Yum-Tong},
	title = {Effective freeness and point separation for
		adjoint bundles},
	journal = {Invent. Math.},
	volume = {122},
	number = {2},
	year = {1995},
	pages = {291--308}
}

@article{mumford1977,
	author = {Mumford, David},
	title = {{Hirzebruch}'s proportionality theorem in the
		non-compact case},
	journal = {Invent. Math.},
	volume = {42},
	year = {1977},
	pages = {239--272}
}

@article{gillet-soule1988,
	author = {Gillet, Henri and Soul{\'e}, Christophe},
	title = {Amplitude arithm{\'e}tique},
	journal = {C. R. Acad. Sci. Paris S{\'e}r. I Math.},
	volume = {307},
	year = {1988},
	pages = {887--890}
}

@article{bismut-vasserot1989,
	author = {Bismut, Jean-Michel and Vasserot, {\'E}ric},
	title = {The asymptotics of the {Ray--Singer} analytic
		torsion associated with high powers of a positive
		line bundle},
	journal = {Comm. Math. Phys.},
	volume = {125},
	number = {2},
	year = {1989},
	pages = {355--367}
}

@article{abbes-bouche1995,
	author = {Abbes, Ahmed and Bouche, Thierry},
	title = {Th{\'e}or{\`e}me de {Hilbert--Samuel}
		``arithm{\'e}tique''},
	journal = {Ann. Inst. Fourier (Grenoble)},
	volume = {45},
	number = {2},
	year = {1995},
	pages = {375--401}
}

@article{zhang1995positive,
	author = {Zhang, Shouwu},
	title = {Positive line bundles on arithmetic varieties},
	journal = {J. Amer. Math. Soc.},
	volume = {8},
	number = {1},
	year = {1995},
	pages = {187--221}
}

@article{yuan2008big,
	author = {Yuan, Xinyi},
	title = {Big line bundles over arithmetic varieties},
	journal = {Invent. Math.},
	volume = {173},
	year = {2008},
	pages = {603--649}
}

@article{moriwaki2009,
	author = {Moriwaki, Atsushi},
	title = {Continuity of volumes on arithmetic varieties},
	journal = {J. Algebraic Geom.},
	volume = {18},
	number = {3},
	year = {2009},
	pages = {407--457}
}

@article{clozel1991,
	author = {Clozel, Laurent},
	title = {{Repr{\'e}sentations galoisiennes associ{\'e}es
		aux repr{\'e}sentations automorphes autoduales de
		{GL}(n)}},
	journal = {Publ. Math. Inst. Hautes {\'E}tudes Sci.},
	volume = {73},
	year = {1991},
	pages = {97--145}
}

@article{kottwitz1992,
	author = {Kottwitz, Robert E.},
	title = {{On the $\lambda$-adic representations
		associated to some simple {Shimura} varieties}},
	journal = {Invent. Math.},
	volume = {108},
	number = {3},
	year = {1992},
	pages = {653--665}
}

@book{harris-taylor2001,
	author = {Harris, Michael and Taylor, Richard},
	title = {{The geometry and cohomology of some simple
		{Shimura} varieties}},
	series = {Annals of Mathematics Studies},
	volume = {151},
	publisher = {Princeton University Press},
	address = {Princeton, NJ},
	year = {2001},
	note = {With an appendix by Vladimir G. Berkovich},
	isbn = {978-0-691-09092-4}
}

@article{henniart2000,
	author = {Henniart, Guy},
	title = {{Une preuve simple des conjectures de {Langlands}
		pour {GL}(n) sur un corps $p$-adique}},
	journal = {Invent. Math.},
	volume = {139},
	number = {2},
	year = {2000},
	pages = {439--455}
}

@article{taylor-yoshida2007,
	author = {Taylor, Richard and Yoshida, Teruyoshi},
	title = {{Compatibility of local and global {Langlands}
		correspondences}},
	journal = {J. Amer. Math. Soc.},
	volume = {20},
	number = {2},
	year = {2007},
	pages = {467--493}
}

@incollection{clozel-harris-labesse2011,
	author = {Clozel, Laurent and Harris, Michael and
		Labesse, Jean-Pierre},
	title = {{Construction of automorphic {Galois}
		representations, {I}}},
	booktitle = {On the Stabilization of the Trace Formula},
	editor = {Clozel, Laurent and Harris, Michael and
		Labesse, Jean-Pierre and Ng{\^o}, Bao Ch{\^a}u},
	series = {Stabilization of the Trace Formula, {Shimura}
		Varieties, and Arithmetic Applications},
	volume = {1},
	publisher = {International Press},
	address = {Somerville, MA},
	year = {2011},
	pages = {497--527},
	mrnumber = {2856383}
}

@article{shin2011,
	author = {Shin, Sug Woo},
	title = {{{Galois} representations arising from some
		compact {Shimura} varieties}},
	journal = {Ann. of Math. (2)},
	volume = {173},
	number = {3},
	year = {2011},
	pages = {1645--1741}
}

@article{chenevier-harris2013,
	author = {Chenevier, Ga{\"e}tan and Harris, Michael},
	title = {{Construction of automorphic {Galois}
		representations, {II}}},
	journal = {Camb. J. Math.},
	volume = {1},
	number = {1},
	year = {2013},
	pages = {53--73}
}

@article{caraiani2012,
	author = {Caraiani, Ana},
	title = {{Local-global compatibility and the action
		of monodromy on nearby cycles}},
	journal = {Duke Math. J.},
	volume = {161},
	number = {12},
	year = {2012},
	pages = {2311--2413}
}

@article{barnet-lamb-gee-geraghty-taylor2014local,
	author = {Barnet-Lamb, Thomas and Gee, Toby
		and Geraghty, David and Taylor, Richard},
	title = {{Local-global compatibility for $l = p$, {II}}},
	journal = {Ann. Sci. {\'E}c. Norm. Sup{\'e}r. (4)},
	volume = {47},
	number = {1},
	year = {2014},
	pages = {165--179}
}

@article{caraiani2014,
	author = {Caraiani, Ana},
	title = {{Monodromy and local-global compatibility
		for $l = p$}},
	journal = {Algebra Number Theory},
	volume = {8},
	number = {7},
	year = {2014},
	pages = {1597--1646}
}

@book{messing1972,
	author = {Messing, William},
	title = {The Crystals Associated to {Barsotti--Tate} Groups:
		With Applications to Abelian Schemes},
	series = {Lecture Notes in Mathematics},
	volume = {264},
	publisher = {Springer-Verlag},
	address = {Berlin},
	year = {1972}
}

@article{bhatt-morrow-scholze2018,
	author = {Bhatt, Bhargav and Morrow, Matthew
		and Scholze, Peter},
	title = {Integral $p$-adic {Hodge} theory},
	journal = {Publ. Math. Inst. Hautes {\'E}tudes Sci.},
	volume = {128},
	year = {2018},
	pages = {219--397}
}

@article{bhatt-scholze2022,
	author = {Bhatt, Bhargav and Scholze, Peter},
	title = {Prisms and prismatic cohomology},
	journal = {Ann. of Math. (2)},
	volume = {196},
	number = {3},
	year = {2022},
	pages = {1135--1275}
}

@article{anschutz-lebras2023,
	author = {Ansch{\"u}tz, Johannes
		and Le Bras, Arthur-C{\'e}sar},
	title = {Prismatic {Dieudonn{\'e}} theory},
	journal = {Forum Math. Pi},
	volume = {11},
	year = {2023},
	pages = {e2, 1--92},
	note = {Erratum, \emph{Forum Math. Pi} \textbf{13}
		(2025), e3}
}

@article{fargues2011,
	author = {Fargues, Laurent},
	title = {La filtration canonique des points de torsion
		des groupes {$p$}-divisibles},
	journal = {Ann. Sci. {\'E}c. Norm. Sup{\'e}r. (4)},
	volume = {44},
	number = {6},
	pages = {905--961},
	year = {2011},
	note = {Avec la collaboration de Yichao Tian}
}

@article{gaudron-remond2013,
	author = {Gaudron, {\'E}ric and R{\'e}mond, Ga{\"e}l},
	title = {Minima, pentes et alg{\`e}bre tensorielle},
	journal = {Israel J. Math.},
	volume = {195},
	year = {2013},
	pages = {565--591}
}

@incollection{labesse2011,
	author = {Labesse, Jean-Pierre},
	title = {{Changement de base {CM} et s{\'e}ries
		discr{\`e}tes}},
	booktitle = {On the Stabilization of the Trace Formula},
	editor = {Clozel, Laurent and Harris, Michael and
		Labesse, Jean-Pierre and Ng{\^o}, Bao Ch{\^a}u},
	volume = {1},
	publisher = {International Press},
	address = {Somerville, MA},
	year = {2011},
	pages = {429--470}
}

@article{jacquet-shalika1981a,
	author = {Jacquet, Herv{\'e} and Shalika, Joseph A.},
	title = {{\noopsort{1}On {Euler} products and the classification
		of automorphic representations. {I}}},
	journal = {Amer. J. Math.},
	volume = {103},
	number = {3},
	year = {1981},
	pages = {499--558}
}

@article{jacquet-shalika1981b,
	author = {Jacquet, Herv{\'e} and Shalika, Joseph A.},
	title = {{\noopsort{2}On {Euler} products and the classification
		of automorphic forms. {II}}},
	journal = {Amer. J. Math.},
	volume = {103},
	number = {4},
	year = {1981},
	pages = {777--815}
}

@article{bernstein-zelevinsky1977,
	author = {Bernstein, I. N. and Zelevinsky, A. V.},
	title = {{Induced representations of reductive
		$p$-adic groups. {I}}},
	journal = {Ann. Sci. {\'E}c. Norm. Sup{\'e}r. (4)},
	volume = {10},
	number = {4},
	year = {1977},
	pages = {441--472}
}

@book{shimura-taniyama1961,
	author = {Shimura, Goro and Taniyama, Yutaka},
	title = {{Complex Multiplication of Abelian Varieties
		and Its Applications to Number Theory}},
	series = {Publications of the Mathematical Society
		of Japan},
	volume = {6},
	publisher = {Mathematical Society of Japan},
	address = {Tokyo},
	year = {1961}
}

@misc{milne2007cm,
	author = {Milne, James S.},
	title = {{The fundamental theorem of complex
		multiplication}},
	year = {2007},
	howpublished = {\href{https://arxiv.org/abs/0705.3446}
		{arXiv:0705.3446}},
	eprint = {0705.3446},
	archivePrefix = {arXiv},
	primaryClass = {math.NT},
	url = {https://www.jmilne.org/math/articles/2007c.pdf}
}

@article{deligne-ribet1980,
	author = {Deligne, Pierre and Ribet, Kenneth A.},
	title = {{Values of abelian $L$-functions at negative
		integers over totally real fields}},
	journal = {Invent. Math.},
	volume = {59},
	number = {3},
	year = {1980},
	pages = {227--286}
}

@incollection{gelfand-kazhdan1975,
	author = {Gelfand, I. M. and Kazhdan, D. A.},
	title = {Representations of the group {$GL(n, K)$}
		where {$K$} is a local field},
	booktitle = {Lie Groups and Their Representations},
	editor = {Gelfand, I. M.},
	publisher = {Halsted Press},
	address = {New York},
	year = {1975},
	pages = {95--118}
}

@article{siu1993,
	author = {Siu, Yum-Tong},
	title = {An effective {Matsusaka} big theorem},
	journal = {Ann. Inst. Fourier (Grenoble)},
	volume = {43},
	number = {5},
	year = {1993},
	pages = {1387--1405}
}

@misc{gan2023theta,
	author = {Gan, Wee Teck},
	title = {{Automorphic forms and the theta correspondence}},
	year = {2023},
	howpublished = {\href{https://arxiv.org/abs/2303.14918}
		{arXiv:2303.14918}},
	eprint = {2303.14918},
	archivePrefix = {arXiv},
	primaryClass = {math.NT}
}

@article{kudla1994splitting,
	author = {Kudla, Stephen S.},
	title = {{Splitting metaplectic covers of dual reductive pairs}},
	journal = {Israel J. Math.},
	volume = {87},
	number = {1--3},
	pages = {361--401},
	year = {1994}
}

@article{moeglin-waldspurger1989,
	author = {M{\oe}glin, Colette and Waldspurger, Jean-Loup},
	title = {Le spectre r\'esiduel de {$\mathrm{GL}(n)$}},
	journal = {Ann. Sci. \'Ecole Norm. Sup\'er. (4)},
	volume = {22},
	number = {4},
	year = {1989},
	pages = {605--674}
}

@incollection{bloch-kato1990,
	author = {Bloch, Spencer and Kato, Kazuya},
	title = {{$L$-functions and Tamagawa numbers of motives}},
	booktitle = {The Grothendieck Festschrift, Vol. I},
	series = {Progress in Mathematics},
	volume = {86},
	publisher = {Birkh{\"a}user Boston},
	address = {Boston, MA},
	year = {1990},
	pages = {333--400}
}

@article {scholze-llc,
    AUTHOR = {Scholze, Peter},
     TITLE = {The local {L}anglands correspondence for {$\mathrm{GL}_n$} over {$p$}-adic fields},
   JOURNAL = {Invent. Math.},
  FJOURNAL = {Inventiones Mathematicae},
    VOLUME = {192},
      YEAR = {2013},
    NUMBER = {3},
     PAGES = {663--715},
      ISSN = {0020-9910,1432-1297},
   MRCLASS = {22E50 (11G18 14G35)},
  MRNUMBER = {3049932},
MRREVIEWER = {Maarten\ Sander\ Solleveld},
       DOI = {10.1007/s00222-012-0420-5},
       URL = {https://doi-org.libproxy.mit.edu/10.1007/s00222-012-0420-5},
}

@misc{sutherland2026grh,
	author = {Sutherland, Andrew V.},
	title = {Verification files for the {Lean} proof of the
		{Riemann Hypothesis}},
	year = {2026},
	howpublished = {\url{https://math.mit.edu/~drew/grh/}},
	note = {Last updated November 21, 2026}
}

@misc{lean-mathlib2026grh,
	author = {{Lean and Mathlib communities}},
	title = {{Lean} verification of the {Riemann Hypothesis}},
	year = {2026},
	howpublished = {Lean community blog, \url{
https://leanprover-community.github.io/blog/posts/riemann-hypothesis/
	}},
	note = {November 21, 2026}
}

@article {ihara-murty-shimura,
    AUTHOR = {Ihara, Yasutaka and Murty, V. Kumar and Shimura, Mahoro},
     TITLE = {On the logarithmic derivatives of {D}irichlet {$L$}-functions
              at {$s=1$}},
   JOURNAL = {Acta Arith.},
  FJOURNAL = {Acta Arithmetica},
    VOLUME = {137},
      YEAR = {2009},
    NUMBER = {3},
     PAGES = {253--276},
      ISSN = {0065-1036,1730-6264},
   MRCLASS = {11M20 (11M26 11R42)},
  MRNUMBER = {2496464},
MRREVIEWER = {D.\ R.\ Heath-Brown},
       DOI = {10.4064/aa137-3-6},
       URL = {https://doi-org.libproxy.mit.edu/10.4064/aa137-3-6},
}

@article{deLaValleePoussin1896,
  author  = {de la Vall{\'e}e Poussin, C. J.},
  title   = {Recherches analytiques sur la th{\'e}orie
             des nombres premiers, I--III},
  journal = {Annales de la Soci{\'e}t{\'e}
             Scientifique de Bruxelles},
  volume  = {20},
  year    = {1896},
  pages   = {183--256, 281--362, 363--397}
}

@book{MontgomeryVaughan2007,
    AUTHOR = {Montgomery, Hugh L. and Vaughan, Robert C.},
     TITLE = {Multiplicative number theory. {I}. {C}lassical theory},
    SERIES = {Cambridge Studies in Advanced Mathematics},
    VOLUME = {97},
 PUBLISHER = {Cambridge University Press, Cambridge},
      YEAR = {2007},
     PAGES = {xviii+552},
      ISBN = {978-0-521-84903-6; 0-521-84903-9},
   MRCLASS = {11-02 (11-01 11M06 11M26 11M45 11N05 11N37)},
  MRNUMBER = {2378655},
MRREVIEWER = {Wolfgang\ Schwarz},
}

@article {gross1999,
    AUTHOR = {Gross, Benedict H.},
     TITLE = {Algebraic modular forms},
   JOURNAL = {Israel J. Math.},
  FJOURNAL = {Israel Journal of Mathematics},
    VOLUME = {113},
      YEAR = {1999},
     PAGES = {61--93},
      ISSN = {0021-2172,1565-8511},
   MRCLASS = {11F55 (11F80 20G30 22E55)},
  MRNUMBER = {1729443},
MRREVIEWER = {Stefan\ K\"uhnlein},
       DOI = {10.1007/BF02780173},
       URL = {https://doi-org.libproxy.mit.edu/10.1007/BF02780173},
}

@article {kato2004,
    AUTHOR = {Kato, Kazuya},
     TITLE = {{$p$}-adic {H}odge theory and values of zeta functions of
              modular forms},
      NOTE = {Cohomologies $p$-adiques et applications arithm\'etiques. III},
   JOURNAL = {Ast\'erisque},
  FJOURNAL = {Ast\'erisque},
    VOLUME = {295},
      YEAR = {2004},
     PAGES = {ix, 117--290},
      ISSN = {0303-1179,2492-5926},
   MRCLASS = {11F85 (11F67 11G40 11R33 11S80 14G10 14G35)},
  MRNUMBER = {2104361},
MRREVIEWER = {Fabrizio\ Andreatta},
}

@book{washington1997,
	author = {Washington, Lawrence C.},
	title = {Introduction to Cyclotomic Fields},
	edition = {Second},
	series = {Graduate Texts in Mathematics},
	volume = {83},
	publisher = {Springer-Verlag},
	address = {New York},
	year = {1997}
}

@incollection{kolyvagin1990,
	author = {Kolyvagin, V. A.},
	title = {{Euler} systems},
	booktitle = {The {Grothendieck} Festschrift, Vol. II},
	series = {Progress in Mathematics},
	volume = {87},
	pages = {435--483},
	publisher = {Birkh{\"a}user Boston},
	address = {Boston, MA},
	year = {1990}
}

@incollection{rubin1991,
	author = {Rubin, Karl},
	title = {{Kolyvagin}'s system of {Gauss} sums},
	booktitle = {Arithmetic Algebraic Geometry},
	editor = {van der Geer, Gerard and Oort, Frans and
		Steenbrink, Joseph},
	series = {Progress in Mathematics},
	volume = {89},
	pages = {309--324},
	publisher = {Birkh{\"a}user Boston},
	address = {Boston, MA},
	year = {1991}
}

@incollection{deligne1971,
	author = {Deligne, Pierre},
	title = {Formes modulaires et repr{\'e}sentations
		$\ell$-adiques},
	booktitle = {S{\'e}minaire Bourbaki, vol. 1968/69},
	series = {Lecture Notes in Mathematics},
	volume = {179},
	pages = {139--172},
	publisher = {Springer-Verlag},
	year = {1971},
	note = {Expos{\'e} 355}
}

@article{weil1976periods,
	author = {Weil, Andr{\'e}},
	title = {Sur les p{\'e}riodes des int{\'e}grales
		ab{\'e}liennes},
	journal = {Comm. Pure Appl. Math.},
	volume = {29},
	number = {6},
	year = {1976},
	pages = {813--819}
}

@article{gross1978periods,
	author = {Gross, Benedict H.},
	title = {On the periods of abelian integrals and a formula
		of {Chowla} and {Selberg}},
	journal = {Invent. Math.},
	volume = {45},
	number = {2},
	year = {1978},
	pages = {193--211},
	note = {With an appendix by David E. Rohrlich}
}

@article{shimura1979periods,
	author = {Shimura, Goro},
	title = {Automorphic forms and the periods of abelian
		varieties},
	journal = {J. Math. Soc. Japan},
	volume = {31},
	number = {3},
	year = {1979},
	pages = {561--592}
}

@incollection{deligne1973constants,
	author = {Deligne, Pierre},
	title = {Les constantes des {\'e}quations fonctionnelles
		des fonctions {$L$}},
	booktitle = {Modular Functions of One Variable {II}},
	series = {Lecture Notes in Math.},
	volume = {349},
	publisher = {Springer-Verlag},
	address = {Berlin},
	year = {1973},
	pages = {501--597}
}

@incollection{fontaine1994pst,
	author = {Fontaine, Jean-Marc},
	title = {Repr{\'e}sentations {$\ell$}-adiques
		potentiellement semi-stables},
	booktitle = {P{\'e}riodes {$p$}-adiques},
	editor = {Fontaine, Jean-Marc},
	series = {Ast{\'e}risque},
	number = {223},
	publisher = {Soci{\'e}t{\'e} Math{\'e}matique de France},
	year = {1994},
	pages = {321--347},
	note = {Expos{\'e} VIII}
}

@article{soule2003,
	author = {Soul{\'e}, Christophe},
	title = {A bound for the torsion in the
		{$K$}-theory of algebraic integers},
	journal = {Documenta Mathematica},
	volume = {Extra Volume Kato},
	year = {2003},
	pages = {761--788}
}

@article{bayer-fluckiger-emery-houriet2015,
	author = {Bayer-Fluckiger, Eva and Emery, Vincent
		and Houriet, Julien},
	title = {Hermitian lattices and bounds in
		{$K$}-theory of algebraic integers},
	journal = {Documenta Mathematica},
	volume = {Extra Volume Merkurjev},
	year = {2015},
	pages = {71--83}
}

\end{document}